\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=green!35!black,urlcolor=blue!45!black]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}

\setlist{itemsep=1pt,topsep=3pt}
\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\newtheorem*{thmC}{Theorem C}
\newtheorem*{thmD}{Theorem D}
\newtheorem*{hypH}{Hypothesis (H)}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{hypH}{Hypothesis}{Hypotheses}

\makeatletter
\newif\if@thmanchor
\def\thm@anchorprep#1{\@skiphyperreftrue\refstepcounter{#1}\@skiphyperreffalse
  \HyCnt@ProvideTheHCounter{#1}\hyper@makecurrent{#1}\global\@thmanchortrue}
\def\thm@anchorprepopt[#1]#2{\@skiphyperreftrue\refstepcounter[#1]{#2}\@skiphyperreffalse
  \HyCnt@ProvideTheHCounter{#2}\hyper@makecurrent{#2}\global\@thmanchortrue}
\def\thm@anchorput{\if@thmanchor\global\@thmanchorfalse
  \Hy@raisedlink{\hyper@anchorstart{\@currentHref}\hyper@anchorend}\fi}
\patchcmd{\cref@thmnoarg}{\refstepcounter{#2}}{\thm@anchorprep{#2}}{}{\errmessage{theorem anchor patch 1 failed}}
\patchcmd{\cref@thmoptarg}{\refstepcounter[#1]{#3}}{\thm@anchorprepopt[#1]{#3}}{}{\errmessage{theorem anchor patch 2 failed}}
\patchcmd{\deferred@thm@head}{\sbox\@labels{\normalfont#1}}{\sbox\@labels{\normalfont\thm@anchorput#1}}{}{\errmessage{theorem anchor patch 3 failed}}
\makeatother

\newcommand{\mm}{\mathfrak m}
\newcommand{\nn}{\mathfrak n}
\newcommand{\qq}{\mathfrak q}
\newcommand{\lie}{\mathfrak l}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\type}{type}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Av}{Av}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\lin}{lin}
\newcommand{\sHom}{\underline{\operatorname{Hom}}}
\newcommand{\hExt}{\widehat{\operatorname{Ext}}}
\newcommand{\Lt}{\otimes^{\mathbf L}}
\newcommand{\len}{\ell}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\cX}{\mathcal X}

\newcommand{\bP}{\mathbf P}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Pfd}{\cP_{\mathrm{fd}}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\Xt}{\widetilde X}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\newcommand{\partheading}[2]{%
  \par\Needspace{14\baselineskip}\bigskip
  \phantomsection
  \addcontentsline{toc}{section}{\textbf{Part #1. #2}}%
  \begin{center}\Large\bfseries Part #1. #2\end{center}\medskip}

\newcommand{\ThmAbody}{%
Assume \textup{(H)}. There is an integer $a\ge3$ such that, with $Q(z)=1+az+z^2$, the following hold.
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=*]
\item $G$ is Koszul and graded Frobenius, $H_G(z)=Q(z)^2$ and $P^R_k(z)=Q(-z)^{-2}$. The linear part of a minimal $R$-free resolution of $k$ resolves $k$ over $G$.
\item For all sufficiently large $|p|$,
\[
b_{p+1}=a\,b_p-b_{p-1},\qquad H_{A_p}(z)=Q(z)\,(b_p+b_{p-1}z),
\]
and the minimal free cover of $X_p$ induces an exact sequence $0\to A_{p+1}(-1)\to G^{b_p}\to A_p\to0$.
\item For such $p$ and $0\le d\le4$ one has $(0:_{X_p}\mm^d)=\mm^{4-d}X_p$. After identifying $\soc R$ with $k$, evaluation identifies $(\gr DX_p)_j$ with $\bigl((A_p)_{3-j}\bigr)^*$, compatibly with the $G$-actions.
\end{enumerate}
The same statements hold with $DM$, $Y_p$, $c_p$, $B_p$ in place of $M$, $X_p$, $b_p$, $A_p$.}

\newcommand{\ThmBbody}{%
Assume \textup{(H)}, let $a$ be as in Theorem~A and let $\lambda>1$ be the larger root of $x^2-ax+1$. There are abelian categories $\cA^\pm\subseteq\cD^\pm\subseteq\cC^\pm$ of germs of linear complexes over $G$, each closed under $\Theta$ and $\Theta^{-1}$, with the following properties.
\begin{enumerate}[label=\textup{(B\arabic*)},leftmargin=*]
\item The germ $L^+$ of the linear parts of the complete resolution of $M$ as $p\to+\infty$ lies in $\cA^+$. The corresponding germ $L^-$ for $DM$ lies in $\cA^-$.
\item Every nonzero $W\in\cC^\pm$ is exact in high degrees. Its ranks satisfy $w_p=\alpha_W\lambda^p+\beta_W\lambda^{-p}$ with $\alpha_W>0$ and $\beta_W\neq0$, and its normalized images $W(p)$ are Koszul and level of degree three, with $H_{W(p)}(z)=Q(z)(w_p+w_{p-1}z)$.
\item The assignment $W\mapsto\Theta^{-p}W(p)$, $p\gg0$, defines a fully faithful functor $\cC^\pm\to\cH$ that commutes with $\Theta$ and takes short exact sequences to distinguished triangles.
\item \emph{Perpendicularity.} For $W\in\cA^+$ and $Z\in\cA^-$ one has $\Tor^G_n(W(p),Z(t))=0$ for all $n>0$ and all $p,t\gg0$.
\item \emph{Separation.} Every germ of a chain map between an object of $\cD^+$ and an object of $\cD^-$, in either direction, is zero.
\item \emph{Self-Tor.} For every nonzero $W\in\cC^\pm$ and every $s\gg0$, one has $\Tor^G_n(W(s),W(s))_n\neq0$ for some $n>0$.
\item A recurrent subobject or quotient of an object of $\cD^\pm$, taken in the category of all germs, lies in $\cD^\pm$.
\end{enumerate}}

\newcommand{\ThmCbody}{%
Assume \textup{(H)}. Then the categories $\cA^+$ and $\cA^-$ of Theorem~B have finite length. More precisely, Koszul duality over the Yoneda algebra $E=\Ext^*_G(k,k)$ induces an exact contravariant equivalence $\cA^+\to\cA^-$, and every nonzero object $W$ of $\cA^\pm$ satisfies $\alpha_W>0>\beta_W$.}

\newcommand{\ThmDbody}{%
Assume \textup{(H)}. Then $\Ext^1_R(M,M)\neq0$.}

\newcommand{\HypHbody}{%
$(R,\mm,k)$ is a commutative Artinian Gorenstein local ring with $\mm^5=0$, and $M$ is a finitely generated, indecomposable, nonfree $R$-module such that
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item $\Ext^n_R(M,M)=0$ for all $n\ge N_0$, for some integer $N_0\ge1$;
\item $b_p=\mu(\Omega^pM)\to\infty$ as $p\to+\infty$ and as $p\to-\infty$.
\end{enumerate}}

\begin{document}

\title[Auslander--Reiten in socle degree at most four]{The Auslander--Reiten conjecture for Artinian Gorenstein rings of socle degree at most four}

\begin{abstract}
Let $(R,\mm,k)$ be a commutative Artinian Gorenstein local ring with $\mm^5=0$. We prove that a finitely generated $R$-module $M$ is free if $\Ext^1_R(M,M)=0$ and $\Ext^n_R(M,M)=0$ for all sufficiently large $n$. In particular, the Auslander--Reiten conjecture holds over $R$, without restrictions on the embedding dimension or the characteristic. In socle degree four, averages of tensor products of four syzygies force the associated graded ring of a hypothetical counterexample to be Koszul with Hilbert series $(1+az+z^2)^2$, $a\ge3$. The two ends of a complete resolution give abelian categories of finite length, anti-equivalent by duality over the Yoneda algebra, and this yields a dimension inequality in the graded stable category. In the filtration computing local self-extensions, the inequality and the survival of the identity force a nonzero first self-extension.
\end{abstract}


\maketitle

\setcounter{tocdepth}{1}
\vspace*{-2\baselineskip}
{\linespread{0.88}\selectfont\tableofcontents}
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{The result}
Let $M$ be a finitely generated module over a commutative Noetherian local ring $R$. The local form of the Auslander--Reiten conjecture asks whether $M$ is free when $\Ext^i_R(M,M\oplus R)=0$ for all $i>0$. It arose from a projectivity question for generators of Artin algebras~\cite{AR}. Over an Artinian Gorenstein local ring the regular module is injective, so only the self-extensions $\Ext^i_R(M,M)$ matter. Our main result is a freeness criterion in which an arbitrarily long interval of degrees, starting at two, is left untested.

\begin{theorem}\label{thm:main}
Let $(R,\mm,k)$ be a commutative Artinian Gorenstein local ring with $\mm^5=0$, and let $M$ be a finitely generated $R$-module. Suppose that for some integer $N_0\ge1$
\begin{equation}\label{eq:hyp}
\Ext^1_R(M,M)=0,\qquad \Ext^n_R(M,M)=0\quad(n\ge N_0).
\end{equation}
Then $M$ is free. In particular, the Auslander--Reiten conjecture holds over $R$.
\end{theorem}

A module is \emph{rigid} if its first self-extension group vanishes. Thus \cref{thm:main} says that over such a ring a nonfree rigid module has nonzero self-extensions in infinitely many degrees. The \emph{socle degree} of an Artinian local ring is the largest $s$ with $\mm^s\neq0$, and $s+1$ is its Loewy length. \cref{thm:main} covers socle degree at most four. It allows mixed characteristic, arbitrary embedding dimension and modules with no grading. When $\mm^4=0$ there is a short direct proof (\cref{prop:socle3}).

\begin{corollary}\label{cor:parameter}
Let $(S,\nn)$ be a commutative Noetherian Gorenstein local ring with a parameter ideal $\qq\supseteq\nn^5$. Then the Auslander--Reiten conjecture holds over $S$.
\end{corollary}

\begin{proof}
Let $M$ be finite with $\Ext^{>0}_S(M,M\oplus S)=0$, and let $d=\dim S$. Completion preserves this vanishing, by flat base change on a resolution with finite free terms, and $\operatorname{depth}_{\hat S}\hat M=\operatorname{depth}_SM$. Over the completion, local duality~\cite[Tag~0A84]{Stacks} identifies the Matlis dual of $H^i_{\hat\nn}(\hat M)$ with $\Ext^{d-i}_{\hat S}(\hat M,\hat S)$, which vanishes for $i<d$. So $M$ is maximal Cohen--Macaulay.

We induct on $d$. If $d=0$, \cref{thm:main} applies. For $d>0$ let $x$ be the first element of a system of parameters generating $\qq$. It is regular on $S$ and on $M$, since $S$ is Cohen--Macaulay and $M$ is maximal Cohen--Macaulay. Put $\bar S=S/(x)$ and $\bar M=M/xM$. Applying $\Hom_S(M,-)$ to $0\to M\xrightarrow{x}M\to\bar M\to0$ shows that $\Ext^i_S(M,\bar M)=0$ for $i>0$. Since $x$ is regular on $M$, reducing an $S$-free resolution of $M$ modulo $x$ gives an $\bar S$-free resolution of $\bar M$, and adjunction on each term identifies $\Ext^i_{\bar S}(\bar M,\bar M)$ with $\Ext^i_S(M,\bar M)$. The ring $\bar S$ is Gorenstein of dimension $d-1$, so $\Ext^{>0}_{\bar S}(\bar M,\bar S)=0$ for the maximal Cohen--Macaulay module $\bar M$, and $\qq/(x)$ is a parameter ideal containing the fifth power of the maximal ideal. By induction $\bar M$ is free. Lift a basis to generators of $M$ and take the resulting free cover. Its kernel reduces to zero because $\Tor^S_1(M,\bar S)=0$, so Nakayama's lemma shows that $M$ is free.
\end{proof}

For example, if the residue field is infinite and the reduction number of $\nn$ is at most four, then some parameter ideal $\qq$ satisfies $\nn^{r+1}=\qq\nn^r$ with $r\le4$, so $\nn^5\subseteq\qq$. The corollary assumes vanishing in all positive degrees. For $x$ regular on $S$ and $M$, put $L^i=\Ext^i_S(M,M)$. The sequence in the proof gives
\[
0\to L^1/xL^1\to\Ext^1_{S/(x)}(M/xM,M/xM)\to(0:_{L^2}x)\to0 .
\]
Eventual vanishing passes to the quotient, but a rigid $M$ stays rigid modulo $x$ precisely when $\Ext^2_S(M,M)$ has no $x$-torsion.

\subsection{What was known}\label{sec:known}
\Cref{tab:known} lists the freeness criteria that we know of for Artinian Gorenstein rings, or that specialize to them. Huneke and Leuschke~\cite{HL} and Araya~\cite{Ar} studied the conjecture in positive dimension. Araya reduces the Gorenstein case to the localizations at primes of height at most one~\cite[Thm.~3]{Ar}; \cref{cor:parameter} relates the problem to small rings in a different way. Two rows of the table rest on \emph{trivial Tor vanishing}, the property that $\Tor^R_n(U,V)=0$ for $n\gg0$ forces $U$ or $V$ to have finite projective dimension. Over an Artinian Gorenstein ring it gives freeness from eventual vanishing of self-extensions alone, since $\Ext^n_R(M,M)$ is dual to $\Tor^R_n(M,M^*)$ with $M^*=\Hom_R(M,R)$, and finite projective dimension means freeness, which passes between $M$ and $M^*$.

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{4.3cm} l@{}}
\toprule
Rings & Hypothesis on $M$ that forces freeness & Source\\
\midrule
local, $\mm^3=0$ (not necessarily Gorenstein) & conjecture & \cite{HSV}\\
complete intersections & $\Ext^n_R(M,M)=0$ for $n\gg0$ & \cite[Thm.~4.2]{AB}\\
Gorenstein of codimension $\le4$ & $\Ext^n_R(M,M)=0$ for $n\gg0$ & \cite[Cor.~3.5]{Se03}\\
standard graded Artinian, $M$ generated in one degree & conjecture & \cite[Thm.~1]{Se11}\\
Artinian Gorenstein, $\mu(\mm^2)\le2$ & conjecture & \cite{Gu}\\
Gorenstein, $\mm^4=0$, with an exact zero divisor & conjecture & \cite[Thm.~2]{Se11}\\
compressed Gorenstein, socle degree $s\ge2$, $s\neq3$, embedding dimension $\ge3$ & $\Ext^n_R(M,M)=0$ for $n\gg0$, via trivial Tor vanishing of the ring & \cite[arXiv v1, Thm.~4.1(1)]{GS}\\
connected sums of two generalized Golod Artinian Gorenstein rings with a common residue field, both of length $\ge3$, one of embedding dimension $\ge2$ & $\Ext^n_R(M,M)=0$ for $n\gg0$, via trivial Tor vanishing of the ring & \cite[Thm.~4.6]{GS}\\
\midrule
Gorenstein, $\mm^4=0$ & \eqref{eq:hyp} & \cref{prop:socle3}\\
Gorenstein, $\mm^5=0$ & \eqref{eq:hyp} & \cref{thm:main}\\
\bottomrule
\end{tabularx}
\caption{Freeness criteria for Artinian Gorenstein rings.}\label{tab:known}
\end{table}

The previously known criteria do not settle \cref{thm:main} for arbitrary modules over the rings singled out by Theorem~A below: a counterexample would have Hilbert function $(1,2a,a^2+2,2a,1)$ with $a\ge3$. Such a ring has embedding dimension $2a\ge6$ and $\mu(\mm^2)=a^2+2\ge11$, so neither the codimension bound of~\cite{Se03} nor the generator bound of~\cite{Gu} applies. It is not compressed, since a compressed ring of socle degree four and embedding dimension $2a$ has middle entry $\binom{2a+1}2=a(2a+1)$. By Theorem~A the Poincar\'e series of its residue field is $(1-az+z^2)^{-2}$, which has a double pole in $(0,1)$, while for a generalized Golod ring~\cite[Thm.~2.6(2) and Lemma~3.2]{GS} give a denominator of $P^R_k$ with at most one root in $(0,1)$, counted with multiplicity. So the ring is not generalized Golod. This Hilbert function does occur, for instance for the tensor product of two Gorenstein algebras with Hilbert function $(1,a,1)$ (\cref{sec:example}).

Poincar\'e series give no help in general. B{\o}gvad~\cite{Bo} exhibited Gorenstein rings of socle degree three whose residue field has a transcendental Poincar\'e series. Auslander's condition on eventual Ext vanishing, which implies the conjecture~\cite{CH}, can fail in socle degree three~\cite{JS}. Other criteria use multiplicity and the growth of Betti numbers~\cite{LM}. In our proof, rationality of $P^R_k$ is a consequence of the existence of a counterexample, and nothing is assumed about the Poincar\'e series of other modules.

The two conditions in~\eqref{eq:hyp} play different roles. B\"ohmler and Marczinzik~\cite[Thm.~3.1]{BM} exhibit a nonfree module over a Gorenstein $\F_2$-algebra of socle degree three whose first two self-extension groups vanish. Its higher self-extensions are nonzero in every degree from three on (\cref{ex:BM}).

\subsection{Strategy: four theorems}\label{sec:strategy}
The proof of \cref{thm:main} is by contradiction and passes through four theorems about a single module; \cref{fig:strategy} shows how they depend on each other. The following hypothesis isolates exactly what they use.

\begin{hypH}\HypHbody\end{hypH}

For a nonfree indecomposable rigid module satisfying~(H1), condition~(H2) is automatic (\cref{lem:divergence}); this uses the finiteness of rigid modules of bounded length (\cref{thm:finiteness}). Theorems~A--D assume only~(H), and Theorem~D concludes that $\Ext^1_R(M,M)\neq0$. So rigidity is used only in deducing \cref{thm:main}. We know no module satisfying~(H), and we do not decide whether eventual vanishing alone forces freeness under the other hypotheses of \cref{thm:main}.

Throughout, $D=\Hom_R(-,R)$ is the local duality. We write $X_p=\Omega^pM$ and $Y_p=\Omega^pDM$ for $p\in\Z$, using cosyzygies for $p<0$; these are the images in minimal complete resolutions (\cref{sec:complete}). Put $b_p=\mu X_p$ and $c_p=\mu Y_p$, so that $c_p=b_{-p-1}$. Put $G=\gr_\mm R$, $A_p=\gr X_p$ and $B_p=\gr Y_p$. Hilbert series are denoted $H_V(z)$, and $P^R_U(z)$ is the Poincar\'e series of $U$.

\subsubsection*{The four steps in outline}
\emph{Part I.} Tensor two syzygies of $M$ and two of its local dual, taken near both ends of their complete resolutions. Choose the windows of indices so that the absolute value of each mixed index sum tends to infinity. Tor between a syzygy of $M$ and one of $DM$ then vanishes in each fixed positive degree. When the sum is negative, the degree equal to its absolute value still detects the stable identity, so the vanishing is not uniform in the degree. Within a family, the Tor lengths stay bounded for fixed degrees and fixed offsets from the window centers, while the numbers of generators diverge. After normalization by the numbers of generators and averaging, the ordinary tensor product $Z$ therefore behaves like the derived one, and the cover sequences give a second expression for its mean length per generator. Tensoring the four syzygy inclusions gives a map from $Z$ into $\mm^4F$ for a free module $F$. Since $\mm^5=0$, its kernel contains $\mm Z$. The kernel has negligible mean length per generator, so the mean length of $Z$ per generator tends to one; this is where the number four enters. This pins down the length of $R$, the Poincar\'e series of $k$ and the Hilbert series of the associated graded ring. Products of two syzygies then recover the individual ranks and show that the covers of late syzygies are strict and linear.

\emph{Part II.} The linear parts of the differentials at one end are tested against products of three syzygies. The tests bound the dimension of any subspace in terms of the dimension of a subspace containing its image, and they define an abelian category of germs of linear complexes in which every object is eventually exact with recurrent ranks. The two ends generate such categories on two sides. Objects of the categories generated by the two ends have vanishing Tor across the two sides. Even in larger closures there are no nonzero morphisms between the two sides, and every nonzero object has nonzero self-Tor in the lowest possible degree.

\emph{Part III.} Transposing the differentials turns germs into modules over the Yoneda algebra of the associated graded ring, and local duality becomes the second cohomology of the derived dual. A growth bound removes the zeroth cohomology, and a Clifford algebra removes the first on one side, chosen once for all. Separation and self-Tor remove the third cohomology in high weights. The second dual is then an exact anti-equivalence between the two categories. It also fixes the sign of the decaying term in the growth of the ranks, which yields two positive invariants that are additive in exact sequences, lie in a lattice and increase along strict inclusions. So the categories have finite length.

\emph{Part IV.} In the graded stable category, finite length and Serre duality give a dimension bound: between objects of the category, the space of first extensions is at least as large as the space of morphisms. Now filter the complex computing the local self-extensions of a late syzygy by radical layers. The identity survives the filtration, and the graded dimension bound forces at least one class of cohomological degree one to survive as well. So the first self-extension group is nonzero.

\subsubsection*{The four theorems}
A \emph{linear complex} over $G$ is a complex of graded free modules $G(-p)\otimes_kW_p$ whose differentials are given by matrices over $G_1$. Its \emph{germ} is the complex up to the choice of finitely many initial terms (\cref{sec:germs}). For a germ $W$ that is exact in high degrees, the \emph{normalized image} $W(p)$ is the image of the differential at a late index $p$, shifted to be generated in degree zero. The translation $\Theta$ shifts the index by one, so that $(\Theta W)(p)=W(p+1)$. We write $\cH$ for the stable category of finite graded $G$-modules with maps of degree zero (\cref{sec:stable}). A germ is \emph{recurrent} if its ranks eventually satisfy $w_{p+1}=aw_p-w_{p-1}$.

\begin{thmA}[The numerical profile; proved in Part~I]\ThmAbody\end{thmA}

\begin{thmB}[Two categories of germs; proved in Part~II]
Assume \textup{(H)}, let $a$ be as in Theorem~A and let $\lambda>1$ be the larger root of $x^2-ax+1$. There are abelian categories $\cA^\pm\subseteq\cD^\pm\subseteq\cC^\pm$ of germs of linear complexes over $G$, closed under translation in both directions, with the following properties. The germ of the linear parts of the complete resolution of $M$ at the positive end lies in $\cA^+$, and the corresponding germ for $DM$ lies in $\cA^-$. Every nonzero object $W$ of $\cC^\pm$ is eventually exact, with ranks $w_p=\alpha_W\lambda^p+\beta_W\lambda^{-p}$ where $\alpha_W>0$ and $\beta_W\neq0$, and $\cC^\pm$ embeds fully faithfully in $\cH$. Objects of $\cA^+$ and $\cA^-$ are Tor-perpendicular. There are no nonzero morphisms between objects of $\cD^+$ and $\cD^-$. Every nonzero object of $\cC^\pm$ has nonzero self-Tor in the lowest possible internal degree.
\end{thmB}

\Cref{thm:Bfull} at the end of Part~II states these properties precisely as~(B1)--(B7). \Cref{tab:categories} explains the three categories.

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}X@{}}
\toprule
Category & How it arises & What it is needed for\\
\midrule
$\cC^\pm$ & germs satisfying the probe tests (\cref{def:C}) & exactness, recurrent ranks, the embedding in $\cH$, nonzero self-Tor\\
$\cD^\pm$ & closure of the end $L^\pm$ allowing all subobjects and quotients in $\cC^\pm$ & no morphisms between the two sides\\
$\cA^\pm$ & closure of the end $L^\pm$ under kernels, cokernels, extensions, summands and translation & Tor-perpendicularity, duality and finite length\\
\bottomrule
\end{tabularx}
\caption{The three categories of germs on each side.}\label{tab:categories}
\end{table}

\begin{thmC}[Duality and finite length; proved in Part~III]\ThmCbody\end{thmC}

\begin{thmD}[The local obstruction; proved in Part~IV]\ThmDbody\end{thmD}

Part~IV proves Theorem~D in the quantitative form of \cref{thm:localbound}.

\begin{proof}[Proof of \cref{thm:main}, assuming Theorem~D]
Suppose $M$ satisfies~\eqref{eq:hyp} and is not free. Choose a nonfree indecomposable direct summand $M'$ of $M$. Since $\Ext$ is additive, $M'$ satisfies~\eqref{eq:hyp}. By \cref{lem:divergence} the ranks $\mu(\Omega^pM')$ tend to infinity at both ends, so $(R,M')$ satisfies~(H). Theorem~D gives $\Ext^1_R(M',M')\neq0$, a contradiction.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners,align=center,font=\small,inner sep=4pt,minimum width=6.1cm},
  tool/.style={draw,dashed,rounded corners,align=center,font=\footnotesize,inner sep=3pt,minimum width=3.3cm},
  arr/.style={-{Stealth[length=2.2mm]},thick},
  tarr/.style={-{Stealth[length=1.8mm]},gray}]
\node[box] (H) at (0,0) {(H): $\mm^5=0$, $M$ nonfree, $\Ext^{\ge N_0}_R(M,M)=0$,\\ $b_p\to\infty$ at both ends};
\node[box] (A) at (0,-1.9) {\textbf{Theorem A} (Part I)\\ $G$ Koszul and Frobenius, $H_G=Q^2$,\\ strict linear covers};
\node[box] (B) at (0,-3.9) {\textbf{Theorem B} (Part II)\\ $\cA^\pm\subseteq\cD^\pm\subseteq\cC^\pm$: perpendicular,\\ separated, nonzero self-Tor};
\node[box] (C) at (0,-5.8) {\textbf{Theorem C} (Part III)\\ $\cA^+\simeq(\cA^-)^{\op}$, finite length};
\node[box] (D) at (0,-7.5) {\textbf{Theorem D} (Part IV)\\ $\Ext^1_R(M,M)\neq0$};
\draw[arr] (H)--(A); \draw[arr] (A)--(B); \draw[arr] (B)--(C); \draw[arr] (C)--(D);
\node[tool] (R) at (-5.6,0) {rigidity and\\ eventual vanishing\\ \cref{lem:divergence}, \cref{thm:finiteness}};
\node[tool] (S) at (-5.6,-4.85) {radical-filtration\\ spectral sequences\\ (\cref{sec:rfss})};
\node[tool] (t1) at (5.6,-1.9) {means\\ (\cref{sec:means}, \cref{app:means})};
\node[tool] (t2) at (5.6,-3.9) {probes\\ (\cref{sec:probes,sec:twofactor})};
\node[tool] (t4) at (5.6,-5.8) {Clifford obstruction\\ (\cref{sec:clifford}, \cref{app:clifford})};
\node[tool] (t5) at (5.6,-7.5) {finite-length inequality\\ (\cref{prop:abstract})};
\draw[arr] (R)--(H);
\draw[tarr] (t1)--(A); \draw[tarr] (t2)--(B); \draw[tarr] (t4)--(C); \draw[tarr] (t5)--(D);
\draw[tarr] (S.north east)--(B.south west); \draw[tarr] (S.east)--(C.west); \draw[tarr] (S.south east)--(D.north west);
\end{tikzpicture}
\caption{Principal dependencies. The side boxes show selected tools. Under~(H1), rigidity gives~(H2) by \cref{lem:divergence} and contradicts the conclusion of Theorem~D.}\label{fig:strategy}
\end{figure}

\subsection{Two bridges between the local ring and its associated graded ring}\label{sec:bridges}
The proof constantly passes between three settings: the local ring $R$, the graded ring $G$, and its Koszul dual $E$. All passages from $R$ to $G$ go through two devices, which we treat once.

\emph{Probes} are ordinary tensor products of syzygies from the two resolutions whose indices move to $\pm\infty$ so that the absolute value of every mixed index sum tends to infinity. By Tate duality their mixed Tor vanishes in each fixed positive degree once the indices are large, while Tor within a family has bounded length for each fixed degree and fixed offsets; after normalization by the generator numbers (and, in Part~I, averaging), the higher homology is negligible in each fixed degree. Their lengths and associated graded Hilbert series are therefore computable, and they test linear complexes over $G$. Averaged four-factor probes drive Part~I (\cref{sec:means,sec:four}). Three-factor probes define the categories of Part~II (\cref{sec:probes}), and two-factor probes are used in \cref{sec:twofactor,sec:separation,sec:selftor}.

\emph{Radical-filtration spectral sequences} filter a local complex $\Hom_R(F,Y)$ or $F\otimes_RY$ by the powers $\mm^jY$. If $F$ is minimal with exact linear part, the second page is graded $\Ext$ or $\Tor$ over $G$, and the $r$th differential raises the layer by $r$ (\cref{lem:rfss}). They are used for the two ends in \cref{thm:ends,lem:twofactor}, for the local Yoneda module in \cref{sec:local}, and for the final contradiction in \cref{sec:contradiction}.

\subsection{A running example}\label{sec:example}
Let $a\ge3$ and let $S=k[x_1,\dots,x_a]/(x_ix_j\ (i\neq j),\ x_i^2-x_1^2)$ be the Gorenstein algebra with Hilbert function $(1,a,1)$ whose multiplication in degree one is the dot product. It is Koszul: for a set $Y$ of variables and $x_j\notin Y$, the colon ideal $(Y):x_j$ is $\mm_S$ if $Y\neq\emptyset$ and $(x_i:i\neq j)$ if $Y=\emptyset$. So $S$ is strongly Koszul, and the ideals generated by sets of variables form a Koszul filtration~\cite[Lemma~3.10 and Remark~3.12]{CDR}. Hence $P^S_k(z)=1/(1-az+z^2)$. Put $R_{\mathrm{ex}}=S\otimes_kS$. This standard graded Gorenstein algebra realizes the numerical shadow described by Theorems~A and~B.
\begin{itemize}
\item $H_{R_{\mathrm{ex}}}(z)=Q(z)^2$ with $Q(z)=1+az+z^2$, and $R_{\mathrm{ex}}$ is Koszul and Frobenius, as in~(A1).
\item The modules $U=S\otimes_kk$ and $V=k\otimes_kS$ have linear resolutions $S\otimes_k\mathbf K$ and $\mathbf K\otimes_kS$, where $\mathbf K$ resolves $k$ over $S$. Their ranks $\beta_n=\dim_k\Tor^S_n(k,k)$ satisfy $\beta_{n+1}=a\beta_n-\beta_{n-1}$ for $n\ge1$. In this range the normalized syzygies $(S\otimes_k\Omega^n_Sk)(n)$ and $(\Omega^n_Sk\otimes_kS)(n)$ both have Hilbert series $Q(z)(\beta_n+\beta_{n-1}z)$, as in~(A2) and~(B2).
\item By the K\"unneth formula, $\Tor^{R_{\mathrm{ex}}}_{>0}(\Omega^mU,\Omega^nV)=0$ for all $m,n$, as in~(B4).
\item $U$ fails~(H1): the resolution $S\otimes_k\mathbf K$ gives $\Ext^n_{R_{\mathrm{ex}}}(U,U)\cong S\otimes_k\Ext^n_S(k,k)\neq0$ for all $n\ge0$. In particular $U$ is not rigid.
\end{itemize}
Thus the example realizes the numerical profile of Parts~I and~II and the vanishing of Tor between the two modules, although $U$ fails~(H1). Part~III also uses that the two resolutions come from a module and its local dual. Here $U$ is self-dual (\cref{rem:exB}) and $V\not\cong D_{R_{\mathrm{ex}}}U$. We return to this example in \cref{rem:exA,rem:exB}.

\subsection{Where the hypotheses enter}\label{sec:hypmap}
\Cref{tab:hyp} records where each hypothesis is used, and \cref{tab:regimes} the four ways in which indices are sent to infinity.
\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}l X@{}}
\toprule
Hypothesis & Used in\\
\midrule
$R$ Gorenstein & duality $D$, complete resolutions and Tate duality (\cref{lem:tate}); $G$ Frobenius (Theorem~A); graded stable duality (\cref{lem:stableduality})\\
$\mm^5=0$ & the radical of the fourfold tensor product has negligible mean length per generator (\cref{sec:four}); the probes have negligible deeper layers after normalization (\cref{lem:probes}); four radical layers (\cref{thm:ends,sec:local,sec:contradiction}); \cref{lem:fourlength}\\
(H1) eventual vanishing & mixed Tor vanishing~\eqref{eq:mixedtor} everywhere; exactness of local Hom complexes (\cref{thm:ends,lem:twofactor}); complete intersections (\cref{sec:ci})\\
(H2) divergence & negligible Tor within a family (\cref{lem:fourfactors}); \cref{lem:headsocle,lem:equalrates,prop:socle3}; positive growing coefficients on both ends (Part~II)\\
rigidity & only in deducing \cref{thm:main}: through \cref{lem:divergence}, and against the conclusion of Theorem~D\\
\bottomrule
\end{tabularx}
\caption{Where each hypothesis is used.}\label{tab:hyp}
\end{table}

The asymptotic arguments use four regimes of indices. In each, the limits are taken with the other homological degrees and any fixed translations of indices held constant, and ``$p\gg0$'' means ``for all $p$ beyond a threshold'', where the threshold may depend on the modules and degrees involved.

\subsection{Reading guide and notation}\label{sec:guide}
For $\mm^4=0$, \cref{sec:prelim} gives the complete argument assuming \cref{thm:finiteness}, and \cref{app:finiteness} proves this finiteness theorem, using Witt coordinates in mixed characteristic. The proofs of the tools in \cref{sec:tools} can be skipped on a first reading. To see how the argument ends, read \cref{sec:rfss,sec:stable} and then Part~IV, taking Theorems~A--C as given. Results of independent interest include the finiteness of rigid modules of bounded length (\cref{thm:finiteness}), over any commutative Artinian local ring; the Clifford obstruction (\cref{lem:clifford}); the inequality for finite-length subcategories of triangulated categories with a Serre-type symmetry (\cref{prop:abstract}); and the lower bound for $\len_R\Ext^1_R(M,M)$ under~(H) alone (\cref{thm:localbound}). \Cref{tab:deps} records the principal dependencies, and \cref{tab:notation} lists the notation.

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}l l X@{}}
\toprule
Where & Factors & Order of limits\\
\midrule
Part I & $X_i,X_{-i},Y_j,Y_{-j}$ & At each stage the window widths are fixed first; then the center $i$ is chosen large, and $j$ large relative to $i$ (upper limit in $j$ first, then $i$). The four indices vary independently within their windows.\\
\cref{sec:probes,sec:tests} & $Y_i,Y_{-i},X_{-2i}$ & Both mixed sums tend to $-\infty$; the ratio of the first radical layer to the head tends to $\lambda$, and the deeper layers are negligible after normalization. Interchange $X$ and $Y$ for $\cC^-$.\\
\cref{sec:separation} & $X_{-i}\otimes Y_{-i}$ & Limit in $i$ for fixed $s,t$; the bound depends only on $s-t$.\\
\cref{sec:selftor} & $X_{-2i}\otimes Y_{-i}$, with $Y_i$ or $Y_{i+1}$ & Fix the syzygy indices, take the limit in $i$, then increase the homological degree.\\
\bottomrule
\end{tabularx}
\caption{The four index regimes.}\label{tab:regimes}
\end{table}

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}X l@{}}
\toprule
Result & Conclusion & Principal inputs\\
\midrule
\ref{prop:socle3} & freeness for $\mm^4=0$ & \ref{lem:tate}, \ref{thm:finiteness}, \ref{lem:divergence}, \ref{lem:widely}\\
Theorem A & Hilbert series, Koszulness, strict covers & \ref{lem:widely}, \ref{lem:uniform}, \ref{lem:fourfactors}, \ref{lem:headsocle}\\
\ref{prop:subrep}, \ref{cor:subrepL} & subspace bounds & Theorem A, \ref{lem:probes}, \ref{prop:Lin}\\
\ref{thm:C} & exact linear complexes, recurrent ranks & Theorem A, \ref{lem:probes}, \ref{lem:probefilt}\\
\ref{thm:ends}, \ref{lem:twofactor} & comparison of the two ends & \ref{cor:subrepL}, \ref{lem:psi}, \ref{lem:rfss}\\
\ref{thm:perp} & Tor vanishing between $\cA^+$ and $\cA^-$ & \ref{thm:C}, \ref{thm:ends}, \ref{prop:subrep}\\
\ref{thm:separation}, \ref{thm:selftor} & no morphisms between $\cD^\pm$; nonzero self-Tor & \ref{thm:C}, \ref{lem:twofactor}, \ref{lem:filtcomp}\\
\ref{prop:D0D1} & growth tests for $D^0$ and, on one side, $D^1$ & \ref{thm:perp}, \ref{lem:clifford}\\
\ref{prop:tworows} & two pieces of the local Yoneda module & Theorem A, \ref{lem:rfss}, \ref{prop:D0D1}, \ref{lem:rows}\\
\ref{lem:noD3}, \ref{thm:duality} & duality on $\cA^\pm$ and finite length & \ref{thm:separation}, \ref{thm:selftor}, \ref{prop:tworows}\\
\ref{cor:h1h0} & the inequality $d\ge0$ & \ref{thm:duality}, \ref{lem:hj}, \ref{prop:abstract}\\
\ref{thm:localbound} & $\len_R\Ext^1_R(M,M)\ge1$ & Theorem A, \ref{lem:rfss}, \ref{cor:h1h0}\\
\bottomrule
\end{tabularx}
\caption{Principal dependencies.}\label{tab:deps}
\end{table}

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}l X@{}}
\toprule
Symbol & Meaning\\
\midrule
$D$, $\len$, $\mu$, $\len(R)$, $e$ & $\Hom_R(-,R)$; length; minimal number of generators; length of $R$; $\dim_k\mm/\mm^2$\\
$X_p$, $Y_p$, $b_p$, $c_p$ & $\Omega^pM$, $\Omega^pDM$ (cuts of the minimal complete resolutions); $\mu X_p$, $\mu Y_p=b_{-p-1}$\\
$G$, $A_p$, $B_p$, $U^\flat$ & $\gr R$; $\gr X_p$, $\gr Y_p$; the graded dual with $(U^\flat)_j=(U_{3-j})^*$\\
$Q$, $a$, $\lambda$ & $Q(z)=1+az+z^2$; the integer of Theorem~A; the larger root of $x^2-ax+1$\\
$\Av$, $r_j$, $\nu$ & means and rates (\cref{sec:means}); the growth rate of $c_p$ (equal to $\lambda$ by \cref{lem:equalrates})\\
$Z_{34}$, $T_I$, $T^-_I$ & $Z_3\otimes_RZ_4$ in \cref{sec:two}; three-factor probes (\cref{sec:probes})\\
$N_i$, $N'_i$; $h$, $h_I$, $h_i$, $h'_i$ & two-factor probes (\cref{sec:separation,sec:selftor}); products of head dimensions\\
$L_p$, $W(p)$, $L^\pm$ & linear part of $d_p$; normalized image at $p$; germs of the two ends\\
$\cC^\pm$, $\cD^\pm$, $\cA^\pm$ & tested germs (\cref{def:C}); closures of $L^\pm$ with and without all subobjects and quotients (\cref{def:AD})\\
$\Theta$, $\cH$, $J$ & translation of germs, equal to $\Omega(1)$ in $\cH$; graded stable category of $G$; $J=\Theta^4$\\
$h_j$, $d$ & $\dim_k\Hom_\cH(X,Y[j])$; $d=h_1-h_0$ (\cref{sec:inequality})\\
$E$, $q$, $\iota$ & the Yoneda algebra $G^!$; $q(t)=Q(-t)$; reversal of words\\
$P_U$, $D^jP$, $\Xi$, $\Psi$ & $\Ext^*_G(U,k)$; $H^j\mathbf R\Hom_E(P,E)$; $D^2P$ and $D^3P$ in \cref{sec:local,sec:concentration}\\
$\pi$, $\bP(\cC^\pm)$ & germ of an $E$-module; transposed module germs of objects of $\cC^\pm$ (\cref{sec:germmodules})\\
$\lie$, $\Pi$, $\kappa$, $\Cl$, $\theta_U$ & Lie algebra of $E$; $\Sym(\lie_2)$; algebraic closure of $\operatorname{Frac}\Pi$; generic Clifford algebra; the test map~\eqref{eq:theta}\\
\bottomrule
\end{tabularx}
\caption{Notation.}\label{tab:notation}
\end{table}
\section{Complete resolutions and socle degree three}\label{sec:prelim}

This section is self-contained apart from the proof of \cref{thm:finiteness}, which is given in \cref{app:finiteness}. It sets up complete resolutions and Tate duality, shows that rigidity together with eventual vanishing forces the ranks to diverge, bounds tensor products of widely separated syzygies, and proves \cref{thm:main} when $\mm^4=0$.

\subsection{Conventions}\label{sec:conventions}
All modules are finitely generated unless stated otherwise. Over an Artinian local ring $(R,\mm,k)$ we write $\len U$ for the length of $U$, call $U/\mm U$ its \emph{head}, and put $\mu U=\dim_k(U/\mm U)$. The socle is $\soc U=(0:_U\mm)$ and $\type U=\dim_k\soc U$. The module $U$ is \emph{rigid} if $\Ext^1_R(U,U)=0$, and \emph{reduced} if it has no nonzero free summand. The radical filtration gives $\gr U=\bigoplus_{j\ge0}\mm^jU/\mm^{j+1}U$, a graded module over $G=\gr R$. For a graded vector space $V$ with finite-dimensional components, $H_V(z)$ is its Hilbert series and $V(d)_j=V_{j+d}$. The Betti numbers $\beta^R_j(U)$ are the ranks of a minimal free resolution, and $P^R_U(z)=\sum_{j\ge0}\beta^R_j(U)z^j$.

\subsection{Complete resolutions and Tate duality}\label{sec:complete}
In this subsection $R$ is Artinian Gorenstein. Then $D=\Hom_R(-,R)$ is an exact duality that preserves length. Indeed $R$ is the injective hull of $k$, and biduality follows from biduality for $k$ by induction on length. In particular $\mu(DU)=\type U$. Write $\sHom_R(U,V)$ for the quotient of $\Hom_R(U,V)$ by the maps that factor through a finite free module. In the stable category with these morphisms, the syzygy functor $\Omega$ is an equivalence. Its inverse $[1]=\Omega^{-1}$ takes the cokernel of an embedding into an injective hull; see~\cite{Bu} for the description of this category by complete resolutions.

\emph{Cuts.} Let $M$ be reduced. Splice a minimal free resolution of $M$ to the dual of a minimal free resolution of $DM$. The splice is minimal, since a map $M\to R$ with a unit in its image would split off a copy of $R$. This gives a two-sided exact complex $F$ of finite free modules with $d_i\colon F_i\to F_{i-1}$ and $\im d_0\cong M$. We call the images the \emph{cuts} of $F$ and put
\[
X_i=\im d_i=\Omega^iM,\qquad b_i=\mu X_i=\rank_RF_i .
\]
Each $X_i$ is reduced, since $\soc R$ kills $\mm F_{i-1}$. By minimality $X_i=\ker d_{i-1}$ contains $\soc F_{i-1}$, so $F_{i-1}$ is its injective hull. This justifies the notation $\Omega^i$ also for $i<0$. The reversed dual complex has the term $DF_{-i-1}$ in degree $i$ and the differential $Dd_{-i}$. Its cuts and ranks are
\begin{equation}\label{eq:cuts}
Y_i=DX_{-i}=\Omega^iDM,\qquad c_i=\mu Y_i=b_{-i-1}.
\end{equation}

\emph{Tate cohomology.} Put $\hExt^n_R(M,V)=H^n\Hom_R(F,V)$ for $n\in\Z$. The cycles in degree $n$ are the maps on $F_n$ that factor through $X_n$. The boundaries are the maps on $X_n$ that extend to $F_{n-1}$; since free modules are injective, these are exactly the maps that factor through a free module. Thus
\begin{equation}\label{eq:tatehom}
\hExt^n_R(M,V)\cong\sHom_R(\Omega^nM,V).
\end{equation}
For $n>0$ this is ordinary $\Ext^n_R(M,V)$. Free summands in either argument may be discarded in these statements.

The following duality is the form of the Auslander--Reiten formula familiar from symmetric algebras~\cite{ARS,Bu}. Its proof uses only the duality over $R$, so no coefficient field is needed.

\begin{lemma}[Tate duality]\label{lem:tate}
For all finite $R$-modules $U,V$ and all $n\in\Z$ there are isomorphisms
\[
D\,\hExt^n_R(U,V)\cong\hExt^{-n-1}_R(DU,DV)\cong\hExt^{-n-1}_R(V,U).
\]
Let $M$ be reduced. For $n>0$, the isomorphism classes of $\Tor^R_n(X_i,X_j)$ and of $\Tor^R_n(Y_i,Y_j)$ depend only on $i+j$. If $\Ext^n_R(M,M)=0$ for $n\ge N_0$, where $N_0\ge1$, then the Tate self-extensions of $M$ and of $DM$ vanish outside $[-N_0,N_0-1]$, and for all $i,j\in\Z$
\begin{equation}\label{eq:mixedtor}
\Tor^R_n(X_i,Y_j)=0\qquad\text{if } n>0 \text{ and } i+j+n\notin[-N_0,N_0-1].
\end{equation}
\end{lemma}

\begin{proof}
\emph{Duality.} Take $U$ reduced, with minimal complete resolution $F$. The isomorphisms
\[
D\Hom_R(F_n,V)\cong F_n\otimes_RDV\cong\Hom_R(DF_n,DV)
\]
identify the dual of the Hom differential with the Hom differential on the reversed dual resolution of $DU$, in which $DF_n$ has index $-n-1$. Since $D$ is exact, this gives the first isomorphism. For any integer $r$, dualizing stable maps from $\Omega^rDU$ to $DV$ gives stable maps from $V$ to $\Omega^{-r}U$. Applying $\Omega^r$ to both arguments and using~\eqref{eq:tatehom} gives the second isomorphism.

\emph{Dependence on $i+j$.} The cover sequences give, for $n>0$,
\[
\Tor^R_n(X_{i+1},X_{j-1})\cong\Tor^R_{n+1}(X_i,X_{j-1})\cong\Tor^R_n(X_i,X_j).
\]
Iterating proves the claim for the $X$'s, and the same argument applies to the $Y$'s.

\emph{Vanishing range.} For $U=V=M$, duality carries vanishing in degrees at least $N_0$ to vanishing in degrees at most $-N_0-1$. Dualizing stable maps also identifies the self-extensions of $DM$ and $M$ in each degree. Finally, tensor--Hom adjunction and~\eqref{eq:cuts} give, for $n>0$,
\[
D\Tor^R_n(X_i,Y_j)\cong\Ext^n_R(X_i,X_{-j})\cong\sHom_R(\Omega^{i+n}M,\Omega^{-j}M)\cong\hExt^{i+j+n}_R(M,M),
\]
which proves~\eqref{eq:mixedtor}.
\end{proof}

Throughout the paper, \emph{mixed Tor vanishing} refers to~\eqref{eq:mixedtor}.

\subsection{Rigid modules of bounded length}\label{sec:finiteness}
The following finiteness theorem is used only in \cref{lem:divergence}. In equal characteristic it follows from Voigt's lemma~\cite{Vo} and the classical argument with varieties of module structures, as in~\cite[proof of Theorem~1]{CW}. For related finiteness results on semidualizing complexes see~\cite{NSW}. The proof in \cref{app:finiteness} also covers mixed characteristic.

\begin{theorem}\label{thm:finiteness}
Let $(R,\mm,k)$ be a commutative Artinian local ring. For each integer $B\ge0$ there are only finitely many isomorphism classes of rigid $R$-modules of length at most $B$.
\end{theorem}

\subsection{Divergence of the ranks}\label{sec:divergence}
For the rest of this section $R$ is Artinian Gorenstein and $\len(R)$ denotes its length. Recall the cover sequences
\begin{equation}\label{eq:cover}
0\to X_{p+1}\to F_p\to X_p\to0,\qquad F_p=R^{b_p},
\end{equation}
and the corresponding sequences for the $Y_p$. The inclusions $\soc F_p\subseteq X_{p+1}\subseteq\mm F_p$ give $b_p\le\len X_{p+1}\le\len(R)b_p$. Since $\mu U\le\len U\le\len(R)\mu U$, we get
\begin{equation}\label{eq:rankbounds}
\len(R)^{-1}b_p\le b_{p+1}\le\len(R)\,b_p,
\end{equation}
and the same bounds for the $c_p$.

Gasharov and Peeva~\cite{GP} constructed modules over Artinian local rings with bounded Betti numbers whose resolutions are not eventually periodic. In the next proof, rigidity turns boundedness of the ranks, even along a subsequence, into a stable period.

\begin{lemma}[Divergence]\label{lem:divergence}
Let $M$ be reduced, nonzero and rigid. If $\Ext^n_R(M,M)=0$ for all $n\gg0$, then $b_p$ and $c_p$ are positive for every $p$ and tend to infinity as $|p|\to\infty$.
\end{lemma}

\begin{proof}
Since $b_0>0$, positivity follows from~\eqref{eq:rankbounds} and~\eqref{eq:cuts}. Each $X_p$ is rigid by~\eqref{eq:tatehom}, since $\Omega$ is an equivalence of the stable category. Suppose $b_p$ is bounded on an infinite set of indices. Then the lengths of the $X_p$ are bounded there, and \cref{thm:finiteness} gives an infinite subset on which all $X_p$ are isomorphic. Choose $p<q$ in it with $q-p$ arbitrarily large. Applying $\Omega^{-p}$ gives a stable isomorphism $\Omega^{q-p}M\cong M$. Its class in $\Ext^{q-p}_R(M,M)$ is nonzero, since the identity of the nonprojective module $M$ does not factor through a free module. This contradicts eventual vanishing. The statement for $c_p$ follows from~\eqref{eq:cuts}.
\end{proof}

\subsection{Tensor products of widely separated syzygies}\label{sec:widely}
Write $H_n(U_1,\dots,U_t)$ for the homology in degree $n$ of $U_1\Lt_R\cdots\Lt_RU_t$, in homological indexing. For any $t$ syzygies from the two families and any $n\ge0$,
\begin{equation}\label{eq:Hbound}
\len H_n(U_1,\dots,U_t)\le\len(R)^{n+1}\binom{n+t-1}{t-1}\prod_{\alpha=1}^t\mu U_\alpha .
\end{equation}
Indeed, the degree-$n$ term of the tensor product of the minimal free resolutions is indexed by the ways of writing $n$ as a sum of $t$ nonnegative integers, and each corresponding free rank is at most $\len(R)^n\prod_\alpha\mu U_\alpha$ by~\eqref{eq:rankbounds}.

\begin{lemma}\label{lem:widely}
Suppose $M$ is reduced and $\Ext^n_R(M,M)=0$ for $n\ge N_0$. Fix $n>0$ and integers $d_1,\dots,d_4$. For $i,j\ge0$ put
\[
U_1=X_{i+d_1},\quad U_2=X_{-i+d_2},\quad U_3=Y_{j+d_3},\quad U_4=Y_{-j+d_4}.
\]
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For fixed $p$, the lengths of $H_n(X_p,U_3,U_4)$ are bounded in $j$, and those of $H_n(Y_p,U_1,U_2)$ are bounded in $i$.
\item There is a constant $C$ independent of $i,j$ such that, for $l=3,4$ and each $i$,\[\len H_n(U_1,U_2,U_l)\le C\mu U_l\]for all $j$ sufficiently large in terms of $i$.
\item There are constants $C$ independent of $i,j$ and $C_i$ independent of $j$ such that\[\len H_n(U_1,U_2,U_3,U_4)\le C_i+C\,(\mu U_3)(\mu U_4).\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Transfer of one step.} Let $A_h$ and $B_l$ be syzygies in either family and $W$ a derived tensor product of further factors. The two covers give connecting maps
\[
H_n(A_{h+1},B_l,W)\longleftarrow H_{n+1}(A_h,B_l,W)\longrightarrow H_n(A_h,B_{l+1},W).
\]
By the adjacent terms of the long exact sequence, the sum of the lengths of the kernel and cokernel of the left map is at most $(\mu A_h)\bigl(\len H_{n+1}(B_l,W)+\len H_n(B_l,W)\bigr)$. For the right map interchange $A_h$ and $B_l$. The sum of the two bounds controls the absolute difference of the lengths at the two ends.

(1) Take $W=X_p$ and transfer a step between the $Y$ indices, reducing $j$ by one. The shorter products in the bounds are mixed pairs in degrees $n$ and $n+1$, whose index sums plus degree have the form $\pm j$ plus fixed integers. By~\eqref{eq:mixedtor} the bounds vanish beyond a threshold depending on $p,n,d_3,d_4,N_0$, so the length is constant beyond that threshold. Interchanging the families gives the other bound.

(2) Take $W=U_l$ and transfer $i$ steps between the $X$ indices, ending at $d_1,d_2$. For fixed $i$, all mixed pairs in these finitely many comparisons vanish in degrees $n,n+1$ once $j$ is large, again by~\eqref{eq:mixedtor}. At the final indices~\eqref{eq:Hbound} gives the bound.

(3) Repeat the $i$ transfers with $W=U_3\Lt_RU_4$. At fixed $i$, the shorter products consist of one fixed $X$-syzygy and the two $Y$-factors. By~(1) in degrees $n$ and $n+1$, the errors summed over all steps are at most some $C_i$ independent of $j$. At the final indices~\eqref{eq:Hbound} gives the bound $C(\mu U_3)(\mu U_4)$.
\end{proof}

\subsection{Freeness when the fourth power vanishes}\label{sec:socle3}

\begin{proposition}\label{prop:socle3}
Let $(R,\mm,k)$ be a commutative Artinian Gorenstein local ring with $\mm^4=0$. If a finite $R$-module $M$ is rigid and $\Ext^n_R(M,M)=0$ for all $n\gg0$, then $M$ is free.
\end{proposition}

\begin{proof}
Remove the free summands and suppose $M\neq0$. Its ranks diverge by \cref{lem:divergence}. For $i,j>0$ put
\[
Z=X_i\otimes_RX_{-i}\otimes_RY_j\otimes_RY_{-j}.
\]

\emph{Step 1: a zero map.} In the order shown, replace each factor by the free module containing it, using the inclusions of~\eqref{eq:cover} and of the dual covers. Each inclusion lands in $\mm$ times a free module, so the composite lands in $\mm^4$ times a free module and is zero. Hence $\len Z$ is at most the sum of the lengths of the kernels of the four steps.

\emph{Step 2: the kernels.} At each step the kernel is bounded in length by the first Tor of the preceding syzygy with the ordinary product of the remaining factors, times the free rank already inserted. For a module $U$ and a complex $W$ in nonnegative degrees, the map $H_1(U\Lt_RW)\to\Tor^R_1(U,H_0(W))$ is onto: the truncation triangle for $W\to H_0(W)$ has fibre $\tau_{\ge1}W$, and $H_0(U\Lt_R\tau_{\ge1}W)=0$. So the first three kernel lengths are bounded, in order, by
\[
\len H_1(X_{i-1},X_{-i},Y_j,Y_{-j}),\qquad b_{i-1}\,\len H_1(X_{-i-1},Y_j,Y_{-j}),\qquad b_{i-1}b_{-i-1}\,\len\Tor^R_1(Y_{j-1},Y_{-j}).
\]
The fourth map is injective.

\emph{Step 3: the bounds.} By \cref{lem:widely}(3) the first bound is at most $C_i+Cc_jc_{-j}$ with $C$ independent of $i,j$. For fixed $i$ the second bound is bounded in $j$ by \cref{lem:widely}(1). The third is independent of $j$ by \cref{lem:tate}. Since reduction modulo $\mm$ commutes with tensor products, after enlarging $C_i$,
\[
b_ib_{-i}c_jc_{-j}=\mu Z\le\len Z\le C_i+Cc_jc_{-j}.
\]
Fix $i$, divide by $c_jc_{-j}$ and let $j\to\infty$. This gives $b_ib_{-i}\le C$ for every $i$, contrary to \cref{lem:divergence}.
\end{proof}

\begin{example}[The B\"ohmler--Marczinzik module]\label{ex:BM}
Take the ring $R$ and the module $M$ of B\"ohmler and Marczinzik~\cite[\S{}3]{BM} over $k=\F_2$. Their Hilbert functions are $(1,14,14,1)$ and $(2,25,4)$. The length of $M$ is $31$ and that of $R$ is $30$, so $M$ is not free. The first two self-extension groups vanish. Write $e_n=\dim_k\Ext^n_R(M,M)$, summed over internal degrees.
To see that $e_n>0$ for every $n\ge3$ we need only the two Hilbert functions and the generation of $M$ in degree zero. In a minimal graded resolution $F$ of $M$, the generators of $F_n$ have degree at least $n$; let $a_n$ count those of degree exactly $n$. Then $a_0=2$ and $a_1=2\cdot14-25=3$. For $n\ge1$ the degree-$(n+1)$ cycles in $F_n$ inject into $\ker d_n/\mm\ker d_n$, since $\ker d_n\subseteq\mm F_n$. The linear multiples of the degree-one generators span $R_1^{a_1}$ and map into $\ker(R_2^2\to M_2)$. Thus
\[
a_2\ge14\cdot3-(14\cdot2-4)=18.
\]
For $n\ge2$, minimality places the images of the degree-$n$ generators in $R_1^{a_{n-1}}$. Their linear multiples map into $R_2^{a_{n-1}}$, so $a_{n+1}\ge14a_n-14a_{n-1}$. Since $a_2\ge6a_1$, we get $a_3\ge(14-14/6)a_2\ge11a_2$, and inductively $a_n\ge11a_{n-1}$ for $n\ge3$.

The cochains of internal degree $2-n$ in $\Hom_R(F_n,M)$ form a space of dimension $4a_n$. All are cocycles since $M_{>2}=0$. Coboundaries are determined by the values in $M_1$ on the degree-$(n-1)$ generators of $F_{n-1}$, since $\mm M_2=0$. Consequently
\[
e_n\ge4a_n-25a_{n-1}\ge19a_{n-1}>0\qquad(n\ge3).
\]
\Cref{thm:main} and \cref{prop:socle3} do not depend on these computations.
\end{example}
\section{Tools}\label{sec:tools}

This section collects four devices used repeatedly later: averaged lengths of tensor products, a comparison principle for filtered complexes, spectral sequences of radical filtrations, and duality in the graded stable category of $G$. Proofs that are routine but long are deferred to the appendices.

Throughout the proofs of Theorems~A--D, that is, from here to the end of \cref{sec:contradiction}, we assume Hypothesis~(H) of \cref{sec:strategy}. Thus $(R,\mm,k)$ is Artinian Gorenstein with $\mm^5=0$, and $M$ is indecomposable, nonfree, satisfies $\Ext^n_R(M,M)=0$ for $n\ge N_0$, and has $b_p\to\infty$ as $|p|\to\infty$. We keep the notation of \cref{sec:prelim} and put $e=\dim_k\mm/\mm^2$. The module $DM$ also satisfies~(H): it is indecomposable and nonfree, $\Ext^n_R(DM,DM)\cong\Ext^n_R(M,M)$, and $c_p=b_{-p-1}$. Once divergence is given, the argument of \cref{prop:socle3} uses only~(H) and shows that $\mm^4\neq0$.

\subsection{Means, rates and the averaging functional}\label{sec:means}
Part~I computes the length of a tensor product of four syzygies, per generator, in two ways. The cover sequences predict $\len(R)/\prod_j(1+r_j)$, where $r_j$ is the growth rate of the $j$th factor; the radical filtration gives one, since $\mm^5=0$. Both computations hold only on average over windows of indices, and the definitions below make this precise. Two routine proofs are deferred to \cref{app:means}.

\begin{definition}[Weights and rates]\label{def:weights}
Let $U_i$ be one of the families $X_i$ or $Y_i$, and put $v_i=\mu U_i$. A \emph{weight sequence} for this family is a family of nonnegative reals $w_{m,i}$, indexed by stages $m\ge1$ and $i\in\Z$, with finite support in $i$ for each $m$ and with $\sum_iw_{m,i}v_i=1$. It has \emph{rate} $r>0$ if
\begin{equation}\label{eq:rate}
\sum_i|w_{m,i-1}-r\,w_{m,i}|\,v_i\longrightarrow0\qquad(m\to\infty).
\end{equation}
\end{definition}

Rate $r$ means that, on average, moving the index up by one multiplies $\mu U_i$ by $r$. We suppress $m$ when the stage is clear.

Consider a finite list of families $U^{(j)}$, each with its own weight sequence, and a subset $J$ of the list. Write $Z_j=U^{(j)}_{i_j}$ and $N_J=\prod_{j\in J}\mu Z_j$. For a real function $f$ of $\mathbf i=(i_j)_{j\in J}$ define its \emph{mean}
\[
M^J_mf=\sum_{\mathbf i\in\Z^J}f(\mathbf i)\prod_{j\in J}w^{(j)}_{m,i_j}.
\]
Thus $M^J_mN_J=1$, and $M^J_mf$ is the expectation of $f/N_J$ for the probability weights $N_J\prod_jw^{(j)}_{m,i_j}$. For $J=\emptyset$ the mean of a constant is that constant. An index held fixed is not in $J$.

\begin{definition}[The averaging functional]\label{def:Av}
Fix a nonprincipal ultrafilter $\mathfrak U$ on $\{1,2,3,\dots\}$. Whenever the stage means $M^J_mf$ are bounded, we put
\[
\Av_Jf=\lim_{m\to\mathfrak U}M^J_mf .
\]
We omit $J$ when the moving indices are clear. A nonnegative function $f$ is \emph{negligible} if $\Av f=0$. The means are bounded in particular when $|f|\le CN_J$, which holds for every function below except the further functions prescribed in \cref{lem:fourfactors}; for those, the proof of \cref{lem:fourfactors} shows that the means tend to zero.
\end{definition}

The ultralimit is linear, monotone and multiplicative on bounded sequences, and it equals the ordinary limit whenever that exists. Hence $\Av$ is a positive linear functional with $\Av N_J=1$, every limit established along the stages is preserved, and no passage to subsequences is ever needed. Since only countably many functions occur below, one could instead pass once to a subsequence of stages along which all their means converge, by diagonal selection; the rules of \cref{lem:meanrules} then give the limits of shifts and products. The ultrafilter only spares this bookkeeping.

\begin{lemma}[Rules for means]\label{lem:meanrules}
Suppose the weight sequences in the list have rates $r_j$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Shift)} If $|f|\le CN_J$, then for every fixed $\mathbf h\in\Z^J$
\[
M^J_mf(\mathbf i+\mathbf h)-\Bigl(\prod_{j\in J}r_j^{h_j}\Bigr)M^J_mf\longrightarrow0,
\qquad\text{so}\qquad \Av f(\cdot+\mathbf h)=\prod_{j\in J}r_j^{h_j}\,\Av f.
\]
\item \textup{(Independence)} For disjoint $J,J'$ and functions $f,g$ of the respective indices, $M^{J\cup J'}_m(fg)=(M^J_mf)(M^{J'}_mg)$, so $\Av(fg)=\Av f\cdot\Av g$.
\item \textup{(Bounded means)} For fixed $n\ge0$, the rank of the degree-$n$ term of the tensor product of minimal resolutions of the $Z_j$, and the length of its degree-$n$ homology, are bounded by a constant times $N_J$. The same holds for fixed translates of the indices and with the resolution of a fixed finite module included.
\end{enumerate}
\end{lemma}

\begin{lemma}[Uniform growth]\label{lem:uniform}
For $v_i=b_i$ or $v_i=c_i$ there is a real number $r\ge1$ such that
\[
\frac1n\log\frac{v_{i+n}}{v_i}\longrightarrow\log r\qquad\text{uniformly in } i\ge0 .
\]
In particular $v_n^{1/n}\to r$.
\end{lemma}

\begin{proof}
Put $s_n=\sup_{i\ge0}\log(v_{i+n}/v_i)$ and $t_n=\inf_{i\ge0}\log(v_{i+n}/v_i)$. The sequences $s_n$ and $-t_n$ are subadditive, so $s_n/n$ and $t_n/n$ have limits $s,t\in[-\log\len(R),\log\len(R)]$ by~\eqref{eq:rankbounds}. Restricting to $i\ge d$ for a fixed $d$ does not change either limit, since translating both endpoints by $d$ changes the logarithm by at most $2d\log\len(R)$.

\emph{Every intermediate rate is realized.} Suppose $t<\log r<s$ and choose $\delta>0$ with $t<\log r-\delta<\log r+\delta<s$. Given $d\ge0$ and $B>1$, take $n$ so large that $n\delta>\log B$ and that the restricted supremum divided by $n$ exceeds $\log r+\delta$. Then for some $i\ge d$ the ratio of the values of $v_hr^{-h}$ at $h=i+n$ and $h=i$ is at least $B$. Restrict next to indices beyond $i+n$. Using the restricted infimum, and possibly a larger $n$, gives a later interval on which the ratio of the final to the initial value is at most $1/B$. On the interval spanning both, each endpoint value of $v_hr^{-h}$ is therefore at most $1/B$ times the maximum. Take weights proportional to $r^{-h}$ on this interval. Only the left endpoint and the index just beyond the right endpoint contribute to~\eqref{eq:rate}. The normalizing sum is at least the maximum of $v_hr^{-h}$ on the interval, so by~\eqref{eq:rankbounds} the total error is at most $(r+\len(R))/B$. Letting $B\to\infty$ gives weights of rate $r$.

\emph{No interval of rates.} Take a finite list of distinct rates $r_j$ obtained in this way, and use product weights for the associated syzygies. For a subset $J$ let $f_n(J)$ be the stage-$m$ mean of the length of the degree-$n$ homology of their derived tensor product, the empty product being $R$. Tensor the cover sequence of the factor $j\in J$ with the remaining factors in the derived category. The free rank in the cover has mean one, and the shift and independence rules of \cref{lem:meanrules} apply, so for $n>0$ the long exact sequence gives
\begin{equation}\label{eq:fnrec}
|f_{n+1}(J)-r_jf_n(J)|\le f_{n+1}(J\setminus\{j\})+f_n(J\setminus\{j\})+o(1).
\end{equation}
We show by induction on $|J|$ that $f_n(J)\to0$ for every $n>0$. For $|J|\le1$ the positive homology is zero. For $|J|\ge2$ choose distinct $j,l\in J$. By induction the right side of~\eqref{eq:fnrec} tends to zero for $j$ and for $l$. Subtracting gives $(r_j-r_l)f_n(J)\to0$, and distinctness completes the induction.

In degree zero, the end of the same long exact sequence gives
\begin{equation}\label{eq:f0rec}
(1+r_j)f_0(J)=f_0(J\setminus\{j\})+o(1),
\end{equation}
because the kernel of the map from the shifted term to the free term is bounded in length by the first homology of the full product. Thus $f_0(J)\to\len(R)/\prod_{j\in J}(1+r_j)$. The generator number of the ordinary tensor product is the product of those of the factors, so $f_0(J)\ge1$. Since $t\ge-\log\len(R)$, every $r_j\ge1/\len(R)$, and therefore $(1+1/\len(R))^{|J|}\le\len(R)$. An interval of positive length would give lists of arbitrary size. Hence $s=t$, and the bounds by the supremum and infimum give uniform convergence with $r=\exp(s)$. Taking $i=0$ gives $v_n^{1/n}\to r$, and $r\ge1$ since $v_n\ge1$.
\end{proof}

We write $\lambda$ and $\nu$ for the limits of $b_n^{1/n}$ and $c_n^{1/n}$. For negative indices, $b_i=c_{-i-1}$ and $c_i=b_{-i-1}$ by~\eqref{eq:cuts}. So, as the index increases on the negative half, $b_i$ changes at rate $\nu^{-1}$ and $c_i$ at rate $\lambda^{-1}$.

\begin{lemma}[Windows]\label{lem:windows}
Let $v_i$ be one of $b_i$ $(i\ge0)$, $b_i$ $(i\le0)$, $c_i$ $(i\ge0)$, $c_i$ $(i\le0)$, with rate $r=\lambda,\nu^{-1},\nu,\lambda^{-1}$ respectively. For every $\varepsilon>0$ there are $K\ge0$ and, for every center $i$ on the chosen half-line with $|i|\ge K$, nonnegative weights supported on $[i-K,i+K]$ with $\sum_hw_hv_h=1$ and $\sum_h|w_{h-1}-rw_h|v_h\le\varepsilon$.
\end{lemma}

Thus the widths of the windows may be fixed first and their centers chosen afterwards; this is how all weights in Part~I are built. \Cref{app:means} proves \cref{lem:meanrules,lem:windows}.

\subsection{Two comparison estimates}\label{sec:comparison}
The next two estimates control how lengths change when a derived tensor product is replaced by an ordinary one, and when a surjection of filtered modules is passed to associated graded modules.

\begin{lemma}[Truncation estimate]\label{lem:truncation}
Let $B$ be a complex of $R$-modules in nonnegative homological degrees with finite-length homology, and let $P$ be a complex of finite free $R$-modules in nonnegative degrees. Put $\epsilon_n=\sum_{v=1}^n\len H_v(B)\,\rank P_{n-v}$. Then the map $B\otimes_RP\to H_0(B)\otimes_RP$ induces on $H_n$ a map whose kernel and cokernel have lengths at most $\epsilon_n$ and $\epsilon_{n-1}$.
\end{lemma}

\begin{proof}
The fibre of $B\to H_0(B)$ has homology $H_v(B)$ in degrees $v\ge1$ and zero elsewhere. Filtering it by homological truncations, the degree-$n$ homology of its tensor product with $P$ has length at most $\sum_{v=1}^n\len\bigl(H_v(B)\otimes_RP_{n-v}\bigr)\le\epsilon_n$. The long exact sequence of the resulting triangle gives the bounds.
\end{proof}

Typically $B$ is a derived tensor product of some syzygies and $P$ resolves the others, so the lemma says that a derived subproduct may be replaced by the ordinary one at the cost of its higher homology.

\begin{lemma}[Filtered comparison]\label{lem:filtcomp}
Let $\varphi_i\colon U_i\to V_i$ be surjections of finite-length modules carrying finite decreasing filtrations into each other, with all filtrations starting and ending in a fixed finite range of indices, and let $h_i>0$. If the differences of the corresponding graded layer lengths are $o(h_i)$, then the kernel and cokernel of $\gr\varphi_i$ both have length $o(h_i)$. The same holds for a fixed finite direct sum of such maps if the hypothesis holds for the summed layer lengths.
\end{lemma}

\begin{proof}
Write $U_i^j,V_i^j$ for the filtration terms. The induced map $U_i/U_i^j\to V_i/V_i^j$ is onto, and its kernel has length $o(h_i)$ by summing the length differences below $j$. Compare the short exact sequences $0\to U_i^j/U_i^{j+1}\to U_i/U_i^{j+1}\to U_i/U_i^j\to0$ with their counterparts for $V_i$. The kernel in layer $j$ injects into the kernel at cutoff $j+1$, and the cokernel in that layer is a quotient of the kernel at cutoff $j$. Sum over the finitely many layers. For a direct sum, the kernel and cokernel of each summand are bounded by those of the sum.
\end{proof}

A surjection of filtered modules can fail to be surjective on associated graded modules, which is why the lemma is needed.

\subsection{Radical-filtration spectral sequences}\label{sec:rfss}
These spectral sequences are the second bridge between $R$ and $G$. They compare a local Hom or tensor complex with its graded counterpart, layer by layer.

Let $C=(C_n,\partial_n)_{n\ge0}$ be a complex of finite free $R$-modules that is \emph{minimal}, i.e.\ $\partial(C_n)\subseteq\mm C_{n-1}$. Its \emph{linear part} $\lin(C)$ is the complex of graded free $G$-modules with $\lin(C)_n=G(-n)\otimes_k\bar C_n$, $\bar C_n=C_n/\mm C_n$, whose differential is given by the matrices of $\partial$ modulo $\mm^2$, read in $G_1=\mm/\mm^2$. A chain map between minimal complexes induces a chain map of linear parts, by reducing its matrices modulo $\mm$.

\begin{lemma}[Radical-filtration spectral sequences]\label{lem:rfss}
Let $C$ be a minimal complex of finite free $R$-modules and $Y$ a finite $R$-module.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Hom)} Filter $K=\Hom_R(C,Y)$ by the layers $K^n_j=\Hom_R(C_n,\mm^jY)$. There is a convergent spectral sequence $E_s^{n,j}\Rightarrow H^n(K)$, $s\ge1$, with
\[
E_1^{n,j}=\Hom_k(\bar C_n,(\gr Y)_j),\qquad d_s\colon E_s^{n,j}\to E_s^{n+1,\,j+s}.
\]
The complex $(E_1,d_1)$ is $\Hom_G(\lin C,\gr Y)$, with $E_1^{n,j}$ its component of internal degree $j-n$.
\item \textup{(Tensor)} Filter $C\otimes_RY$ by the layers $C_n\otimes_R\mm^jY$. There is a convergent spectral sequence $E^s_{n,j}\Rightarrow H_n(C\otimes_RY)$ with
\[
E^1_{n,j}=\bar C_n\otimes_k(\gr Y)_j,\qquad d^s\colon E^s_{n,j}\to E^s_{n-1,\,j+s}.
\]
The complex $(E^1,d^1)$ is $\lin C\otimes_G\gr Y$, with $E^1_{n,j}$ its component of internal degree $n+j$.
\end{enumerate}
If $\lin C$ is exact in homological degrees $1,\dots,N$ and $U=H_0(\lin C)$, then for $0\le n\le N$
\[
E_2^{n,j}=\Ext^n_G(U,\gr Y)_{j-n},\qquad E^2_{n,j}=\Tor^G_n(U,\gr Y)_{n+j}.
\]
\end{lemma}

\begin{proof}
For~(a), put $F^jK=\Hom_R(C,\mm^jY)$. Since $\partial$ has entries in $\mm$, each $F^jK$ is a subcomplex, and the differential even maps $F^jK$ into $F^{j+1}K$. Moreover $F^0K=K$ and $F^5K=0$, since $\mm^5=0$, so this filtration has uniform finite bounds and its spectral sequence converges to $H^*(K)$. In the standard indexing, $E_0^{n,j}=\Hom_R(C_n,\mm^jY/\mm^{j+1}Y)=\Hom_k(\bar C_n,(\gr Y)_j)$, and the $r$th differential raises the filtration index $j$ by $r$ and the cohomological degree $n$ by one. The differential $d_0$ vanishes because $\partial$ maps $F^jK$ into $F^{j+1}K$; hence $E_1=E_0$, and $d_1$ is induced by $\partial$ modulo $\mm^2$, that is, by the linear part. The identification of $(E_1,d_1)$ holds because $\Hom_G(G(-n)\otimes_k\bar C_n,\gr Y)_{j-n}=\Hom_k(\bar C_n,(\gr Y)_j)$. Part~(b) is proved in the same way with the subcomplexes $F_j(C\otimes_RY)$ whose term in degree $n$ is $C_n\otimes_R\mm^jY$; again $F_0=C\otimes_RY$ and $F_5=0$. If $\lin C$ is exact in degrees $1,\dots,N$, its terms through degree $N+1$ begin a free resolution of $U$, and the cohomology of the Hom and tensor complexes in degrees at most $N$ computes $\Ext$ and $\Tor$.
\end{proof}

In our applications $\lin C$ is the linear part of a stretch of the complete resolution, which is exact by the strict covers of~(A2), or the linear part of a minimal resolution of $k$, which resolves $k$ over $G$ by~(A1). The first differential $d_1$ always involves only the linear part; the higher differentials $d_s$, $s\ge2$, raise the layer by at least two, and with only four or five layers this leaves very little room.

\subsection{The graded stable category}\label{sec:stable}
Let $G$ be a commutative graded Frobenius $k$-algebra with socle in degree four; by Theorem~A this applies to $G=\gr R$. Let $\cH$ be the stable category of finite graded $G$-modules with maps of internal degree zero, with $[1]=\Omega^{-1}$. For finite graded modules $U,V'$ and $n,c\in\Z$, write $\hExt^n_G(U,V')_c$ for the component of internal degree $c$ of graded Tate cohomology, computed from a graded complete resolution of $U$. The graded form of Auslander--Reiten duality for the symmetric algebra $G$ reads as follows; see~\cite{ARS,Ha} for duality in stable categories. We include the argument to fix the internal shift.

\begin{lemma}[Graded stable duality]\label{lem:stableduality}
There are natural isomorphisms
\begin{equation}\label{eq:stableduality}
\bigl(\hExt^n_G(U,V')_c\bigr)^*\cong\hExt^{-1-n}_G(V',U)_{4-c}.
\end{equation}
In particular the Serre functor of $\cH$ is $(4)[-1]$.
\end{lemma}

\begin{proof}
Discard free summands and take a graded complete resolution $F$ of $U$ with $U=\im(F_0\to F_{-1})$. The field dual of $\Hom_G(F_n,V')_c$ is $\Hom_G(V',F_n)_{4-c}$; for a single free summand this is the identification given by the multiplication pairing into $G_4\cong k$. The transposed differentials are postcomposition with the maps of $F$. In the term indexed by $n$, the cycles are the maps into $\ker(F_n\to F_{n-1})=\Omega^{n+1}U$, and the boundaries are the maps into this kernel that factor through graded free modules, since a free factor lifts through $F_{n+1}\to\Omega^{n+1}U$. So the homology is $\sHom_G(V',\Omega^{n+1}U)_{4-c}$, which gives~\eqref{eq:stableduality}. Taking $n=c=0$ identifies the Serre functor.
\end{proof}
\partheading{I}{The numerical profile}

Part~I proves Theorem~A. The idea is to compute the length of a tensor product of four syzygies in two ways.

\emph{Heuristic.} Take syzygies $Z_1,Z_2,Z_3,Z_4$ near $X_i,X_{-i},Y_j,Y_{-j}$. Every mixed index sum is near $\pm i\pm j$, so by mixed Tor vanishing the Tor between factors from different families vanishes in each fixed positive degree once $i$ and $j$ are large and far apart. For a single mixed pair $X_s,Y_t$ with signed indices, $D\Tor^R_n(X_s,Y_t)\cong\hExt^{s+t+n}_R(M,M)$ by \cref{lem:tate}. If $s+t\ge N_0$, all positive degrees vanish at once. If $s+t<0$, the degree $n=-(s+t)$ detects the stable identity of $M$. It is these negative sums that prevent a statement uniform in the degree. For fixed offsets within a family the index sum is constant, so in each fixed degree the Tor has bounded length, while the generator numbers diverge. After normalization by the generator numbers and averaging, the higher homology in each fixed degree is negligible. The ordinary tensor product $Z=Z_1\otimes_R\cdots\otimes_RZ_4$ therefore behaves like the derived one, and the cover sequences give $\len Z\approx\len(R)\,\mu Z/\prod_j(1+r_j)$, where $r_j$ is the growth rate of the $j$th factor. On the other hand each $Z_j$ lies in $\mm$ times a free module, so $Z$ maps to $\mm^4$ times a free module with small kernel. Since $\mm^5=0$, the kernel contains $\mm Z$, so $\len Z\approx\mu Z$. Comparing, $\len(R)=\prod_j(1+r_j)$. The same bookkeeping on radical layers and on homological degrees gives the Hilbert series of $G$ and the Betti numbers of $k$ (\cref{sec:four}). Keeping only two of the four factors then determines the individual ranks $b_p$ (\cref{sec:two}).

\section{Averaging four syzygies}\label{sec:four}

\subsection{The four families}
The four centers and the respective rates are
\begin{equation}\label{eq:rates4}
X_i,\quad X_{-i},\quad Y_j,\quad Y_{-j},\qquad (r_1,r_2,r_3,r_4)=(\lambda,\ \nu^{-1},\ \nu,\ \lambda^{-1}).
\end{equation}
The indices of the syzygies in a summand of a mean vary independently in windows about these centers. In particular the indices of the first two factors need not add to zero. Write $Z_1,\dots,Z_4$ for the four syzygies in such a summand.

\begin{lemma}[Four factors with negligible higher homology]\label{lem:fourfactors}
There is a sequence of product weights on four windows with centers and rates~\eqref{eq:rates4} such that the following hold.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every subset of the four factors, the homology lengths of its derived tensor product in each fixed positive degree are negligible.
\item The same holds for a fixed $X_p$ together with any subset of the two $Y$-factors, and for a fixed $Y_p$ together with any subset of the two $X$-factors.
\item For $(U,V)=(Z_1,Z_2)$ or $(Z_3,Z_4)$, the lengths of $\sHom_R(U,DV)$ and $\sHom_R(DU,V)$ are negligible.
\end{enumerate}
These statements allow any fixed translations of the indices, and in~(1) and~(2) any one derived subproduct may be replaced by its ordinary tensor product. Moreover, one may prescribe a countable family of further nonnegative functions $f$, each depending on a subset $J$ of the moving indices, and obtain $\Av_Jf=0$ for all of them, provided each satisfies
\begin{equation}\label{eq:prescribed}
\lim_{i\to\infty}\ \limsup_{j\to\infty}\ \frac{f(\mathbf h_J)}{N_J(\mathbf h_J)}=0
\end{equation}
for every fixed integer tuple $(d_1,\dots,d_4)$, where $\mathbf h_J$ is the subtuple with labels in $J$ of $(i+d_1,-i+d_2,j+d_3,-j+d_4)$.
\end{lemma}

\begin{proof}
\emph{Step 1: the quantities satisfy~\eqref{eq:prescribed}.} Fix the offsets and a positive degree $n$, and consider the quantities in~(1)--(3) before any subproduct is replaced. For each $i$, the mixed pairs have zero Tor in degree $n$ for large $j$, by~\eqref{eq:mixedtor}. For a pair from the same family, the length is constant by \cref{lem:tate}, since the two indices have a fixed sum, while the denominator tends to infinity by~(H2). For a fixed coefficient as in~(2), the mixed pair vanishes once its moving index is far enough from zero, and the triple has bounded length by \cref{lem:widely}(1).

Consider the triples of moving factors. For each fixed $i$, the lengths for the two $Y$-factors with one $X$-factor are bounded in $j$ by \cref{lem:widely}(1). For the two $X$-factors with one $Y$-factor the quotient in~\eqref{eq:prescribed} is at most $C/((\mu Z_1)(\mu Z_2))$ for large $j$, by \cref{lem:widely}(2). For all four factors the same bound holds with the additional term $C_i/\prod_l\mu Z_l$, by \cref{lem:widely}(3). The additional term tends to zero as $j$ grows with $i$ fixed, and $C/((\mu Z_1)(\mu Z_2))$ tends to zero as $i$ grows.

For~(3), write $U=\Omega^sA$ and $V=\Omega^tA$ with $A=M$ or $DM$. By~\eqref{eq:cuts} and simultaneous shifting of the arguments, the two stable Hom modules are isomorphic to $\sHom_R(\Omega^{s+t}A,DA)$ and $\sHom_R(DA,\Omega^{s+t}A)$. For fixed offsets $s+t$ is constant, while $(\mu U)(\mu V)\to\infty$. This gives~\eqref{eq:prescribed}.

\emph{Step 2: choice of weights.} Add all fixed translates of these functions and of the prescribed ones; they still satisfy~\eqref{eq:prescribed}, since the ratios of translated and untranslated generator numbers are bounded by~\eqref{eq:rankbounds}. Enumerate the resulting countable family. At stage $m$, use \cref{lem:windows} to choose the widths $K$ so that the four errors in~\eqref{eq:rate} are at most $1/m$, uniformly in the centers. Consider the first $m$ functions and all offsets in $[-K,K]^4$. By~\eqref{eq:prescribed}, choose $i>K+m$ so large that for these finitely many tests the upper limits in $j$ are less than $1/(2m)$. Then choose $j>i+2K+m$ so large that each quotient is at most $1/m$. Since $M^J_mN_J=1$, the mean of each of the first $m$ functions is at most $1/m$. Hence every function in the family has means tending to zero, and in particular $\Av$ vanishes on it. This works even when rates coincide.

\emph{Step 3: ordinary subproducts.} For a derived subproduct $B$, the map $B\to H_0(B)$ has as its fibre the truncation with homology $H_q(B)$ in degrees $q\ge1$. After tensoring with a connective free complex $P$ resolving the other factors, the degree-$n$ homology of the fibre has length at most $\sum_{q=1}^n\len H_q(B)\rank P_{n-q}$; to see this, filter by the homological truncations of the fibre. The mean of this bound tends to zero by independence, since the ranks in fixed degrees have bounded means. The long exact sequence gives the replacement by the ordinary product.
\end{proof}

We fix such weights once and for all in Part~I. All the functions to which we apply $\Av$ below form a countable family: they involve only fixed degrees, indices and translations.

\subsection{Length and Betti numbers}
For $J\subseteq\{1,2,3,4\}$ let $Z(J)=\bigotimes_{j\in J}Z_j$ over $R$, and put $N=\prod_{j=1}^4\mu Z_j$. The degree-zero recursion~\eqref{eq:f0rec} in the proof of \cref{lem:uniform} needs only the first-homology bound of \cref{lem:fourfactors}, whatever the rates. Thus
\begin{equation}\label{eq:avlength}
\Av\len Z(J)=\frac{\len(R)}{\prod_{j\in J}(1+r_j)}.
\end{equation}
Replacing each syzygy index by that index plus a fixed $p_j$, with the weights and normalization kept, multiplies this limit by $\prod_jr_j^{p_j}$.

\emph{Length of $R$.} In the full ordinary product $Z=Z(\{1,2,3,4\})$, apply the four inclusions of the syzygies into their preceding free modules, one at a time. At each step the kernel length is bounded by the first Tor of the preceding syzygy with the remaining ordinary product, times the ranks of the free modules already inserted. Its mean tends to zero by \cref{lem:fourfactors} and independence. So the composite has negligible kernel. Its image lies in $\mm^4$ times a free module, so $\mm^5=0$ implies that its kernel contains $\mm Z$. Since $\len Z=\mu Z+\len\mm Z$ and $\mu Z=N$, we get $1=\Av N=\Av\len Z$, and by~\eqref{eq:avlength}
\begin{equation}\label{eq:lengthR}
\len(R)=\prod_{j=1}^4(1+r_j).
\end{equation}

\emph{Betti numbers of $k$.} Take minimal free resolutions $P^{(j)}$ of the four factors and let $P$ be their total tensor complex. For $\mathbf p=(p_1,\dots,p_4)\in\N^4$ write $V_{\mathbf p}=\bigotimes_jP^{(j)}_{p_j}$, $|\mathbf p|=\sum_jp_j$ and $r^{\mathbf p}=\prod_jr_j^{p_j}$. By~\eqref{eq:rate},
\begin{equation}\label{eq:avrank}
\Av\rank V_{\mathbf p}=r^{\mathbf p}.
\end{equation}
The augmentation $P\to Z/\mm Z\cong k^N$ is surjective on $H_0$ with negligible kernel $\mm Z$, and the positive homology of $P$ has negligible length. Lift the augmentation to a comparison map $P\to B^{\oplus N}$, where $B$ is a minimal free resolution of $k$; this can be done term by term, since the source terms are free and the target is exact in positive degrees. The homology lengths of the cone are negligible in every fixed degree. They remain so after derived tensoring with $k$, by the truncation estimate in Step~3 of the proof of \cref{lem:fourfactors}, now with the fixed resolution $B$ and the sum starting at $q=0$. Both complexes are minimal, so their differentials vanish modulo $\mm$. Hence the kernel and cokernel of each comparison matrix modulo $\mm$ have negligible dimension. Comparing mean ranks in degree $n$ by~\eqref{eq:avrank} gives $\beta^R_n(k)=\sum_{|\mathbf p|=n}r^{\mathbf p}$, that is,
\begin{equation}\label{eq:Pk}
P^R_k(z)=\prod_{j=1}^4(1-r_jz)^{-1}.
\end{equation}
In particular $e=\sum_jr_j$. The inverse series has integer coefficients because $P^R_k(0)=1$. Reversing the inverse polynomial gives a monic integer polynomial with roots $r_j$ and constant term $\prod_jr_j=1$. Each $r_j$ is therefore an algebraic unit.

\subsection{A filtration by products of cover kernels}
For a fixed $\mathbf p$ let $K_j$ be the kernel of the cover $P^{(j)}_{p_j}\to\Omega^{p_j}Z_j$. Inside $V_{\mathbf p}$ let $F^dV_{\mathbf p}$ be the sum of the images of the tensor products obtained by replacing $d$ of the factors by the corresponding $K_j$, with $F^0V_{\mathbf p}=V_{\mathbf p}$ and $F^5V_{\mathbf p}=0$. By minimality $F^dV_{\mathbf p}\subseteq\mm^dV_{\mathbf p}$. For a subset $I$ let $\chi_I$ be its incidence vector. There are surjections
\begin{equation}\label{eq:layers}
\bigoplus_{|I|=d}\ \bigotimes_{j=1}^4\Omega^{p_j+(\chi_I)_j}Z_j\longrightarrow F^dV_{\mathbf p}/F^{d+1}V_{\mathbf p}.
\end{equation}
Indeed, for $j\in I$ use $K_j=\Omega^{p_j+1}Z_j$; in every other factor the map kills $K_j$ modulo $F^{d+1}V_{\mathbf p}$, so it factors through the quotient by that kernel.

Let $e_d(r)$ be the elementary symmetric function of degree $d$ in the four rates. By~\eqref{eq:avlength} and~\eqref{eq:lengthR}, the source in~\eqref{eq:layers} has mean length $r^{\mathbf p}e_d(r)$. The sum over $0\le d\le4$ is $\len(R)r^{\mathbf p}$, the mean length of $V_{\mathbf p}$. The differences in length between sources and targets are nonnegative and their sum is negligible, so every difference is negligible.

\emph{The Hilbert series of $G$.} For $\mathbf p=0$, the last two layers give $\len\mm^3\ge e_3(r)+e_4(r)=e+1$, since the rates come in reciprocal pairs and $V_0$ has mean rank one. The last layer alone gives $\len\mm^4\ge1$; this rules out $\mm^4=0$ independently of \cref{prop:socle3}. On the other hand $\mm^4\subseteq\soc R$ and $\mm^3\subseteq(0:_R\mm^2)=D(R/\mm^2)$, of lengths $1$ and $1+e$. So both bounds are equalities. The remaining middle coefficient is determined by~\eqref{eq:lengthR}, and
\begin{equation}\label{eq:HG}
H_G(z)=\prod_{j=1}^4(1+r_jz).
\end{equation}

\emph{Frobenius property.} By the symmetry of this series and duality, $\mm^{5-d}$ and $(0:_R\mm^d)$ have equal lengths for $0\le d\le5$, so the inclusion of the first in the second is an equality. Multiplication pairs $G_d$ and $G_{4-d}$ perfectly into $G_4=\soc R$, since the annihilator of $\mm^{4-d}$ is $\mm^{d+1}$. Thus $G$ is graded Frobenius. This is not automatic for Gorenstein $R$: over a discrete valuation ring $O$ with uniformizer $\pi$, the ring $O[y]/(\pi^5,\pi y,y^2-\pi^4)$ is Gorenstein with socle $(\pi^4)$, but the initial form of $y$ lies in the socle of its associated graded ring, in degree one. Comparing the cumulative lengths from~\eqref{eq:layers} and~\eqref{eq:HG} also gives, for all $\mathbf p,d$,
\begin{equation}\label{eq:Fd}
\Av\len\bigl(\mm^dV_{\mathbf p}/F^dV_{\mathbf p}\bigr)=0 .
\end{equation}

\subsection{Exactness of the linear part}\label{sec:koszul}
The \emph{linear part} $\lin(C)$ of a minimal free complex $C$ over $R$ is the complex over $G$ with generators in internal degree $n$ at step $n$ and differential matrices obtained by reducing the entries modulo $\mm^2$. A chain map between minimal complexes induces a chain map of linear parts by reducing its matrices modulo $\mm$. We show that $\lin(B)$ is exact in positive homological degrees.

Write $\bar V_{\mathbf p}=V_{\mathbf p}/\mm V_{\mathbf p}$. Composing the differentials in the distinct directions indexed by $I$, without the signs of totalization, gives a map $V_{\mathbf p+\chi_I}\to\mm^dV_{\mathbf p}$ for $|I|=d$. These maps induce
\begin{equation}\label{eq:linmap}
\bigoplus_{|I|=d}\bar V_{\mathbf p+\chi_I}\longrightarrow\mm^dV_{\mathbf p}/\mm^{d+1}V_{\mathbf p}.
\end{equation}
Their joint image before reduction is $F^dV_{\mathbf p}$, so the cokernel has negligible dimension by~\eqref{eq:Fd}. The kernel does too, since both sides have mean dimension $r^{\mathbf p}e_d(r)$.

\emph{The source complex.} The targets in~\eqref{eq:linmap}, placed in homological degree $|\mathbf p|$ and internal degree $|\mathbf p|+d$, form $\lin(P)$. Give the sources a differential: from the summand indexed by $(\mathbf p,I)$, map by the signed identity into the summand $(\mathbf p-\chi_{\{j\}},I\cup\{j\})$ for each $j\notin I$ with $p_j>0$, with sign $(-1)^{\sum_{l<j}p_l}$. These maps square to zero and~\eqref{eq:linmap} commutes with the differentials, because unsigned maps in distinct directions commute and two successive maps in one direction compose to zero.

For each $\mathbf q=\mathbf p+\chi_I$, the source contains a copy of $\bar V_{\mathbf q}$ for every subset $I$ of the support of $\mathbf q$. This part is $\bar V_{\mathbf q}$ tensored over $k$ with the product of the two-term complexes $k\xrightarrow{1}k$ in degrees $q_j,q_j-1$, for $j$ in the support; the tensor sign is exactly $(-1)^{\sum_{l<j}p_l}$. If $\mathbf q\neq0$, fix $j$ in its support. Removing $j$ from $I$ when it is present, with the sign of the corresponding edge, and the zero map otherwise, is a contracting homotopy; edges in the other directions cancel in the homotopy identity. Hence the source complex has no positive homology.

\emph{Conclusion.} For a map of complexes of finite-dimensional vector spaces, the change in homology dimension at a step is bounded by the sum of the kernel and cokernel dimensions at that step and the two adjacent steps; this follows from the two short exact sequences through the image complex. Applied to~\eqref{eq:linmap}, summed over the finitely many summands at each step, this shows that the positive homology of $\lin(P)$ has negligible dimension. The comparison $P\to B^{\oplus N}$ induces a map of linear parts whose terms are the scalar extensions to $G$ of the residue matrices; they again have negligible kernel and cokernel. The same bound gives $\Av\bigl(N\dim_kH_n(\lin B)\bigr)=0$ for $n>0$. Since $\Av N=1$, these groups vanish. The first differential has image $G_{>0}$, so $\lin(B)$ resolves $k$, and $G$ is Koszul.

\section{Two factors: the individual ranks}\label{sec:two}

The two reciprocal pairs in~\eqref{eq:HG} turn out to be equal. To see this we keep only the two $Y$-windows of~\eqref{eq:rates4} and average over these two indices. Put
\[
Z_{34}=Z_3\otimes_RZ_4,\qquad\Delta=(1+\nu)(1+\lambda^{-1}),\qquad\theta=\lambda/\nu,\qquad\Xt_p=X_p\otimes_RZ_{34}\quad(p\in\Z).
\]
The estimates with a fixed coefficient in \cref{lem:fourfactors}(2) apply to $\Xt_p$ for every fixed $p$.

\subsection{Head and socle after tensoring}

\begin{lemma}\label{lem:headsocle}
There are real numbers $\varepsilon_p\ge0$ and a constant $K$ independent of $p$ such that
\begin{equation}\label{eq:headsocle}
\frac{\len X_p}{\Delta}=b_p+\theta\,b_{p-1}-\varepsilon_p,\qquad \varepsilon_pc_p\le K .
\end{equation}
In particular $\varepsilon_p\to0$ as $|p|\to\infty$.
\end{lemma}

\begin{proof}
\emph{Step 1: socle of $Z_{34}$.} For finite modules $U,V$ the map
\[
DU\otimes_RDV\to D(U\otimes_RV),\qquad f\otimes g\mapsto\bigl(u\otimes w\mapsto f(u)g(w)\bigr),
\]
has cokernel $\sHom_R(U,DV)$, since its image consists of the maps factoring through finite free modules. Its dual is the analogous map for $DU,DV$, so its kernel has the length of $\sHom_R(DU,V)$. By \cref{lem:fourfactors}(3) with $(U,V)=(Z_3,Z_4)$, kernel and cokernel are negligible.

A map with negligible kernel and cokernel changes the mean of $\mu$ negligibly: factor it through its image, tensor both short exact sequences with $k$, and use $\len\Tor^R_1(k,U)\le e\len U$ for an error module $U$. Dualizing gives the same for $\type$. Thus
\[
\Av\mu Z_{34}=1,\qquad\Av\type Z_{34}=\Av\bigl((\mu DZ_3)(\mu DZ_4)\bigr)=\theta .
\]
For the last equality use $\mu DY_s=c_{s-1}$, so that the two shifts by $-1$ contribute $\nu^{-1}$ and $\lambda$.

\emph{Step 2: length, head and socle of $\Xt_p$.} Applying~\eqref{eq:f0rec} to the two moving factors with $X_p$ fixed gives $\Av\len\Xt_p=\len X_p/\Delta$. The three inclusions of $X_p,Z_3,Z_4$ into their preceding free modules have composite with negligible kernel, by \cref{lem:fourfactors} as in \cref{sec:four}. The image lies in the third radical power, so $\Av\len\mm^2\Xt_p=0$. The head of $\Xt_p$ has mean dimension $b_p$. For the socle, compare $\Xt_p$ with the kernel of $F_{p-1}\otimes_RZ_{34}\to F_{p-2}\otimes_RZ_{34}$. By the two adjacent covers, the map from $\Xt_p$ to this kernel has kernel and cokernel of lengths at most $\len\Tor^R_1(X_{p-1},Z_{34})$ and $\len\Tor^R_1(X_{p-2},Z_{34})$, both negligible. The differential kills the whole socle of its source, so $\Av\type\Xt_p=b_{p-1}\Av\type Z_{34}=\theta b_{p-1}$.

\emph{Step 3: the defect $\varepsilon_p$.} For any $U$ put $\sigma(U)=\dim_k\im(\soc U\to U/\mm U)$. Lifting a basis of this image to the socle and projecting the head onto the span of the basis splits off a copy of $k^{\sigma(U)}$. Moreover
\[
\len U=\mu U+\type U-\sigma(U)+\len\bigl(\mm U/(\soc U\cap\mm U)\bigr),
\]
and the last length is at most $e\len\mm^2U$, by multiplying by the $e$ generators of $\mm$ and taking the joint kernel. Put $\varepsilon_p=\Av\sigma(\Xt_p)\ge0$. Then Step~2 gives the identity in~\eqref{eq:headsocle}.

\emph{Step 4: the bound $\varepsilon_pc_p\le K$.} Apply $\Hom_R(-,Z_{34})$ to the complete resolution of $DM$, whose terms are the $DF_{-n-1}$. This gives the reversed complex $F\otimes_RZ_{34}$, whose homology in each fixed degree is negligible:
\[
\hExt^n_R(DM,Z_{34})\cong H_{-n-1}(F\otimes_RZ_{34})\cong\Tor^R_1(X_{-n-2},Z_{34}),
\]
where the second isomorphism uses the resolution cut at $F_{-n-2}$. Tensoring~\eqref{eq:cover} with $Z_{34}$ gives an exact sequence $\Xt_{p+1}\to Z_{34}^{b_p}\to\Xt_p\to0$. Replacing $\Xt_{p+1}$ by its image makes it short exact and loses negligible length. The loss changes each fixed complete Ext length from $DM$ negligibly, since $\len\hExt^n_R(DM,U)\le c_n\len U$ for every $U$ and $n$. The same estimate bounds the means of $\len\hExt^p_R(DM,\Xt_p)$. The two neighbouring Tate groups with values in $Z_{34}^{b_p}$ are negligible, so the connecting map gives
\[
\Av\len\hExt^p_R(DM,\Xt_p)=\Av\len\hExt^{p+1}_R(DM,\Xt_{p+1}).
\]
All these averages therefore have a common finite value $K$. Minimality of the complete resolution of $DM$ gives $\dim_k\hExt^p_R(DM,k)=c_p$ for every $p\in\Z$. By additivity, the summand $k^{\sigma(\Xt_p)}$ of $\Xt_p$ contributes a direct summand of length $\sigma(\Xt_p)c_p$ to $\hExt^p_R(DM,\Xt_p)$. Averaging gives $\varepsilon_pc_p\le K$, and~(H2) gives $\varepsilon_p\to0$.
\end{proof}

\subsection{Equality of the two growth rates}
By~\eqref{eq:cover}, $\len X_{p+1}+\len X_p=\len(R)b_p$. Adding~\eqref{eq:headsocle} at consecutive indices and using $\len(R)/\Delta=(1+\lambda)(1+\nu^{-1})$ gives
\begin{equation}\label{eq:twostep}
b_{p+1}-(\lambda+\nu^{-1})\,b_p+(\lambda/\nu)\,b_{p-1}=\varepsilon_p+\varepsilon_{p+1}.
\end{equation}

\begin{lemma}\label{lem:equalrates}
One has $\lambda=\nu$, and $a=\lambda+\lambda^{-1}$ is an integer.
\end{lemma}

\begin{proof}
Suppose first $\lambda>\nu$. Put $u_n=b_{-n}$ and choose $\lambda^{-1}<d<\nu^{-1}$. Since $c_{-n}=b_{n-1}$ and $b_n^{1/n}\to\lambda$, \cref{lem:headsocle} gives $\varepsilon_{-n}=O(d^n)$. Reversing~\eqref{eq:twostep} and dividing by $\lambda/\nu$ gives
\[
u_{n+1}-(\nu+\lambda^{-1})u_n+(\nu/\lambda)u_{n-1}=O(d^n).
\]
For $y_n=u_n-\nu u_{n-1}$ this says $y_{n+1}=\lambda^{-1}y_n+O(d^n)$, hence $y_n=O(d^n)$ by summing a geometric progression. The increments of $u_n/\nu^n$ are $O((d/\nu)^n)$, and so is their tail sum. Thus $u_n=C\nu^n+O(d^n)$ for some real $C$. Divergence of $u_n$ forces $C>0$ and $\nu>1$. Now $u_nu_{n+2}-u_{n+1}^2=O((\nu d)^n)\to0$. These are integers, so they vanish for large $n$. The ratios $u_{n+1}/u_n$ are then eventually constant and rational, with limit $\nu$. This is impossible, because $\nu>1$ is an algebraic unit by~\eqref{eq:Pk}. The same argument with $DM$ in place of $M$ excludes $\nu>\lambda$.

By~\eqref{eq:HG}, $H_G(z)=(1+az+z^2)^2$, so $2a$ and $a^2+2$ are integers. Hence $a$ is an integer, since a half-integer with odd numerator has a nonintegral square.
\end{proof}

\subsection{Excluding growth rate one}\label{sec:ci}
Suppose $\lambda=\nu=1$. Then $H_G(z)=(1+z)^4$ by~\eqref{eq:HG}. We show that $R$ is a complete intersection and that $M$ is then free, contradicting~(H).

\emph{$G$ is a quadratic complete intersection.} Since $G$ is Koszul, its defining ideal in the polynomial ring on four variables is generated by quadrics~\cite{PP}. Indeed, the relations among the four degree-one generators of $G_{>0}$ are generated by vectors of linear forms. Write a homogeneous equation as a sum of the variables times coefficients, reduce its coefficient vector modulo the defining ideal, and express it by those linear relations. Lifting shows that the equation lies in the ideal generated by the quadrics, modulo the product of the defining ideal with the ideal of the variables. Induction on degree finishes the argument. There are $\binom52-6=4$ independent quadrics.

\emph{$R$ is a complete intersection.} Take a regular local presentation $S\twoheadrightarrow R$ of dimension four. It exists by the Cohen structure theorem: eliminate elements of the kernel whose linear parts form a basis of the kernel on cotangent spaces; they are part of a regular system of parameters. If $I=\ker(S\to R)$, the ideal of initial forms of $I$ defines $G$ over $\gr S$. Lift the four quadrics to $f_1,\dots,f_4\in I$. Successive subtraction of multiples of the lifts raises the order of any remainder in $I$, so the Krull intersection theorem modulo $(f_1,\dots,f_4)$ gives $I=(f_1,\dots,f_4)$. Since $R$ has finite length, $f_1,\dots,f_4$ is a regular sequence.

\emph{Eventual vanishing over complete intersections.} Over a local complete intersection, eventual vanishing of self-extensions implies finite projective dimension; this follows from~\cite[Thm.~4.2]{AB}, which needs vanishing in one positive even degree only. We include the argument. Induct on the length of the regular sequence presenting $R$. In length zero use the finite global dimension of a regular local ring. Otherwise write $R=S'/(f)$, where $S'$ is obtained by imposing all but the last equation and $f$ is regular on $S'$. Use cohomological indexing in the derived category of $R$-modules. The complex $Z_f=R\Lt_{S'}M$ has cohomology $M$ in degrees $0$ and $-1$ and zero elsewhere, by the two-term resolution of $R$ over $S'$ and $fM=0$. Its truncation triangle is
\begin{equation}\label{eq:citriangle}
M[1]\longrightarrow Z_f\longrightarrow M\xrightarrow{\ \chi\ }M[2].
\end{equation}
For an $R$-module $U$, derived adjunction gives $\Hom_{D(R)}(Z_f,U[n])=\Ext^n_{S'}(M,U)$ for $n\ge0$. With $U=M$, the long exact sequence of~\eqref{eq:citriangle} shows $\Ext^n_{S'}(M,M)=0$ for large $n$, since the adjacent terms $\Ext^n_R(M,M)$ and $\Ext^{n-1}_R(M,M)$ vanish. Thus $\pd_{S'}M<\infty$ by induction. Now take $U=k$. For all large $n$ the vanishing of $\Ext^{n+1}_{S'}(M,k)$ and $\Ext^{n+2}_{S'}(M,k)$ makes the map
\[
\Ext^n_R(M,k)\to\Ext^{n+2}_R(M,k),\qquad\alpha\mapsto\alpha[2]\circ\chi,
\]
an isomorphism. For large $h$ the Yoneda power $\chi^h$ is zero, since $\Ext^{2h}_R(M,M)=0$. Hence a composite of $h$ consecutive isomorphisms is zero, so $\Ext^n_R(M,k)=0$ for large $n$ and a minimal resolution of $M$ terminates. This completes the induction.

In our Artinian ring, a nonzero last free term in positive degree cannot inject into the preceding term, since the differential kills its socle. Thus $M$ is free, a contradiction. Hence $\lambda=\nu>1$ and $a\ge3$.

\subsection{Radical layers and strict covers}\label{sec:strict}
We now have $\lambda=\nu>1$, $a\ge3$, $\theta=1$ and $\Delta=a+2$. By~\eqref{eq:headsocle} every $\varepsilon_p$ lies in $(a+2)^{-1}\Z$. Since $\varepsilon_p\to0$ at both ends, $\varepsilon_p=0$ for all large $|p|$. Then~\eqref{eq:twostep} is the exact recurrence of~(A2), and Steps~1--3 of the proof of \cref{lem:headsocle} give, coefficientwise,
\begin{equation}\label{eq:avgrXt}
\Av H_{\gr\Xt_p}(z)=b_p+b_{p-1}z ,
\end{equation}
since the head has mean $b_p$, the mean total length is $b_p+b_{p-1}$, and $\mm^2\Xt_p$ is negligible. Translating the two moving indices by $s,t$ multiplies the limit by $\lambda^{s-t}$.

\emph{An upper bound.} Fix such a $p$. Let $V_3,V_4$ be the free modules covering $Z_3,Z_4$. Filter $X_p\otimes_RV_3\otimes_RV_4$ by replacing first one and then both free factors by their cover kernels, taking sums of images as in~\eqref{eq:layers}, and pass to quotients modulo $\mm^d$ for $0\le d\le4$. The layer with $l$ replacements is a quotient of a sum of translates of $\Xt_p$, one for each choice of $l$ indices increased by one; it is killed by $\mm^{d-l}$ if $l<d$ and is zero otherwise, since its representatives have order at least $l$. The original module is a sum of $(\mu Z_3)(\mu Z_4)$ copies of $X_p$, with mean multiplicity one. Taking lengths and using~\eqref{eq:avgrXt},
\begin{equation}\label{eq:Sp}
\len(X_p/\mm^dX_p)\le\sum_{j<d}[z^j]S_p(z),\qquad S_p(z)=Q(z)\,(b_p+b_{p-1}z).
\end{equation}
Here the shift multipliers summed by the number of replacements give $(1+\lambda z)(1+\lambda^{-1}z)=Q(z)$.

\emph{The matching lower bound.} Apply the same argument to $DX_p=Y_{-p}$, using the two $X$-windows. For $|p|$ large the polynomial on the right is $Q(z)(b_{p-1}+b_pz)=z^3S_p(z^{-1})$. Both total lengths equal $S_p(1)$ by~\eqref{eq:headsocle}. Also $\mm^4X_p=0$, since $X_p\subseteq\mm F_{p-1}$. Taking the complementary cutoff $4-d$ for $DX_p$ gives
\[
\sum_{j<d}[z^j]S_p(z)\le\len\mm^{4-d}DX_p\le\len(0:_{DX_p}\mm^d)=\len(X_p/\mm^dX_p).
\]
Together with~\eqref{eq:Sp} this forces equality everywhere. We obtain $H_{\gr X_p}=S_p$ and $(0:_{DX_p}\mm^d)=\mm^{4-d}DX_p$. Interchanging the roles of the two modules gives $(0:_{X_p}\mm^d)=\mm^{4-d}X_p$.

\emph{Duality of layers.} Evaluation of $\mm^jDX_p$ on $\mm^{3-j}X_p$ lands in the socle of $R$, with left and right kernels $\mm^{j+1}DX_p$ and $\mm^{4-j}X_p$. By $R$-bilinearity it induces the duality $(\gr DX_p)_j\cong((\gr X_p)_{3-j})^*$ of~(A3).

\begin{lemma}[Strict linear covers]\label{lem:strict}
For all sufficiently large $|p|$ and every $d\ge1$,
\[
X_{p+1}\cap\mm^dF_p=\mm^{d-1}X_{p+1}.
\]
Consequently~\eqref{eq:cover} induces an exact sequence $0\to(\gr X_{p+1})(-1)\to G^{b_p}\to\gr X_p\to0$.
\end{lemma}

\begin{proof}
Take $|p|$ so large that the Hilbert series just proved hold at $p$ and $p+1$ and the recurrence holds at $p$. The recurrence gives $S_p(z)+zS_{p+1}(z)=b_pH_G(z)$. For $d\ge1$ the cover maps $\mm^dF_p$ onto $\mm^dX_p$, and by minimality its kernel $X_{p+1}\cap\mm^dF_p$ contains $\mm^{d-1}X_{p+1}$. Summing the coefficients of degree at least $d$ in the identity shows that this submodule already has the length of the kernel. Taking successive quotients gives the exact sequence; on heads the map is an isomorphism in degree zero.
\end{proof}

\subsection{Proof of Theorem A}
(A1): $G$ is Koszul by \cref{sec:koszul} and graded Frobenius by \cref{sec:four}. By \cref{lem:equalrates} and \cref{sec:ci} the rates are $\lambda,\lambda,\lambda^{-1},\lambda^{-1}$ with $\lambda>1$ and $a=\lambda+\lambda^{-1}\ge3$ an integer, so~\eqref{eq:HG} and~\eqref{eq:Pk} become $H_G=Q(z)^2$ and $P^R_k=Q(-z)^{-2}$. (A2) is the recurrence of \cref{sec:strict}, the identity $H_{\gr X_p}=S_p$, and \cref{lem:strict}. (A3) was proved in \cref{sec:strict}. Since $DM$ satisfies~(H), the statements for $DM$ follow.\qed

\begin{remark}[Running example]\label{rem:exA}
In the ring $R_{\mathrm{ex}}=S\otimes_kS$ of \cref{sec:example}, the conclusions~(A1) hold, and the syzygies $\Omega^pU=S\otimes_k\Omega^p_Sk$ $(p\ge1)$ of $U=S\otimes_kk$ satisfy the recurrence, the Hilbert series and the strict linear covers of~(A2). The range starts at $p=1$: since $D_RU\cong U$, the complete ranks are $b_{-1}=b_0=1$ and $b_1=a$, so at $p=0$ the recurrence would give $a-1$ and the Hilbert series formula $Q(z)(1+z)$, whereas $H_U=Q$. The convention $\beta_{-1}=0$ applies only to the ordinary resolution. Of course $U$ violates~(H1): $\Ext^n_{R_{\mathrm{ex}}}(U,U)\supseteq S\otimes_k\Ext^n_S(k,k)\neq0$ for all $n$. Theorem~A is thus a statement about numerics that genuinely occur; it cannot by itself rule out a counterexample.
\end{remark}
\partheading{II}{Two categories of germs}

Part~II proves Theorem~B. We pass from numbers to the linear differentials $L_p$ themselves. Three-factor probes test the $L_p$ (\cref{sec:probes}). The tests define the categories $\cC^\pm$, and they force subspace bounds and eventual exactness (\cref{sec:germs,sec:structure}). Two local arguments with the radical-filtration spectral sequence then compare the two ends of the complete resolution (\cref{sec:ends}). From them we derive perpendicularity, separation and nonzero self-Tor (\cref{sec:perp,sec:separation,sec:selftor}).

\emph{Standing facts from Theorem~A.} $G$ is Koszul and graded Frobenius with socle in degree four and $H_G=Q^2$, where
\[
Q(z)=1+az+z^2=(1+\lambda z)(1+\lambda^{-1}z),\qquad a\in\Z,\ a\ge3,\ \lambda>1 .
\]
For $|p|$ sufficiently large,
\begin{equation}\label{eq:profile}
b_{p+1}=ab_p-b_{p-1},\qquad H_{A_p}(z)=Q(z)(b_p+b_{p-1}z),
\end{equation}
and the same holds with $c,B$ in place of $b,A$. On each end a solution of the recurrence is a combination of $\lambda^p$ and $\lambda^{-p}$, and the coefficient of the term growing outwards is positive because the ranks diverge. Hence $b_{p+1}/b_p\to\lambda$ as $p\to+\infty$ and $\to\lambda^{-1}$ as $p\to-\infty$, and likewise for $c$. Let $L_p$ be the matrix over $G_1=\mm/\mm^2$ obtained from $d_p$. By~(A2), for $|p|$ large
\begin{equation}\label{eq:strict}
0\to A_{p+1}(-1)\to G^{b_p}\to A_p\to0 .
\end{equation}
So $L_{p+1}$ presents $A_p$, and $L_p$ embeds $A_p$ in $G(1)^{b_{p-1}}$. By~\eqref{eq:profile} the degree-three component of $A_p$ is the whole socle of that free module, so $A_p$ is \emph{level of degree three}: its socle is concentrated in degree three. By~(A3), $B_{-p}=A_p^\flat$, where
\[
(U^\flat)_j=(U_{3-j})^*,\qquad(-)^*=\Hom_k(-,k),
\]
with $G$ acting by transposition. All of this holds with $M$ and $DM$ interchanged.

\section{Three-factor probes}\label{sec:probes}

To test $L_p$ we need modules $T$ whose first radical layer is asymptotically $\lambda$ times their head, with negligible deeper layers: then $L_p$ acts from $\bar F_p\otimes T/\mm T$ to $\bar F_{p-1}\otimes\mm T/\mm^2T$, and the dimensions on the two sides are in ratio $b_p:\lambda b_{p-1}$, which tends to one. We build such $T$ from three syzygies with a second index $i\to\infty$, while $p$ stays fixed.

\subsection{The probe triple}
Put
\begin{equation}\label{eq:triple}
(Z_1,Z_2,Z_3)=(Y_i,\ Y_{-i},\ X_{-2i}),\qquad(r_1,r_2,r_3)=(\lambda,\ \lambda^{-1},\ \lambda^{-1}).
\end{equation}
Here $r_j$ is the limit of the ratio of $\mu$ when the $j$th index is advanced by one. The two mixed pairs have index sums $-i$ and $-3i$, so their Tor vanishes in each fixed positive degree for large $i$. The two $Y$'s have index sum zero, so their positive Tor stays bounded. With these rates the predicted length per generator is $\len(R)/((1+\lambda)(1+\lambda^{-1})^2)=1+\lambda$. Three syzygy inclusions place the product in the third radical power of a free module, up to a kernel of negligible relative length. Hence only the first two layers contribute to the limiting length per generator.

In the next lemma each of the three indices may be translated by any fixed integer. For $J\subseteq\{1,2,3\}$ let $T^{\mathrm{ord}}_J$ and $T^{\mathrm{der}}_J$ be the ordinary and the derived tensor products over $R$ of the factors in $J$, and $h_J=\prod_{j\in J}\mu Z_j$; the empty product is $R$. For the full list write $T=T^{\mathrm{ord}}_{\{1,2,3\}}$ and $h=h_{\{1,2,3\}}$. All limits are as $i\to\infty$.

\begin{lemma}[Probes]\label{lem:probes}
For every fixed translation of the indices and every $n>0$,
\[
\frac{\len H_n(T^{\mathrm{der}}_J)}{h_J}\to0,\qquad\frac{\len T^{\mathrm{ord}}_J}{h_J}\to\frac{\len(R)}{\prod_{j\in J}(1+r_j)} .
\]
For the full list,
\begin{equation}\label{eq:probe}
\mu T=h,\qquad\frac{\len(\mm T/\mm^2T)}{h}\to\lambda,\qquad\frac{\len\mm^2T}{h}\to0 .
\end{equation}
If $P=Z_1\otimes_RZ_2$, then $\len\Tor^R_n(X_t,P)$ stays bounded for each fixed $t$ and $n>0$.
\end{lemma}

\begin{proof}
\emph{Pairs.} By~\eqref{eq:mixedtor}, the two pairs involving $X_{-2i}$ have zero homology in each fixed positive degree for large $i$. For the pair of $Y$'s, the two free cover sequences identify $\Tor^R_n(Y_l,Y_m)$ and $\Tor^R_n(Y_{l-1},Y_{m+1})$ with $\Tor^R_{n+1}(Y_{l-1},Y_m)$ for $n>0$. The index sum is fixed, so these lengths stay bounded.

\emph{The triple.} Write the indices as $i+d_1,-i+d_2,-2i+d_3$, fix $n>0$ and put $U=X_{-2i+d_3}$. The cover of $Y_{l-1+d_1}$ identifies $H_n(Y_{l+d_1}\Lt Y_{-l+d_2}\Lt U)$ with $H_{n+1}(Y_{l-1+d_1}\Lt Y_{-l+d_2}\Lt U)$, and the cover of $Y_{-l+d_2}$ identifies the latter with $H_n(Y_{l-1+d_1}\Lt Y_{1-l+d_2}\Lt U)$. These isomorphisms need the mixed pairs obtained by omitting the shifted factor to have zero Tor in degrees $n,n+1$. For $1\le l\le i$ the omitted-factor pairs have index sums $-2i+d_3-l+d_2$ and $-2i+d_3+l-1+d_1$. Even after adding $n+1$, both are at most $-i+d_3+\max(d_1,d_2)+n+1$, which is at most $-N_0-1$ for large $i$. So~\eqref{eq:mixedtor} applies throughout. Repeating the two moves takes $l=i$ to $l=0$ at fixed homological degree. Resolving the two now fixed $Y$'s bounds the resulting length by a constant times $\len U=O(\mu U)=o(h)$.

If $U=X_t$ is fixed instead, take $l_0\ge0$ so large that $t-l_0+d_2+n\le-N_0-1$ and $t+l_0+d_1+n\ge N_0$. For $l>l_0$ and $j=n,n+1$ the Tate degrees $t-l+d_2+j$ and $t+l-1+d_1+j$ lie below $-N_0$ and at or above $N_0$ respectively. So for $i\ge l_0$ we can stop at $l_0$, where all three factors are independent of $i$. By \cref{lem:truncation}, replacing the derived product of the two $Y$-factors by their ordinary product $P$ costs $O(1)$ in degree $n$, since their positive Tor lengths are bounded in each fixed degree and the resolution ranks of $X_t$ are fixed. This gives the last assertion.

\emph{Ordinary products.} By \cref{lem:truncation}, with the ranks of the resolutions of the remaining factors, which are $O(\mu Z_j)$ in each fixed degree by~\eqref{eq:profile}, errors of order $o(h_J)$ for a sublist remain negligible after division by all head dimensions involved. So derived subproducts may be replaced by ordinary ones in all these estimates.

\emph{Lengths.} We argue by induction on $|J|$, starting with the empty product. Fix $j\in J$, let $f_i(l)$ be $\len T^{\mathrm{ord}}_J/h_J$ with the $j$th index advanced by $l$, and let $g_i$ be the normalized length with that factor omitted. All these lie in $[0,\len(R)]$, since the tensor product of the heads is the head of the tensor product. Tensor the cover of the $j$th factor with the ordinary product of the others. The error in additivity of length is bounded by the length of the first Tor, which is negligible. For fixed $l$ the ratio of the successive head dimensions in the $j$th slot tends to $r_j$. Hence
\[
f_i(l)+r_jf_i(l+1)=g_i+o(1).
\]
By induction $g_i\to g$. Put $e_i(l)=f_i(l)-g/(1+r_j)$, so that $e_i(l)=-r_je_i(l+1)+o(1)$. If $r_j<1$, then $\limsup_i|e_i(0)|\le r_j^m\limsup_i|e_i(m)|$ for every $m\ge1$. If $r_j>1$, the equations at $-1,\dots,-m$ give the bound $r_j^{-m}\limsup_i|e_i(-m)|$. Boundedness lets $m\to\infty$ in both cases. No uniformity in the translates is needed.

\emph{The full product.} For $T$ the limit is $1+\lambda$, since $\len(R)=Q(1)^2$. Embed each $Z_j$ in the free cover of its predecessor, one factor at a time. The kernel at each step is bounded in length by the first Tor of the predecessor with the remaining factors, times the ranks of the free factors already inserted; these ranks are bounded multiples of the corresponding head dimensions. Hence the composite has kernel of length $o(h)$. Its image lies in $\mm^3$ times a free module, so $\mm^2T$ is in its kernel. Subtracting the lengths of the head and of $\mm^2T$ from $\len T$ gives~\eqref{eq:probe}.
\end{proof}

\subsection{Eight tests and a filtration of a free module}\label{sec:eighttests}
Keep the three indices in~\eqref{eq:triple} unshifted, and put $h=\prod_j\mu Z_j$. For $I\subseteq\{1,2,3\}$ let $T_I$ be the ordinary tensor product of the three factors with $Z_j$ replaced by $\Omega Z_j$ exactly when $j\in I$. Put $h_I=\mu T_I$. \Cref{lem:probes} gives, coefficientwise,
\begin{equation}\label{eq:tests}
\frac{h_I}{h}\to\prod_{j\in I}r_j,\qquad\frac{H_{\gr T_I}(z)}{h_I}\to1+\lambda z .
\end{equation}
All eight products occur in a filtration of a free module. Let $V_j\to Z_j$ be minimal free covers, with kernels $K_j=\Omega Z_j$. In $\mathcal F^0=\bigotimes_{j=1}^3V_j=R^h$ let $\mathcal F^l$ be the sum of the images of the tensor products with $K_j$ in exactly $l$ slots, $1\le l\le3$, and $\mathcal F^4=0$. Then $\mathcal F^l\subseteq\mm^lR^h$. In $\mathcal F^l/\mathcal F^{l+1}$, the map from each tensor product of $l$ kernels and $3-l$ free modules factors through $Z_j$ in every free slot, so there are surjections
\begin{equation}\label{eq:freefilt}
\bigoplus_{|I|=l}T_I\longrightarrow\mathcal F^l/\mathcal F^{l+1}\qquad(0\le l\le3).
\end{equation}

\begin{lemma}[Graded probe filtration]\label{lem:probefilt}
Filter $G^h=\gr R^h$ by the images $\Phi^l$ of the $\mathcal F^l$. There are degree-zero maps of graded $G$-modules
\[
\bigoplus_{|I|=l}(\gr T_I)(-l)\longrightarrow\Phi^l/\Phi^{l+1}\qquad(0\le l\le3)
\]
whose kernels and cokernels have dimension $o(h)$ as $i\to\infty$.
\end{lemma}

\begin{proof}
Give $\mathcal F^l$ the filtration $\mathcal F^l\cap\mm^jR^h$, and $\mathcal F^l/\mathcal F^{l+1}$ the image filtration. Since $\mathcal F^{l+1}\cap(\mathcal F^l\cap\mm^jR^h)=\mathcal F^{l+1}\cap\mm^jR^h$, the sequences of filtration terms are exact at every $j$; passing to layer $j$ gives $\gr(\mathcal F^l/\mathcal F^{l+1})\cong\Phi^l/\Phi^{l+1}$. So the four graded targets are the successive quotients of $G^h$ by $\Phi$, and their series sum to $hQ(z)^2$. On the source $T_I$ with $|I|=l$ use the filtration $\mm^{\max(0,j-l)}T_I$. Since the summand maps into $\mathcal F^l\subseteq\mm^lR^h$, filtrations are preserved, and the associated graded source is $(\gr T_I)(-l)$. By~\eqref{eq:tests} the series of the graded sources, divided by $h$ and summed over $l$, tend coefficientwise to
\[
(1+\lambda z)\sum_{I}z^{|I|}\prod_{j\in I}r_j=(1+\lambda z)\prod_{j=1}^3(1+r_jz)=Q(z)^2 .
\]
All filtrations have layers $0,\dots,7$, since $l\le3$ and $\mm^5=0$. Apply \cref{lem:filtcomp} to the direct sum over $l$ of the surjections~\eqref{eq:freefilt}: the layer lengths differ by $o(h)$, so the graded map has kernel and cokernel of length $o(h)$. These are the direct sums of the corresponding spaces for the four values of $l$.
\end{proof}

\section{Germs of linear complexes and the categories \texorpdfstring{$\cC^\pm$}{C\textpm}}\label{sec:germs}

\subsection{Germs}
An object of the ambient category of \emph{germs of linear complexes} is represented by an integer $b$, finite-dimensional $k$-spaces $W_p$ for $p\ge b$, and linear maps
\[
d^W_p\colon W_p\to G_1\otimes_kW_{p-1}\qquad(p>b)
\]
whose $G$-linear extensions $G(-p)\otimes_kW_p\to G(-p+1)\otimes_kW_{p-1}$ satisfy $d^W_{p-1}d^W_p=0$ for $p>b+1$. Two representatives that agree on some tail define the same germ. We write $w_p=\dim_kW_p$. A morphism $W\to Z$ is a class of families of $k$-linear maps $f_p\colon W_p\to Z_p$, defined for $p\ge b'$ on a common tail, with $d^Z_pf_p=(1\otimes f_{p-1})d^W_p$; families agreeing on a common tail are identified. Composition is computed on a common tail. Restriction to a later tail is an isomorphism of germs. The \emph{translation} $\Theta$ replaces $W_p,d^W_p,f_p$ by $W_{p+1},d^W_{p+1},f_{p+1}$, keeping the free shift $(-p)$; shifting back is its inverse.

The category of all germs is abelian: on a common tail, take kernels and cokernels on coefficient spaces. They inherit linear differentials with vanishing successive products, and the pointwise universal properties give those for germs, after restriction if necessary. The canonical map from coimage to image is a pointwise isomorphism. In particular, a short exact sequence of germs is exact on coefficient spaces from some index on.

For a germ $W$ that is exact from some index on and a late index $p$, the \emph{normalized image} is $W(p)=(\im d^W_p)(p)$, the image shifted to be generated in degree zero. Thus $(\Theta W)(p)=W(p+1)$. A germ is \emph{recurrent} if its ranks eventually satisfy $w_{p+1}=aw_p-w_{p-1}$. The germ $L=L^+$ of the linear parts $L_p$, $p\to+\infty$, has $W_p=\bar F_p=k^{b_p}$.

\subsection{Tests and the categories}\label{sec:tests}
For a germ $W$ and $I\subseteq\{1,2,3\}$, the differential and the action of $G_1$ on $\gr T_I$ induce
\begin{equation}\label{eq:testmap}
\delta_{p,I}\colon W_p\otimes_k(\gr T_I)_0\longrightarrow W_{p-1}\otimes_k(\gr T_I)_1 .
\end{equation}

\begin{definition}\label{def:C}
Let $\cC=\cC^+$ be the full subcategory of germs $W$ for which there are $C_W>0$ and $p_W$ such that for all $p\ge p_W$ and all $I\subseteq\{1,2,3\}$
\begin{equation}\label{eq:testbound}
\limsup_{i\to\infty}\frac{\dim_k\ker\delta_{p,I}+\dim_k\coker\delta_{p,I}}{h_I}\le C_W\lambda^{-p}.
\end{equation}
The category $\cC^-$ is defined in the same way with $M$ and $DM$ interchanged: its eight tests $T^-_I$ start from $(X_i,X_{-i},Y_{-2i})$ and advance the indices in $I$, and in~\eqref{eq:testbound} we divide by $\mu T^-_I$.
\end{definition}

The auxiliary index $i$ enters only through $T_I$, and $p$ is always fixed before the upper limit is taken. The condition makes no reference to exactness over $G$; exactness will be deduced from it. It is unchanged by restriction to a tail and by isomorphism. All results below for $\cC^+$ hold for $\cC^-$ with the obvious changes.

\subsection{The linear parts of the resolution are tested}

\begin{proposition}\label{prop:Lin}
$L^+\in\cC^+$. Likewise the germ $L^-$ of the linear parts of the complete resolution of $DM$, as the index tends to $+\infty$, lies in $\cC^-$.
\end{proposition}

\begin{proof}
\emph{A Tor bound.} Allow fixed translations in~\eqref{eq:triple}. We claim that for every $p\ge1$
\begin{equation}\label{eq:torbound}
\limsup_{i\to\infty}\frac{\len\Tor^R_p(M,T)}{h}\le\beta^R_1(M)\,\len(R)\,\lambda^{1-p}.
\end{equation}
Fix $p$, put $P=Z_1\otimes_RZ_2$ and write $Z_3=X_v$. For each of the successive covers of $X_v,\dots,X_{v+p-2}$ apply $M\Lt_RP\Lt_R-$. In positive degree $n$ the free middle term at the $j$th step has homology of length $b_{v+j}\len\Tor^R_n(M,P)=O_{n,j}(b_{v+j})=o(h)$, by the last assertion of \cref{lem:probes}. So in the homology sequence the connecting map in degree $n\ge2$ has kernel and cokernel of length $o(h)$. Starting in degree $p$, use $p-1$ such maps. At each end, replace $P\Lt_RX_{v+j}$ by its zeroth homology by \cref{lem:truncation}. This gives $\len\Tor^R_p(M,T)=\len\Tor^R_1(M,P\otimes_RX_{v+p-1})+o(h)$. The Tor on the right has length at most $\beta^R_1(M)\len(R)(\mu Z_1)(\mu Z_2)b_{v+p-1}$. Dividing by $h$ and using $b_{v+p-1}/b_v\to\lambda^{1-p}$ proves~\eqref{eq:torbound}. The errors before the limit may depend on $p$; the bound after the limit has the same prefactor for every $p$.

\emph{Kernels.} Write $\delta_p(T)$ for the test map of $L$ with $I=\emptyset$. Let $\widetilde U_p\subseteq T^{b_p}$ be the preimage of $\ker\delta_p(T)$. The map $d_p\otimes_RT$ takes $\widetilde U_p$ into $(\mm^2T)^{b_{p-1}}$. Its kernel consists of cycles, whose image in the head factors through $\Tor^R_p(M,T)$, since boundaries have zero image there. Thus
\begin{equation}\label{eq:kernelbound}
\dim_k\ker\delta_p(T)\le\len\Tor^R_p(M,T)+b_{p-1}\len\mm^2T .
\end{equation}
By~\eqref{eq:torbound} and~\eqref{eq:probe}, the kernel part of~\eqref{eq:testbound} holds for $L$, for each of the eight translates $T_I$.

\emph{Cokernels.} The normalized difference between the dimensions of the target and the source in~\eqref{eq:testmap} tends to $\lambda b_{p-1}-b_p=O(\lambda^{-p})$. With the kernel bound this gives the cokernel bound. The proof for $L^-$ is the same with $M$ and $DM$ interchanged.
\end{proof}

\subsection{Subspace bounds}\label{sec:subrep}
A \emph{subrepresentation} of $d^W_p$ consists of subspaces $U\subseteq W_p$ and $V\subseteq W_{p-1}$ with $d^W_p(U)\subseteq G_1\otimes_kV$. In the \emph{quotient representation} both spaces are divided by the respective subspaces. The following bound is absolute: it holds even when the two subspaces are small compared with $W_p$ and $W_{p-1}$.

\begin{proposition}[Subspace bounds]\label{prop:subrep}
Let $W\in\cC^+$. There are $C>0$ and $p_0$ such that for $p\ge p_0$, every subrepresentation of $d^W_p$ of dimensions $u,v$ satisfies $u\le\lambda v+C\lambda^{-p}$, and every quotient representation satisfies $u\ge\lambda v-C\lambda^{-p}$.
\end{proposition}

\begin{proof}
Use the test with $I=\emptyset$ and write $\delta_p=\delta_{p,\emptyset}$, $T=T_\emptyset$. For a subrepresentation $(U,V)$ the restriction of $\delta_p$ to $U\otimes_k(T/\mm T)$ has image in $V\otimes_k(\mm T/\mm^2T)$. Hence $uh\le v\len(\mm T/\mm^2T)+\dim\ker\delta_p$. For a quotient representation the induced map has a cokernel that is a quotient of $\coker\delta_p$, so $v\len(\mm T/\mm^2T)\le uh+\dim\coker\delta_p$. Divide by $h$, let $i\to\infty$ and use~\eqref{eq:probe} and~\eqref{eq:testbound}.
\end{proof}

\begin{corollary}\label{cor:subrepL}
There are $C>0$ and $p_0\ge1$, depending only on $R$, $M$ and the fixed resolutions, such that every subrepresentation of $L_p$ of dimensions $u,v$ satisfies
\[
u\le\lambda v+C\lambda^{-p}\quad(p\ge p_0),\qquad u\le\lambda^{-1}v+C\lambda^{p}\quad(p\le-p_0),
\]
and every quotient representation satisfies the same inequalities reversed, with $C$ replaced by $-C$.
\end{corollary}

\begin{proof}
For $p\ge p_0$ combine \cref{prop:Lin,prop:subrep}. For $p\le-p_0$, the differential of the complete resolution of $DM$ at index $-p$ has linear part $L_p^{T}$ in dual bases, up to sign. Taking annihilators turns a subrepresentation of $L_p$ of dimensions $u,v$ into a quotient representation of $L_p^T$ of dimensions $v,u$, and conversely. Apply \cref{prop:subrep} to $L^-\in\cC^-$ at the large index $-p$, and enlarge $C$ once to cover both ends.
\end{proof}

\section{The structure of the tested categories}\label{sec:structure}

\begin{theorem}\label{thm:C}
The category $\cC$ is abelian, with kernels and cokernels computed among all germs of linear complexes, and it is closed under extensions there. Translation is an exact autoequivalence of $\cC$. Every nonzero $W\in\cC$ is exact in sufficiently high degrees, and there its ranks are
\[
w_p=\alpha_W\lambda^p+\beta_W\lambda^{-p},\qquad\alpha_W>0,\quad\beta_W\neq0 .
\]
The normalized images $W(p)$ are Koszul and level of degree three, with $H_{W(p)}(z)=Q(z)(w_p+w_{p-1}z)$. Taking normalized images sends each short exact sequence in $\cC$ to short exact sequences of graded modules at all sufficiently large indices.
\end{theorem}

\subsection{Closure and the rank recurrence}
For a morphism between objects of $\cC$, the test~\eqref{eq:testmap} on its image is a restriction of the test on the target and a quotient of the test on the source. So its kernel injects into the target kernel and its cokernel is a quotient of the source cokernel, and~\eqref{eq:testbound} holds for the image. In a short exact sequence of germs, the test maps form a commutative diagram with exact rows, because the two coefficient layers are tensored over $k$. By the snake lemma, the sum of the two defect dimensions for any one object is bounded by the sum for the other two. Applying this first to the kernel and the image, then to the image and the cokernel, gives closure under kernels and cokernels; the same bound gives closure under extensions. Finite sums and summands preserve the estimates. Translation and its inverse are pointwise exact and change the bound by at most a constant factor.

For $W\in\cC$, the dimension difference of the two sides of~\eqref{eq:testmap} and~\eqref{eq:testbound} give
\begin{equation}\label{eq:wdiff}
w_p-\lambda w_{p-1}=O_W(\lambda^{-p}).
\end{equation}
Subtracting $\lambda^{-1}$ times this difference from the one at $p+1$, the integer $w_{p+1}-aw_p+w_{p-1}$ tends to zero, so it is eventually zero. This gives the rank formula. Unless $W=0$ the ranks cannot decay to zero, so $\alpha_W>0$. If $\beta_W=0$, two successive positive integers would have ratio $\lambda$, which is irrational since $a^2-4$ lies strictly between $(a-1)^2$ and $a^2$. The recurrent values extend uniquely to an integer sequence on all of $\Z$. Hence the pairs $(\alpha_W,\beta_W)$ lie in a fixed lattice in $\RR^2$, the inverse image of $\Z^2$ under $(x,y)\mapsto(x+y,\lambda x+\lambda^{-1}y)$.

\subsection{Exactness over \texorpdfstring{$G$}{G}}
Let $W\in\cC$ and fix a large $p$. In homological degree $p$ of $W\otimes_G\gr T_I$, coefficient layer zero contributes $\ker\delta_{p,I}$ to the homology, layer one contributes at most $\dim\coker\delta_{p+1,I}$, and the higher layers together at most $w_p\len\mm^2T_I=o(h_I)$. Hence
\begin{equation}\label{eq:homtest}
\limsup_{i\to\infty}\frac{\dim_kH_p(W\otimes_G\gr T_I)}{h_I}\le C_W(1+\lambda^{-1})\lambda^{-p}.
\end{equation}
The internal shifts on the sources in \cref{lem:probefilt} do not change these total dimensions. Tensoring the graded comparisons of \cref{lem:probefilt} with $W$ changes each degree-$p$ homology dimension by $o(h)$: factor a comparison through its image, tensor the two short exact sequences with the free terms of $W$, and bound the change by the terms with kernel or cokernel coefficients in steps $p-1,p,p+1$. The homology sequences for the filtration $\Phi$ of $G^h$ then give
\[
h\dim_kH_p(W)\le\sum_{I\subseteq\{1,2,3\}}\dim_kH_p(W\otimes_G\gr T_I)+o(h).
\]
Divide by $h$ and let $i\to\infty$. By~\eqref{eq:tests} and~\eqref{eq:homtest},
\[
\dim_kH_p(W)\le C_W(1+\lambda^{-1})\prod_{j=1}^3(1+r_j)\,\lambda^{-p}.
\]
The constant does not depend on $p$, so the integer on the left vanishes for every large $p$.

\emph{Normalized images.} Cut $W$ at an index $p$ in its exact tail. Exactness gives a minimal linear resolution of $W(p)$ with ranks $w_{p+n}$ in step $n\ge0$, so $W(p)$ is Koszul, and by the recurrence
\[
H_{W(p)}(z)=Q(z)^2\sum_{n\ge0}(-1)^nw_{p+n}z^n=Q(z)(w_p+w_{p-1}z).
\]
The image embeds in $G(1)^{w_{p-1}}$ and contains its socle, since that socle is killed by $d^W_{p-1}$ and $W$ is exact at $p-1$; so $W(p)$ is level of degree three. For a short exact sequence of germs, surjectivity on images follows by lifting from the source of the differential. An element of the middle image mapping to zero lies in the first complex and is a cycle there; at a large index it is a boundary there. This proves exactness on images and completes the proof of \cref{thm:C}.\qed

\subsection{Morphisms and the graded stable category}\label{sec:morphisms}
Recall the graded stable category $\cH$ of \cref{sec:stable}, and let $\Theta=\Omega(1)$ also denote the exact autoequivalence of $\cH$ given by syzygy and shift.

\begin{proposition}\label{prop:Hom}
Let $W,Z\in\cC^\pm$ (possibly with different signs), and let $p$ be so large that the conclusions of \cref{thm:C} hold for both from $p-1$ on. Then
\begin{equation}\label{eq:Homgerm}
\Hom(W,Z)\cong\Hom_G(W(p),Z(p))_0,
\end{equation}
the Hom of germs being taken in the ambient category. The assignment $W\mapsto\Theta^{-p}W(p)$, $p\gg0$, defines a fully faithful functor $\cC^\pm\to\cH$ that commutes with $\Theta$ and takes short exact sequences to distinguished triangles.
\end{proposition}

\begin{proof}
\emph{Neighbouring cuts.} Use the short exact sequences
\begin{equation}\label{eq:cutseq}
0\to W(p+1)(-1)\to G\otimes_kW_p\to W(p)\to0
\end{equation}
and their analogues for $Z$. A degree-zero map $W(p)\to Z(p)$ lifts uniquely to a degree-zero map of the middle terms, since each cover is an isomorphism in degree zero and the free terms are generated there. Restricting to the kernels and shifting gives a map $W(p+1)\to Z(p+1)$. Conversely, shift a map $W(p+1)\to Z(p+1)$ by $-1$ and compose with the inclusion into $G\otimes_kZ_p$. This free module is injective in the graded category because $G$ is graded Frobenius, so the composite extends in degree zero to $G\otimes_kW_p$. The extension is a constant matrix, and its restriction to $G_4\otimes_kW_p$ determines every entry since $\dim G_4=1$. This socle lies in the kernel of the cover, as $W(p)_4=0$, so the extension is unique. It maps the first kernel into the second and descends to a map $W(p)\to Z(p)$. In either order the middle matrix is unchanged by uniqueness, so restriction and passage to the quotient are inverse bijections at neighbouring cuts, compatible with composition.

\emph{Germ maps.} Iterating forward constructs a chain map on the tail, since each differential factors as a cover followed by the inclusion of the next image. Conversely, any representative of a germ map acts on images at some cut $q\ge p$, and the inverse bijections carry this action back to $p$; a later choice of $q$ gives the same answer. Equivalent representatives agree at a late cut, and a map on images recovers the matrices there by uniqueness of the lift. This proves~\eqref{eq:Homgerm}, and in particular the Hom spaces are finite-dimensional.

\emph{The functor.} Sequence~\eqref{eq:cutseq} identifies $W(p+1)$ with $\Theta W(p)$ in $\cH$, naturally, since syzygy acts on maps by lifting to covers and restricting to kernels, which is the forward bijection above. The neighbouring identifications compose to compatible isomorphisms between any two late cuts. Choose a cut for each object, and transport each morphism from a later common cut. Naturality gives independence of the common cut and compatibility with composition; other choices of cuts give isomorphic functors. The functor commutes with $\Theta$ because $(\Theta W)(p)=W(p+1)$, and short exact sequences induce triangles at a common cut where the sequence of normalized images is exact.

\emph{Full faithfulness.} Let a degree-zero map $W(p)\to Z(p)$ factor through a sum of shifted graded free modules. Multiplication by $G_4$ kills $W(p)$, and in a free module the annihilator of $G_4$ is the radical, since $(0:_GG_4)=G_{>0}$. So the composite lands in $G_{>0}Z(p)$, whose degree-zero part vanishes; it kills the generators of $W(p)$ and is zero. Thus ordinary and stable degree-zero Hom agree at the common cut. Applying $\Theta^{-p}$ preserves Hom, and~\eqref{eq:Homgerm} gives full faithfulness.
\end{proof}

\emph{The Koszul dual description.} Transposing the coefficients of $d^W_p$ gives maps $G_1^*\otimes_kW_{p-1}^*\to W_p^*$. The quadratic relations of $G^!$ are the image of $G_2^*\to G_1^*\otimes_kG_1^*$ dual to multiplication, and they act by zero exactly when $d^W_{p-1}d^W_p=0$, since multiplication in $G$ is commutative. Thus transposition identifies germs of linear complexes, contravariantly, with germs of graded $G^!$-modules with finite-dimensional components. This is the starting point of Part~III.

\subsection{Recurrent subquotients and the closures}\label{sec:closures}

\begin{lemma}\label{lem:recurrentsub}
A recurrent subobject, taken in the category of all germs, of an object of $\cC$ lies in $\cC$. So does a recurrent quotient.
\end{lemma}

\begin{proof}
A subobject inherits the kernel bound of its tests by restriction. For its own ranks the recurrence implies~\eqref{eq:wdiff}, which bounds the limiting normalized difference between the dimensions of the two sides of~\eqref{eq:testmap}; this supplies the cokernel bound. For a recurrent quotient start from the inherited cokernel bound and obtain the kernel bound in the same way.
\end{proof}

\begin{definition}\label{def:AD}
Let $\cA^+$ be the smallest full subcategory of $\cC^+$ that contains $L^+$ and is closed under isomorphisms, both translations, finite direct sums, direct summands, extensions, and kernels and cokernels of morphisms between its objects. Define $\cA^-\subseteq\cC^-$ in the same way starting from $L^-$. Let $\cD^\pm$ be the corresponding closures when all subobjects and quotients in $\cC^\pm$ are also allowed. Thus
\[
\cA^\pm\subseteq\cD^\pm\subseteq\cC^\pm .
\]
\end{definition}

The closures are abelian, since kernels and cokernels of their morphisms are computed in the abelian categories $\cC^\pm$. By \cref{lem:recurrentsub}, a recurrent subobject or quotient, in the category of all germs, of an object of $\cD^\pm$ lies in $\cD^\pm$. The distinction between the closures matters twice. Perpendicularity (\cref{thm:perp}) passes to images of maps between perpendicular objects, and this suffices for $\cA^\pm$. The image of a map across the two categories (\cref{thm:separation}) can at first be placed on each side only as a recurrent subobject or quotient, and that step needs $\cD^\pm$. The larger closures also accommodate the two outer terms in~\eqref{eq:localseq} when we dualize over the Yoneda algebra.
\section{The two ends of the complete resolution}\label{sec:ends}

This section compares late syzygies on the two ends of the complete resolution of $M$, first over $G$ and then over $R$. The local input is the vanishing of $\Ext^{>0}_R(X_p,X_q)$ for $p-q$ large, read through the radical filtration.

\begin{theorem}\label{thm:ends}
For all sufficiently large $p$ and $-q$,
\[
\Hom_G(A_p,A_q)_0=\Hom_G(A_q,A_p)_0=0,\qquad\Tor^G_n(A_p,B_{-q})=0\quad(n>0),
\]
and $\len\Hom_R(X_p,X_q)=\len X_p\,\len X_q/\len(R)$. The canonical map
\[
A_p\otimes_GB_{-q}\to\gr(X_p\otimes_RDX_q)
\]
is an isomorphism. Its source has a linear resolution over $G$, is level of degree two, and has Hilbert series $(b_p+b_{p-1}z)(b_{q-1}+b_qz)$.
\end{theorem}

\subsection{The forward Hom group}
Let $f\colon A_p\to A_q$ have degree zero, and let $f_0$ be its map on heads. Extend the map of the embedded images to a map $f_{-1}\colon G(1)^{b_{p-1}}\to G(1)^{b_{q-1}}$; this is possible in degree zero by graded self-injectivity. Such an extension is a constant matrix, determined by its restriction to the socle, which lies in $A_p$. Evaluating on the generators gives $L_qf_0=f_{-1}L_p$. So the images of the two matrices form a quotient representation of $L_p$ and a subrepresentation of $L_q$. For their dimensions $u,v$, \cref{cor:subrepL} gives
\[
\lambda v-C\lambda^{-p}\le u\le\lambda^{-1}v+C\lambda^{q}.
\]
For $p$ and $-q$ large this forces $v=0$ and then $u=0$, since both are integers. Generation in degree zero gives $f=0$.

\subsection{The local Hom group and the reverse Hom group}
Let $K^n=\Hom_R(F_{p+n},X_q)$ for $n\ge0$, with the differential induced by $d_{p+n+1}$. Increase the thresholds on $p,-q$ so that $p-q+1\ge N_0$. For $n>0$, dimension shifting in the stable category gives
\[
H^n(K)=\Ext^n_R(X_p,X_q)\cong\hExt^{p-q+n}_R(M,M)=0 .
\]
Let $J^n=\Hom_R(F_{p+n},\mm^{n+1}X_q)$. By minimality and $\mm^4X_q=0$, these terms form a subcomplex concentrated in degrees $0,1,2$. A cocycle of degree zero in $K/J$ is a matrix into the head of $X_q$ that kills the relations $L_{p+1}$ in the first layer of $X_q$. By~\eqref{eq:strict} this says $H^0(K/J)=\Hom_G(A_p,A_q)_0=0$. Hence $H^0(J)=H^0(K)$ and $H^1(J)=0$. Using the four coefficients in~\eqref{eq:profile},
\begin{align*}
\chi(J)&=b_p\len\mm X_q-b_{p+1}\len\mm^2X_q+b_{p+2}\len\mm^3X_q\\
&=\bigl((a+1)b_p-b_{p+1}\bigr)b_q+\bigl((a+2)b_p-(a+1)b_{p+1}+b_{p+2}\bigr)b_{q-1}\\
&=(b_p+b_{p-1})(b_q+b_{q-1})=\len X_p\,\len X_q/\len(R).
\end{align*}
In particular
\begin{equation}\label{eq:H2J}
0\le\len H^2(J)=\frac{\len X_p\,\len X_q}{\len(R)}-\len\Hom_R(X_p,X_q).
\end{equation}
The right sides at $p$ and $p+1$ sum to zero. Indeed, the first terms sum to $b_p\len X_q$ by the cover of $X_p$, and the Hom lengths have the same sum because $\Ext^1_R(X_p,X_q)=0$. Both are nonnegative, so $H^2(J)=0$ and the length formula holds.

The last layer of the differential detects Hom in the reverse direction. Take $s,q$ such that the neighbouring covers are strict and~\eqref{eq:profile} holds. Use column vectors for generators, so that $L_s$ has size $b_{s-1}\times b_s$ and $L_q$ has size $b_{q-1}\times b_q$. A cochain is a row of values on the free generators. Define
\[
\psi_{s,q}\colon(A_q)_2^{\,b_{s-1}}\to(A_q)_3^{\,b_s},\qquad H\mapsto HL_s .
\]

\begin{lemma}\label{lem:psi}
There are natural isomorphisms
\[
(\coker\psi_{s,q})^*\cong\{C\in k^{b_s\times b_{q-1}}:L_sCL_q=0\}\cong\Hom_G(A_{q-1},A_s)_0 .
\]
\end{lemma}

\begin{proof}
Fix an isomorphism $\eta\colon G_4\to k$. After embedding $A_q$ by $L_q$, each value of a cochain is a column of length $b_{q-1}$, so the target of $\psi_{s,q}$ consists of all $b_{q-1}\times b_s$ matrices $H'$ over $G_4$. Its dual consists of the $b_s\times b_{q-1}$ matrices $C$ over $k$, paired by $\eta(\tr(CH'))$. The source consists of the matrices $L_qU$ with $U$ of size $b_q\times b_{s-1}$ over $G_2$. By cyclic invariance of the trace, $\eta(\tr(CL_qUL_s))=\eta(\tr((L_sCL_q)U))$. The matrix $L_sCL_q$ has size $b_{s-1}\times b_q$ over $G_2$. Varying one entry of $U$ at a time and using the perfect pairing of $G_2$ with itself, this scalar vanishes for all $U$ exactly when $L_sCL_q=0$. For the second isomorphism, $C$ prescribes the images of the generators of $A_{q-1}$ in the head of $A_s$, and the equation says that these images respect the presentation by $L_q$, tested in the embedding of $A_s$ by $L_s$.
\end{proof}

For $s=p+2$, the map onto the last term of $J$ factors through $\psi_{p+2,q}$ with the same image, because the local differential uses only its linear part between the last two layers. Its cokernel is $H^2(J)=0$. So \cref{lem:psi} gives $\Hom_G(A_{q-1},A_{p+2})_0=0$. Changing the thresholds by fixed integers proves the reverse Hom assertion of \cref{thm:ends}.

\subsection{The radical filtration}
\begin{proof}[Completion of the proof of \cref{thm:ends}]
Apply \cref{lem:rfss}(a) to $C_n=F_{p+n}$ and $Y=X_q$. By~\eqref{eq:strict} the linear part of $C$ is a linear resolution of $A_p$, so $E_2^{n,j}=\Ext^n_G(A_p,A_q)_{j-n}$, with four layers $0\le j\le3$. In layer zero there are no incoming differentials, and the cycles give $\Hom_G(A_{p+n},A_q)_0=0$, also for $n=0$. In layer three with $n>0$ every cochain is a cycle, and the quotient by boundaries is $\coker\psi_{p+n,q}=0$ by \cref{lem:psi} and the reverse Hom vanishing. Every later differential raises $n$ by one and $j$ by at least two. So in layers one and two with $n>0$, an incoming differential could only come from layer zero and an outgoing one could only land in layer three; both terms vanish. The middle layers in positive degrees therefore survive to $E_\infty$. Since $H^{>0}(K)=0$, they vanish, and $\Ext^{>0}_G(A_p,A_q)=0$ in every internal degree. Dualizing the coefficients, with $B_{-q}=A_q^\flat$, gives the graded Tor vanishing.

The total tensor product of the two linear resolutions computes this Tor, so it is a linear resolution of $A_p\otimes_GB_{-q}$, whose alternating Hilbert series is
\begin{equation}\label{eq:HAB}
\frac{H_{A_p}(z)H_{B_{-q}}(z)}{H_G(z)}=(b_p+b_{p-1}z)(b_{q-1}+b_qz).
\end{equation}
The computation is coefficientwise finite because the generators in homological degree $n$ have internal degree $n$. Sending a pair of initial classes to the class of the tensor product of their lifts defines the canonical map. It is surjective, since its image contains the head and the target is generated in degree zero. At $z=1$, the value of~\eqref{eq:HAB} is $\len\Hom_R(X_p,X_q)$ by~\eqref{eq:H2J}, and this equals $\len(X_p\otimes_RDX_q)$ by duality. So the surjection is an isomorphism.

Finally, tensor the inclusion $A_p\hookrightarrow G(1)^{b_{p-1}}$ with $B_{-q}$. It stays injective, since its cokernel is $A_{p-1}(1)$ and the neighbouring pair has zero first Tor. Then embed the other factor in $G(1)^{b_q}$. This gives an inclusion of the tensor product in $G(2)^{b_{p-1}b_q}$, whose socle is filled by the degree-two part by~\eqref{eq:HAB}. This proves levelness.
\end{proof}

\subsection{Two factors on the contracting ends}\label{sec:twofactor}

\begin{lemma}\label{lem:twofactor}
Let $N=X_{-s}\otimes_RY_{-t}$ and $h=b_{-s}c_{-t}$. As $s,t\to\infty$ independently, $H_{\gr N}(z)/h\to(1+\lambda z)^2$. For each fixed $d\ge0$, the minimal graded resolution of $\gr N$ is linear through step $d$ for all sufficiently large $s,t$, and
\[
\beta^G_j(\gr N)/h\to(j+1)\lambda^{-j}\qquad(0\le j\le d).
\]
\end{lemma}

\begin{proof}
\emph{Duality.} Evaluation gives a map $X_{-s}\otimes_RY_{-t}\to D(X_t\otimes_RY_s)=\Hom_R(X_t,X_{-s})$. Its image consists of the maps that factor through a free module, since each pure tensor gives a factorization through $R$. So its cokernel is the stable Hom group of degree $t+s$ for $M$. The dual map is the corresponding evaluation with the two pairs interchanged, by biduality, and its cokernel is the stable group of degree $-s-t$, dual to the kernel of the original map. Once $s+t\ge N_0+1$, both groups vanish by \cref{lem:tate}, and evaluation is an isomorphism.

\emph{Hilbert series.} Write $U=X_t\otimes_RY_s$. By \cref{thm:ends}, $\gr U$ is level of degree two. Hence $(0:_U\mm^j)=\mm^{3-j}U$ for $0\le j\le3$: every nonzero homogeneous element in layer $l<2$ of $\gr U$ can be multiplied to a nonzero element of layer two, since the socle has no earlier layer, and lifting the multipliers shows that an element of order $l<3-j$ is not killed by $\mm^j$; the reverse inclusion follows from $\mm^3U=0$. The annihilator of $\mm^jDU$ in $U$ is $(0:_U\mm^j)$, so duality reverses the radical layer lengths, and
\begin{equation}\label{eq:HN}
H_{\gr N}(z)=(b_{-s}+b_{-s-1}z)(c_{-t}+c_{-t-1}z).
\end{equation}
The rank ratios give the limit.

\emph{Linearity in a finite range.} Fix $d$ and let $m=\max(d,6)$; six is the sum of the largest internal degrees of $A_{-s}$ and $B_{-t}$, and so bounds the support of their graded tensor product. Apply \cref{lem:rfss}(a) to $C_n=F_{-s+n}$ and $Y=X_t$. For $s,t$ large, all covers needed up to step $m+2$ are strict and the indices $-s+n$, $0\le n\le m+2$, are still on the negative end. So $E_2^{n,j}=\Ext^n_G(A_{-s},A_t)_{j-n}$ through step $m+1$. In this range layer zero vanishes by the reverse Hom assertion of \cref{thm:ends}, and layer three in positive degrees vanishes by \cref{lem:psi} and the forward Hom assertion. The survival argument for the middle layers works in steps $1,\dots,m$. Require also $s+t\ge m+N_0+1$. Then the stable indices $-s-t+n$ in these steps are at most $-N_0-1$, and the local cohomology vanishes by \cref{lem:tate}. Dualizing gives $\Tor^G_n(A_{-s},B_{-t})=0$ for $1\le n\le m$.

The Euler series of the total tensor product of the full minimal resolutions of $A_{-s}$ and $B_{-t}$ is $H_{A_{-s}}H_{B_{-t}}/H_G$, which equals~\eqref{eq:HN}. Beyond the linear range all generators in step $n$ still have internal degree at least $n$, so the remaining positive homology does not affect internal degrees at most six. The ordinary tensor product is supported in this range, as a quotient of the tensor product over $k$. So its series is exactly~\eqref{eq:HN}, and the canonical surjection onto $\gr N$ is an isomorphism.

Through step $d$ the total tensor complex is exact in positive degrees with minimal linear terms; exactness at $d$ ensures that its generators there are minimal. The ranks of the factors in step $l\le d$ are $b_{-s+l}$ and $c_{-t+l}$, by the strict covers. Hence for $0\le j\le d$
\[
\frac{\beta^G_j(\gr N)}{h}=\sum_{l=0}^j\frac{b_{-s+l}}{b_{-s}}\cdot\frac{c_{-t+j-l}}{c_{-t}}\longrightarrow\sum_{l=0}^j\lambda^{-l}\lambda^{-(j-l)} .
\]
The thresholds on $s,t$ depend only on $d$ and the two ends, with no restriction on their relative size.
\end{proof}

\section{Perpendicularity}\label{sec:perp}

For $W\in\cC^+$ and $Z\in\cC^-$, call $W$ and $Z$ \emph{perpendicular} if $\Tor^G_n(W(p),Z(t))=0$ for $n\gg0$, for a pair of sufficiently late cuts. By the strict linear covers, advancing either cut by one replaces the group in step $n>0$ by the group in step $n+1$, up to a grading shift. So perpendicularity is equivalent to vanishing in every positive step for all sufficiently large $p,t$, and it is unchanged by translating either object in either direction.

\begin{theorem}\label{thm:perp}
Fix one argument. Its perpendiculars in the other category form a full abelian subcategory, closed under extensions and both translations, whose kernels, images and cokernels are computed in the ambient category. In particular every pair in $\cA^+\times\cA^-$ is perpendicular.
\end{theorem}

\subsection{No maps into the normalized dual}
Here $W$ and $Z$ may each lie in either $\cC^+$ or $\cC^-$. We claim
\begin{equation}\label{eq:perpdual}
\Hom_G(W(p),Z(t)^\flat)_0=0\qquad(p,t\gg0).
\end{equation}
By \cref{prop:subrep}, applied in $\cC^+$ or $\cC^-$, each object satisfies subspace bounds with its own constant: subrepresentations of $d^W_p$ satisfy $u\le\lambda v+O_W(\lambda^{-p})$, and quotient representations satisfy $u\ge\lambda v-O_W(\lambda^{-p})$.

To apply these bounds to $Z(t)^\flat$, write $z_t=\dim_kZ_t$. The differential of $Z$ is the composite $G^{z_t}\to Z(t)\to G(1)^{z_{t-1}}$ of the cover and the embedding. Under $(U^\flat)_j=(U_{3-j})^*$ the two free modules are interchanged up to their ranks, by the multiplication pairing of $G$ in socle degree four. So the transposed differential realizes $Z(t)^\flat$ as the image of $G^{z_{t-1}}\to G(1)^{z_t}$. The map onto the image is a minimal cover since $Z(t)$ contains the ambient socle, and the image contains the socle of $G(1)^{z_t}$ by minimality of the cover of $Z(t)$. Let $U\subseteq Z_{t-1}^*$ and $V\subseteq Z_t^*$ form a subrepresentation of the transpose, of dimensions $u,v$. Each coefficient matrix of $d^Z_t$ carries $V^\perp$ into $U^\perp$, as one sees by pairing with $U$. So $d^Z_t$ has a quotient representation on $Z_t/V^\perp$, $Z_{t-1}/U^\perp$ of dimensions $v,u$, and dualizing a quotient reverses the construction. The quotient bound for $Z$ gives $u\le\lambda^{-1}v+O_Z(\lambda^{-t})$.

As in the proof of \cref{thm:ends}, a degree-zero map $W(p)\to Z(t)^\flat$ induces matrices on the heads and on the preceding free modules. Their images form a quotient representation for $W$ and a subrepresentation for the transpose. Hence $(\lambda-\lambda^{-1})v\le O_W(\lambda^{-p})+O_Z(\lambda^{-t})$, and both image ranks vanish by integrality. This proves~\eqref{eq:perpdual}, uniformly for all sufficiently late pairs of cuts.

\subsection{Images of morphisms}
\begin{proof}[Proof of \cref{thm:perp}]
Fix $Z\in\cC^-$, and let $W\to V$ be a morphism in $\cC^+$ between perpendiculars of $Z$, with kernel $K$, image $I$ and cokernel $P$. Choose $p,t$ such that the two short exact sequences of normalized images are exact from $p$ on and~\eqref{eq:perpdual} holds from these indices on for the finitely many objects involved.

\emph{Rows.} For $U\in\{W,V,K,I,P\}$ the groups $\Ext^n_G(U(p),Z(t)^\flat)$ are supported in internal degrees $j-n$ with $0\le j\le3$, since the resolutions are linear and $Z(t)^\flat$ lives in degrees $0$ to $3$. Call the part of internal degree $j-n$ in step $n$ \emph{row $j$}. In row zero no boundaries enter, and the cycles give $\Hom_G(U(p+n),Z(t)^\flat)_0$, which vanishes by~\eqref{eq:perpdual}. All four rows vanish in high steps for $W$ and $V$, by perpendicularity and graded duality.

\emph{Rows one and three for $I$.} In row one use the exact sequence for $0\to K(p)\to W(p)\to I(p)\to0$ in internal degree $1-n$. The group preceding $\Ext^n_G(I(p),Z(t)^\flat)_{1-n}$ is in row zero for $K$ in step $n-1$, and the group following it is in row one for $W$; both vanish for $n\gg0$. In row three use the injection $I\to V$. It is injective on coefficient spaces on the chosen tail, so the induced map of cochains from $V$ to $I$ is onto in every step and internal degree. In row three every cochain is a cycle, since the outgoing differential would take values in layer four. So the map is onto on row-three cohomology, and row three vanishes for $I$ in high steps.

\emph{Row two for $I$, by Euler characteristic.} For $u=\dim I_p$ and $v=\dim I_{p-1}$ the series of $I(p)$ is $Q(z)(u+vz)$, and reversing degrees gives $H_{Z(t)^\flat}(z)=Q(z)(z_{t-1}+z_tz)$. The Euler characteristics of the Hom complex in the individual internal degrees are the coefficients of
\[
H_{Z(t)^\flat}(z)\sum_{n\ge0}(-1)^n\beta^G_n(I(p))z^{-n}=\frac{H_{I(p)}(z^{-1})H_{Z(t)^\flat}(z)}{H_G(z^{-1})}=z^2(u+vz^{-1})(z_{t-1}+z_tz),
\]
using $Q(z^{-1})=z^{-2}Q(z)$. In internal degree $-m$, $m\ge0$, the only possible steps are $m,m+1,m+2,m+3$, in rows zero to three. For $m$ large all of them except possibly row two vanish, while the displayed polynomial has zero coefficient in degree $-m$. So $\Ext^{m+2}_G(I(p),Z(t)^\flat)_{-m}=0$, all high Ext groups for $I$ vanish, and $I$ is perpendicular to $Z$ by duality.

\emph{Closure.} The two short exact sequences on late cuts give perpendicularity of $K$ and $P$ by the Tor sequences. The same sequences give closure under extensions, and finite sums and summands preserve vanishing. Translation invariance was noted above. Symmetry of Tor and the common estimates give the same conclusions with the first argument fixed. By \cref{thm:ends}, the two original ends $L^+$ and $L^-$ are perpendicular. Fixing $L^-$ and taking the closure gives perpendicularity of every object of $\cA^+$ to $L^-$; fixing each of these in turn and taking the closure on the other side gives the assertion for $\cA^+\times\cA^-$.
\end{proof}

\begin{corollary}\label{cor:perptensor}
For a perpendicular pair of nonzero objects $W,Z$, the tensor product $W(p)\otimes_GZ(t)$ at all sufficiently late cuts is Koszul, level of degree two, and has Hilbert series $(w_p+w_{p-1}z)(z_t+z_{t-1}z)$.
\end{corollary}

\begin{proof}
The total tensor product of the two linear resolutions is a minimal linear resolution, and its Euler series gives the formula. Taking one earlier cut in the first argument still gives vanishing of the first Tor, so the two syzygy inclusions together embed the tensor product into $G(2)^{w_{p-1}z_{t-1}}$, as in the proof of \cref{thm:ends}. The degree-two coefficient is the dimension of the ambient socle.
\end{proof}

\section{Vanishing of morphisms between the two categories}\label{sec:separation}

\begin{theorem}\label{thm:separation}
Let $W\in\cD^+$ and $Z\in\cD^-$. Every germ of a chain map from $W$ to $Z$, or from $Z$ to $W$, is zero. In particular, for all sufficiently large $p,t$,
\[
\Hom_G(A_p,B_t)_0=\Hom_G(B_t,A_p)_0=0 .
\]
\end{theorem}

\emph{Strategy.} We bound the radical length of a tensor product of four local syzygies, normalized only by the two factors with negative indices; the bound does not depend on a common translation of the two positive indices (\cref{lem:fourlength}). It gives a bound, uniform in $p$, on the defect of a map $\Phi_p$ built from a pair of germs (\cref{lem:Phi}). If a morphism across the two categories had a nonzero image $I$, the pair $(I,I)$ would satisfy the same bound, but passing to the symmetric square of $I$ forces the defect to grow linearly in the rank.

\subsection{A length estimate for four local syzygies}
Throughout this section put
\[
N_i=X_{-i}\otimes_RY_{-i},\qquad h_i=b_{-i}c_{-i}.
\]
By \cref{lem:twofactor},
\begin{equation}\label{eq:Ni}
\mu N_i=h_i,\qquad\lim_{i\to\infty}\frac{\dim_k(\gr N_i)_1}{h_i}=2\lambda .
\end{equation}

\begin{lemma}\label{lem:fourlength}
There is a constant $C$, depending only on $R$, $M$, $N_0$ and the fixed resolutions, such that for all $s,t\ge1$ and $i\ge s+t+N_0+4$
\begin{equation}\label{eq:fourlength}
\frac{\len\mm(X_s\otimes_RY_t\otimes_RN_i)}{h_i}\le C\bigl(\lambda^{s-t}+\lambda^{t-s}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
All constants below are independent of $s,t,i$.

\emph{Step 1: rank bounds.} By~\eqref{eq:profile} the outward growing terms of both rank sequences have positive coefficients on each end. Enlarging a constant $C_0$ to include the finitely many intervening ranks,
\begin{equation}\label{eq:C0}
C_0^{-1}\lambda^{|k|}\le b_k,\,c_k\le C_0\lambda^{|k|}\qquad(k\in\Z).
\end{equation}
In particular adjacent rank ratios are bounded, and $b_{-i+d}/b_{-i}$, $c_{-i+d}/c_{-i}\le C_0^2\lambda^{-d}$ for $0\le d\le i$.

\emph{Step 2: a three-factor bound.} Let $m,t\ge0$ and $i\ge m+t+N_0+4$. We claim that for $n=1,2$
\begin{equation}\label{eq:threebound}
\len H_n(X_k,Y_t,Y_{-i})\le C_1\,b_k\,c_{-i+t}\qquad\bigl(k\in[0,m]\cup[-i,-i+m]\bigr),
\end{equation}
with $C_1$ independent of $m$ and $k$. Put $u_*=\min(t,N_0)$, and for $u_*<u\le t$ set $v=-i+t-u$. The two cover sequences ending in $Y_{u-1}$ and $Y_v$ give connecting maps
\[
H_{n+1}(X_k,Y_{u-1},Y_v)\to H_n(X_k,Y_u,Y_v),\qquad H_{n+1}(X_k,Y_{u-1},Y_v)\to H_n(X_k,Y_{u-1},Y_{v+1}).
\]
Both are isomorphisms if mixed Tor vanishes in degrees $j=n,n+1$. For the first, $k+v+j\le m-i+t+3\le-N_0-1$. For the second, if $0\le k\le m$ then $k+u-1+j\ge N_0$, since every step taken has $u>N_0$; if $-i\le k\le-i+m$ then $k+u-1+j\le-i+m+t+2\le-N_0-1$. So~\eqref{eq:mixedtor} applies at every step. Decreasing $u$ from $t$ to $u_*$ identifies the group in~\eqref{eq:threebound} with $H_n(X_k,Y_{u_*},Y_{-i+t-u_*})$; for $t\le N_0$ no transfer is needed. Resolve the first two factors of this product. The degree-$n$ term has length $\len Y_{-i+t-u_*}\sum_{j=0}^nb_{k+j}c_{u_*+n-j}$. Here $0\le u_*+n-j\le N_0+2$, so $c_{u_*+n-j}$ is bounded; moreover $b_{k+j}\le C_0^2\lambda^2b_k$ and $\len Y_{-i+t-u_*}\le\len(R)c_{-i+t-u_*}\le\len(R)C_0^2\lambda^{N_0}c_{-i+t}$. This proves~\eqref{eq:threebound}.

\emph{Step 3: transfer between the two $X$-indices.} Take $s,t,i$ as in the lemma, put $m=s-1$, and let
\[
\mathcal F_l=\len H_1(X_l,X_{-i+m-l},Y_t,Y_{-i})\qquad(0\le l\le m).
\]
For $1\le l\le m$ put $k=-i+m-l$. The groups of lengths $\mathcal F_l$ and $\mathcal F_{l-1}$ receive connecting maps from $H_2(X_{l-1},X_k,Y_t,Y_{-i})$. Bounding kernels and cokernels by the adjacent terms of the two homology sequences gives
\[
|\mathcal F_l-\mathcal F_{l-1}|\le\sum_{n=1}^2\bigl(b_{l-1}\len H_n(X_k,Y_t,Y_{-i})+b_k\len H_n(X_{l-1},Y_t,Y_{-i})\bigr).
\]
Both $k$ and $l-1$ lie in the ranges of~\eqref{eq:threebound}, so by~\eqref{eq:C0}
\[
\frac{|\mathcal F_l-\mathcal F_{l-1}|}{h_i}\le4C_1b_{l-1}\frac{b_{-i+m-l}\,c_{-i+t}}{b_{-i}\,c_{-i}}\le C_2\lambda^{2l-1-m-t}.
\]
Summing from $l=1$ to $m$ costs at most $C_2\lambda^{m-1-t}/(1-\lambda^{-2})$, including the empty sum when $m=0$. For $\mathcal F_0$, resolve $X_0,X_{-i+m},Y_t$ and tensor with $Y_{-i}$. The degree-one term has length at most $C_3b_{-i+m}c_tc_{-i}$, by the adjacent rank bounds and $\len Y_{-i}\le\len(R)c_{-i}$. So $\mathcal F_0/h_i\le C_4\lambda^{t-m}$, and altogether
\begin{equation}\label{eq:Fm}
\mathcal F_m/h_i\le C_5(\lambda^{m-t}+\lambda^{t-m}).
\end{equation}

\emph{Step 4: four inclusions.} Starting with $P=X_s\otimes_RY_t\otimes_RN_i$, replace each factor in turn by its containing free module, in the order $X_s,Y_t,X_{-i},Y_{-i}$. Since $H_1(V\Lt_RP^\bullet)\to\Tor^R_1(V,H_0(P^\bullet))$ is surjective for a module $V$ and a derived product $P^\bullet$ (as in the proof of \cref{prop:socle3}), the first map has kernel of length at most $\len\Tor^R_1(X_{s-1},Y_t\otimes_RN_i)\le\mathcal F_m$. The second kernel has length at most $b_{s-1}\len H_1(X_{-i},Y_{t-1},Y_{-i})$; divided by $h_i$ this is at most $C_1b_{s-1}c_{-i+t-1}/c_{-i}\le C_6\lambda^{s-t}$, by~\eqref{eq:threebound} with $t-1$ and by~\eqref{eq:C0}. The third map is injective by~\eqref{eq:mixedtor} for $\Tor^R_1(X_{-i-1},Y_{-i})$, since $-2i\le-N_0-1$, and the fourth is injective because all remaining factors are free. Each inclusion lands in the radical of the free module, so the composite takes $P$ into the fourth radical power of a free module and kills $\mm P$, since $\mm^5=0$. Its kernel length is at most the sum of the four kernel lengths. Replacing $m$ by $s-1$ in~\eqref{eq:Fm} costs at most a factor $\lambda$, which proves~\eqref{eq:fourlength}.
\end{proof}

\subsection{A uniform bound for pairs of germs}
Let $W,Z$ be germs of linear complexes, and put $\Gamma_i=\gr N_i$. The two differentials from index $p+1$ to $p$ act on the corresponding factors and multiply into $\Gamma_i$. Adding the two gives
\begin{equation}\label{eq:Phi}
\Phi_{p,i}(W,Z)\colon\bigl((W_{p+1}\otimes Z_p)\oplus(W_p\otimes Z_{p+1})\bigr)\otimes(\Gamma_i)_0\longrightarrow W_p\otimes Z_p\otimes(\Gamma_i)_1,
\end{equation}
with all tensor products over $k$.

\begin{lemma}\label{lem:Phi}
If $W\in\cD^+$ and $Z\in\cD^-$, then for all sufficiently large $p$
\begin{equation}\label{eq:Phibound}
\limsup_{i\to\infty}\frac{\dim_k\ker\Phi_{p,i}(W,Z)+\dim_k\coker\Phi_{p,i}(W,Z)}{h_i}\le C_{W,Z},
\end{equation}
where $C_{W,Z}$ does not depend on $p$. The same holds for each pair $\Theta^{e_1}W,\Theta^{e_2}Z$ of independent translates, with the constant and the threshold on $p$ allowed to depend on $W,Z,e_1,e_2$.
\end{lemma}

\begin{proof}
\emph{The original ends.} Take $W=\Theta^{e_1}L^+$ and $Z=\Theta^{e_2}L^-$. Put $s=p+e_1$, $t=p+e_2$ and $P=X_s\otimes_RY_t\otimes_RN_i$. The presentations of $X_s$ and $Y_t$ express $P$ as a quotient of $N_i^{b_sc_t}$. Both relation matrices have entries in $\mm$, so all relations lie in $\mm N_i^{b_sc_t}$, and modulo $\mm^2N_i^{b_sc_t}$ their images are exactly those of~\eqref{eq:Phi}. So the cokernel of $\Phi_{p,i}$ has dimension $\len(\mm P/\mm^2P)$. \Cref{lem:fourlength} bounds the normalized cokernel by $C(\lambda^{e_1-e_2}+\lambda^{e_2-e_1})$ for $i\ge2p+e_1+e_2+N_0+4$ once $s,t\ge1$. We let $i\to\infty$ with $p,e_1,e_2$ fixed, and the bound holds for every such $p$.

\emph{Kernel versus cokernel.} For any pair of recurrent germs,~\eqref{eq:Ni} gives
\[
\lim_{i\to\infty}\frac{\dim\ker\Phi_{p,i}-\dim\coker\Phi_{p,i}}{h_i}=(w_{p+1}-\lambda w_p)z_p+w_p(z_{p+1}-\lambda z_p)=O_{W,Z}(1),
\]
since each rank is $O(\lambda^p)$ and each difference in parentheses is $O(\lambda^{-p})$. So a bound for either normalized dimension in~\eqref{eq:Phibound} suffices.

\emph{Closure.} Fix one variable and require~\eqref{eq:Phibound} for all independent translates of the pair. We check closure in the other variable within its category $\cC^\pm$. Every object there is recurrent, and exact sequences are pointwise exact on late tails by \cref{thm:C}. On such a tail both spaces of~\eqref{eq:Phi} are exact functors of the coefficient spaces of the varying variable.
\begin{itemize}
\item For a subobject, the kernel injects into the original kernel, and the dimension difference bounds the cokernel.
\item For a quotient, the original cokernel surjects onto the new one, and the dimension difference bounds the kernel. These two cases include kernels and cokernels of morphisms.
\item For an extension, the snake lemma bounds each dimension for the middle term by the sum for the outer terms.
\item Direct sums give direct sums of the maps~\eqref{eq:Phi}, so the bounds add, and a summand inherits both bounds.
\item An isomorphism identifies the maps on a late tail, and a translation only changes the pair $(e_1,e_2)$.
\end{itemize}
In each case only finitely many input bounds occur, and we take a common threshold on $p$; no constant needs to be uniform in $e_1,e_2$. With $L^-$ fixed, these closure properties give the assertion for all of $\cD^+$; with each such object fixed, they then give it for all of $\cD^-$.
\end{proof}

\subsection{Symmetric squares}
\begin{proof}[Proof of \cref{thm:separation}]
Suppose a morphism $W\to Z$ has nonzero pointwise image germ $I$, and put $u_p=\dim I_p$.

\emph{$I$ is recurrent.} The test bound~\eqref{eq:testbound} for $Z$ bounds the kernel for $I$ by restriction. Since the ratio of the first layer to the head of the test module tends to $\lambda$, this gives $u_p-\lambda u_{p-1}\le C_Z\lambda^{-p}$. The cokernel bound for $W$, applied to its quotient $I$, gives $u_p-\lambda u_{p-1}\ge-C_W\lambda^{-p}$; the two estimates may use different test modules. Hence
\[
u_{p+1}-au_p+u_{p-1}=(u_{p+1}-\lambda u_p)-\lambda^{-1}(u_p-\lambda u_{p-1})=O(\lambda^{-p}).
\]
The left side is an integer, so it eventually vanishes, and $u_p=\alpha\lambda^p+\beta\lambda^{-p}$ eventually, with $\alpha>0$. By \cref{lem:recurrentsub}, $I$ lies in $\cD^+$ as a quotient of $W$ and in $\cD^-$ as a subobject of $Z$. So \cref{lem:Phi} gives~\eqref{eq:Phibound} for $(I,I)$.

\emph{The symmetric square.} Let $\tau$ interchange the two copies of $I$ in~\eqref{eq:Phi}, exchanging the two source summands; $\Phi_{p,i}(I,I)$ commutes with $\tau$. Divide each space by the image of $1-\tau$. The source becomes one copy of $I_{p+1}\otimes I_p\otimes(\Gamma_i)_0$, and the target becomes $\Sym^2_k(I_p)\otimes(\Gamma_i)_1$. The induced cokernel is a quotient of the original one; this uses only right exactness of coinvariants and holds in characteristic two as well. Since $\dim\Sym^2_k(I_p)=u_p(u_p+1)/2$,~\eqref{eq:Ni} gives
\[
\liminf_{i\to\infty}\frac{\dim\coker\Phi_{p,i}(I,I)}{h_i}\ge\lambda u_p(u_p+1)-u_{p+1}u_p=\lambda u_p+O(1),
\]
because $u_p(\lambda u_p-u_{p+1})=\beta(\lambda-\lambda^{-1})(\alpha+\beta\lambda^{-2p})$ is bounded. The lower bound tends to infinity with $p$, contradicting~\eqref{eq:Phibound}. For a morphism $Z\to W$ the two tests for recurrence exchange roles, and the image again lies in both categories, giving the same contradiction.

\emph{The graded statement.} Choose separate thresholds for the two original ends so that the covers and socle inclusions used in \cref{prop:Hom} hold for all cuts beyond them. For $p,t$ beyond these thresholds, translate the two ends by $p$ and $t$ and use zero as their common cut. The proof of \cref{prop:Hom} identifies maps between $A_p$ and $B_t$, in either direction, with maps of the translated germs in the ambient category, and both Hom spaces vanish. The thresholds do not depend on $p-t$.
\end{proof}

\section{Self-Tor}\label{sec:selftor}

For $W$ in $\cC^+$ or $\cC^-$ write $U_s=W(s)$ for the normalized image at a late cut. Since its resolution is linear, the lowest possible internal degree in $\Tor^G_n(U_s,U_s)$ is $n$.

\begin{theorem}\label{thm:selftor}
Let $W\neq0$ in $\cC^+$ or $\cC^-$. For every sufficiently large cut $s_0$, the module $U=W(s_0)$ satisfies $\Tor^G_n(U,U)_n\neq0$ for some $n>0$.
\end{theorem}

We take $W\in\cC^+$; interchanging $M$ and $DM$ gives the proof for $\cC^-$. As in \cref{sec:separation}, the image of $1-\tau$ produces cycles, now for two copies of $U_p$ at a variable cut $p$. Moving both indices back to $s_0$ turns these cycles into a lower bound in homological degree $2(p-s_0)+1$, which only nonzero self-Tor can supply.

\subsection{A coefficient module with small higher Tor}
For this section double the first negative index and put
\[
N'_i=X_{-2i}\otimes_RY_{-i},\qquad\Gamma'_i=\gr N'_i,\qquad h'_i=b_{-2i}c_{-i}.
\]
Tensoring $N'_i$ with the consecutive syzygies $Y_i$ and $Y_{i+1}$ recovers two of the tests defining $\cC^+$, namely $T_\emptyset$ and $T_{\{1\}}$. \Cref{lem:twofactor} gives
\begin{equation}\label{eq:Gammaprime}
\lim_{i\to\infty}\frac{H_{\Gamma'_i}(z)}{h'_i}=(1+\lambda z)^2,\qquad\lim_{i\to\infty}\frac{\beta^G_j(\Gamma'_i)}{h'_i}=(j+1)\lambda^{-j}\quad(j\ge0),
\end{equation}
the first limit coefficientwise, and for each fixed $d$ the minimal graded resolution of $\Gamma'_i$ is linear through step $d$ for all large $i$.

\begin{lemma}\label{lem:smalltor}
There is a constant $K_W$ such that for every sufficiently large $s$ and every $n\ge1$
\begin{equation}\label{eq:smalltor}
\limsup_{i\to\infty}\frac{\dim_k\Tor^G_n(U_s,\Gamma'_i)}{h'_i}\le K_W\lambda^{-s-n}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: a graded exact sequence.} Put $T^0_i=Y_i\otimes_RN'_i$ and $T^1_i=Y_{i+1}\otimes_RN'_i$. The cover sequence of $Y_i$ gives a right exact sequence $T^1_i\to(N'_i)^{c_i}\to T^0_i\to0$. Let $J_i$ be the image of the first map, filtered by $F^dJ_i=J_i\cap\mm^d(N'_i)^{c_i}$. For each $d$ the surjection onto $T^0_i$ takes $\mm^d(N'_i)^{c_i}$ onto $\mm^dT^0_i$ with kernel $F^dJ_i$. Comparing these sequences at $d$ and $d+1$ gives the layers of an exact sequence
\begin{equation}\label{eq:JGT}
0\to\gr_FJ_i\to(\Gamma'_i)^{c_i}\to\gr T^0_i\to0 .
\end{equation}

\emph{Step 2: comparing $J_i$ with $T^1_i$.} Let $\pi_i\colon T^1_i\to J_i$ be the surjection. The inclusion of $Y_{i+1}$ into the free cover of $Y_i$ lands in its radical, so $F^1J_i=J_i$ and $\pi_i(\mm^{d-1}T^1_i)\subseteq F^dJ_i$ for $d\ge1$. Filter the source by $\mm^{\max(0,d-1)}T^1_i$. Then $\pi_i$ induces $\gr_F\pi_i\colon(\gr T^1_i)(-1)\to\gr_FJ_i$, which need not be onto. By~\eqref{eq:tests} and $c_{i+1}/c_i\to\lambda$,
\[
\frac{H_{\gr T^0_i}(z)+zH_{\gr T^1_i}(z)}{c_ih'_i}\longrightarrow(1+\lambda z)+\lambda z(1+\lambda z),
\]
which is the limit in~\eqref{eq:Gammaprime}. By~\eqref{eq:JGT} the comparison has the same limiting normalized dimensions on both sides in each internal degree, and all layers above degree five vanish since $\mm^5=0$. So \cref{lem:filtcomp} applies with normalization $c_ih'_i$: the kernel and cokernel of $\gr_F\pi_i$ have dimension $o(c_ih'_i)$.

\emph{Step 3: the bound.} Fix $s,n$ and tensor the linear resolution of $U_s$ with $\gr T^\epsilon_i$, $\epsilon=0,1$. In step $n$ and internal degree $n$, the homology is bounded in dimension by the kernel of the test map~\eqref{eq:testmap} at $s+n$; in internal degree $n+1$, by its cokernel at $s+n+1$. In step $n$ the higher internal degrees contribute $o(c_ih'_i)$ in total by~\eqref{eq:tests}, since $w_{s+n}$ is fixed as $i$ varies. The head dimensions of the two triples are $c_ih'_i$ and $c_{i+1}h'_i$. So the upper limit of the total homology dimension divided by $c_ih'_i$ is at most a constant depending only on $W$ times $\lambda^{-s-n}$. Shifting the coefficient by one preserves total dimensions, and replacing $(\gr T^1_i)(-1)$ by $\gr_FJ_i$ changes the homology dimension by $o(c_ih'_i)$ for fixed $s,n$: factor the comparison through its image and use the Tor sequences for its kernel and cokernel $V$, where the term in resolution degree $j$ has dimension $w_{s+j}\dim_kV$ and only $j=n-1,n,n+1$ matter. Now~\eqref{eq:JGT} bounds $c_i\dim_k\Tor^G_n(U_s,\Gamma'_i)$ by the sum of the homology dimensions for its outer terms. Dividing by $c_ih'_i$ and taking the upper limit proves~\eqref{eq:smalltor}, with $K_W=C_W(1+\lambda^{-1})(1+\lambda)$ for the constant $C_W$ of~\eqref{eq:testbound}. The terms discarded before the limit may depend on $s,n$; the constant does not.
\end{proof}

\subsection{Cycles from interchanging the two factors}
For late indices $r,s$ put
\[
d_n(r,s;i)=\dim_kH_n\bigl(U_r\Lt_GU_s\Lt_G\Gamma'_i\bigr)_n .
\]
Computing with the linear resolutions of $U_r,U_s$ shows that homology in step $n$ starts in internal degree at least $n$.

\begin{lemma}\label{lem:swapcycles}
For all sufficiently large $s_0$ and all $p\ge s_0$, with $n=2(p-s_0)+1$,
\[
\liminf_{i\to\infty}\frac{d_n(s_0,s_0;i)}{h'_i}\ge\lambda w_p-C_W,
\]
with $C_W$ independent of $p$ and $s_0$.
\end{lemma}

\begin{proof}
\emph{The start: $r=s=p$.} In internal degree one, the first differential is the map~\eqref{eq:Phi} for $(W,W)$ with coefficient $\Gamma'_i$, with positive signs on both summands, and no boundaries arrive in this internal degree from step two. So $d_1(p,p;i)$ is its kernel dimension. The differential commutes with the interchange $\tau$ of the factors, so it restricts to the images of $1-\tau$. On the source, $\tau$ exchanges the two summands, and the image has dimension $w_{p+1}w_ph'_i$. On $W_p^{\otimes2}$ the image has basis $e_j\otimes e_l-e_l\otimes e_j$, $j<l$, for a basis $(e_j)$ of $W_p$; these remain independent in characteristic two. Subtracting the target dimension of the restricted map from its source dimension and using~\eqref{eq:Gammaprime},
\[
\liminf_{i\to\infty}\frac{d_1(p,p;i)}{h'_i}\ge w_{p+1}w_p-\lambda w_p(w_p-1)=\lambda w_p+O_W(1),
\]
since $w_p(w_{p+1}-\lambda w_p)=O_W(1)$ by the recurrence.

\emph{Moving back.} For $r>s_0$, tensor the cut sequence $0\to U_r(-1)\to G^{w_{r-1}}\to U_{r-1}\to0$ in the derived sense with $U_s$ and $\Gamma'_i$. For $j\ge1$, in internal degree $j+1$, the connecting map from step $j+1$ to step $j$ gives
\[
d_{j+1}(r-1,s;i)\ge d_j(r,s;i)-w_{r-1}\dim_k\Tor^G_j(U_s,\Gamma'_i)_{j+1};
\]
the shift by $-1$ selects internal degree $j$ in the unshifted group counted by $d_j(r,s;i)$. The same holds with $r,s$ interchanged. Starting at $(p,p)$ in degree one, lower the indices alternately until both equal $s_0$. When lowering $r$ we have $|r-s|\le1$, and by \cref{lem:smalltor} the upper limit of the subtracted term divided by $h'_i$ is at most $K_Ww_{r-1}\lambda^{-s-j}\le K'_W\lambda^{-j}$; the same bound holds when lowering $s$. For fixed $p$ there are only $2(p-s_0)$ inequalities to sum before taking the lower limit in $i$, and the total normalized loss is at most $K'_W\sum_{j\ge1}\lambda^{-j}$, independently of $p$ and $s_0$.
\end{proof}

\subsection{Nonvanishing in the lowest internal degree}
Fix a large $s_0$, put $U=U_{s_0}$ and $t_m=\dim_k\Tor^G_m(U,U)_m$. In the derived tensor product defining $d_n(s_0,s_0;i)$, resolve one copy of $U$ and $\Gamma'_i$, leaving the other copy of $U$ in degree zero. Filter the double complex by the resolution degree of $\Gamma'_i$. Its first page at bidegree $(j,m)$ is the $j$th free term of the resolution of $\Gamma'_i$ tensored over $G$ with $\Tor^G_m(U,U)$. For fixed $n$ and large $i$ the former is $G(-j)^{\beta^G_j(\Gamma'_i)}$ for $0\le j\le n$. The spectral sequence lies in the first quadrant and the graded pieces of the abutment are subquotients of the first page, so internal degree $n$ along the diagonal $j+m=n$ gives $d_n(s_0,s_0;i)\le\sum_{j=0}^n\beta^G_j(\Gamma'_i)t_{n-j}$. Divide by $h'_i$ and let $i\to\infty$ for each fixed $n=2(p-s_0)+1$. By~\eqref{eq:Gammaprime} and \cref{lem:swapcycles},
\begin{equation}\label{eq:selftorineq}
\sum_{j=0}^n(j+1)\lambda^{-j}t_{n-j}\ge\lambda w_p-C_W .
\end{equation}

\begin{proof}[Proof of \cref{thm:selftor}]
If $t_m=0$ for all $m>0$, the left side of~\eqref{eq:selftorineq} is $(n+1)\lambda^{-n}t_0$, which tends to zero as $p\to\infty$ with $s_0$ fixed. The right side tends to infinity, since $w_p\sim\alpha_W\lambda^p$ with $\alpha_W>0$. So $t_m>0$ for some $m>0$.
\end{proof}

\subsection{Theorem B}\label{sec:proofB}
We now collect the results of Part~II. The categories $\cA^\pm\subseteq\cD^\pm\subseteq\cC^\pm$ are those of \cref{def:C,def:AD}.

\begin{theorem}[Theorem~B, full statement]\label{thm:Bfull}
\ThmBbody
\end{theorem}

\begin{proof}
The categories are closed under $\Theta^{\pm1}$ by \cref{thm:C} and by construction. (B1) holds by \cref{prop:Lin} and the definition of $\cA^\pm$. (B2) is \cref{thm:C}, (B3) is \cref{prop:Hom}, (B4) is \cref{thm:perp} together with the remark preceding it, (B5) is \cref{thm:separation}, (B6) is \cref{thm:selftor}, and (B7) is \cref{lem:recurrentsub} together with the definition of $\cD^\pm$.
\end{proof}

\begin{remark}[Running example]\label{rem:exB}
In the ring $R_{\mathrm{ex}}=S\otimes_kS$ of \cref{sec:example}, consider the germs of the linear resolutions $S\otimes_k\mathbf K$ of $U=S\otimes_kk$ and $\mathbf K\otimes_kS$ of $V=k\otimes_kS$. Their ranks are $\beta_n=(\lambda^{n+1}-\lambda^{-n-1})/(\lambda-\lambda^{-1})$, so $\alpha=\lambda/(\lambda-\lambda^{-1})>0$ and $\beta=-\lambda^{-1}/(\lambda-\lambda^{-1})<0$, and their normalized images are Koszul and level of degree three with the Hilbert series of~(B2). They are perpendicular by the K\"unneth formula, as in~(B4). They admit no nonzero morphisms in either direction, as in~(B5). Indeed, the differential of $S\otimes_k\mathbf K$ involves only $1\otimes S_1\subseteq G_1$ and that of $\mathbf K\otimes_kS$ only $S_1\otimes1$. For a morphism $f$ the two sides of the chain-map identity therefore lie in complementary summands, so the target differential kills the image of $f$. A constant column killed by the differential of a minimal resolution is zero, by exactness and minimality together, so $f=0$.

These two germs are not, however, the two ends of the complete resolution of one module. In the proof the two ends come from a module and its local dual. Here
\[
D_RU=\Hom_R(U,R)\cong(0:_R1\otimes\mm_S)=S\otimes_k\soc S\cong U
\]
as ungraded modules, so $U$ is self-dual and $V\not\cong D_RU$. Both ends of the complete resolution of $U$ are copies of the first germ, and they are not perpendicular. Part~III exploits the relation between the two ends that the pair $U,V$ lacks. The sign $\beta<0$ is the one that Theorem~C forces.
\end{remark}
\partheading{III}{Duality and finite length}

Part~III proves Theorem~C. Transposing the differentials turns a germ of linear complexes into a germ of modules over the Yoneda algebra $E=G^!$, where every bounded-below graded module with finite-dimensional weight spaces has projective dimension at most four (\cref{lem:Efinite}). On this side local duality becomes the derived dual $\mathbf R\Hom_E(-,E)$. We show that for objects of $\bP(\cA^\pm)$ this dual is concentrated in cohomological degree two on germs, that is, in high weights. A growth argument removes $D^0$, and a Clifford algebra removes $D^1$ on one side, chosen once for all (\cref{sec:clifford}); a local spectral sequence ties $D^2$ to the opposite end of the complete resolution (\cref{sec:local}); separation and self-Tor make $D^3$ vanish in high weights (\cref{sec:concentration}). This is a statement about germs. For a nonzero object with late normalized image $U$, the module $D^3P_U$ is nonzero in weight $-3$, by the dual of~\eqref{eq:Eres}; it is finite-dimensional, so its germ vanishes. On germs, the second dual is then an exact anti-equivalence. It forces the decaying coefficient $\beta_W$ of every nonzero object to be negative, so $(\alpha_W,-\beta_W)$ is a pair of positive coordinates that is additive in exact sequences, lies in a fixed lattice and increases along strict inclusions; this gives finite length.

The running example shows what Part~III adds to Part~II. Its two germs have the growth and the Tor vanishing predicted in Part~II, but they do not come from a single module and its local dual (\cref{rem:exB}). The argument below uses exactly this relation between the two ends.

\section{The Koszul dual dictionary}\label{sec:dictionary}

\subsection{Two algebras, two gradings}
Put $V=G_1$ and $I=\ker(V\otimes_kV\to G_2)$, and let
\[
E=G^!=T_k(V^*)/(I^\perp),\qquad q(t)=Q(-t)=1-at+t^2,
\]
where $T_k$ is the tensor algebra and $(I^\perp)$ is the ideal generated by the annihilator of $I$. Write $x_1,\dots,x_{2a}$ and $g_1,\dots,g_{2a}$ for dual bases of $V$ and $V^*$. Since $I$ contains $x\otimes y-y\otimes x$, every quadratic relation of $E$ is a symmetric tensor. Hence reversing words, without signs, defines a $k$-linear anti-involution $\iota$ of $E$ fixing every $g_l$; this holds in characteristic two as well.

We speak of \emph{internal degree} over $G$ and of \emph{weight} over $E$. Unless stated otherwise an $E$-module is a graded left module and a morphism has weight zero; derived Hom over $E$ includes homogeneous maps of every weight. \Cref{tab:conventions} fixes the conventions for Part~III.

\begin{table}[ht]
\small
\begin{tabularx}{\textwidth}{@{}l X@{}}
\toprule
Operation & Convention\\
\midrule
grading shifts & $U(c)_j=U_{j+c}$ over $G$, and $P(c)_n=P_{n+c}$ over $E$\\
cohomological shift & $H^j(Z[s])=H^{j+s}(Z)$; in the graded stable category $[1]=\Omega^{-1}$\\
field duality & $(U^\vee)_j=(U_{-j})^*$ and $U^\flat=U^\vee(-3)$, so $(U^\flat)_j=(U_{3-j})^*$\\
local duality & $D=\Hom_R(-,R)$, with $Dk\cong k$ fixed by a socle generator\\
Yoneda action & postcomposition acts on the left on $\Ext^*(U,k)$; precomposition acts on the right on $\Ext^*(k,U)$\\
change of side & a right module becomes a left module by $e\cdot v=v\,\iota(e)$\\
derived dual & $P^\dagger=\mathbf R\Hom_E(P,E)$, with the change of side above; $D^jP=H^j(P^\dagger)$\\
translation & $\Theta$ on linear complexes becomes $(1)$ on transposed $E$-module germs\\
\bottomrule
\end{tabularx}
\caption{Conventions for Part~III.}\label{tab:conventions}
\end{table}

In particular $(Z(c)[s])^\dagger\cong Z^\dagger(-c)[-s]$ for a complex $Z$ of graded $E$-modules. A complex is \emph{perfect} if it is isomorphic in the derived category to a bounded complex of finite graded free modules; for perfect $Z$, evaluation on the free terms gives a natural isomorphism $Z\cong Z^{\dagger\dagger}$.

\subsection{Linear resolutions as modules}
We use Koszul duality in the form of~\cite{PP,Pr,BGS}, specifying the action and the comparison maps because we apply them to a filtered complex over $R$. For a class of degree $d$ we use an unsigned comparison from the resolution starting at step $d$ to the target resolution starting at step zero. Written as a map of shifted complexes with the usual signed shift, its component with target step $n$ is multiplied by $(-1)^{dn}$. We use the unsigned convention when composing extensions.

\begin{lemma}\label{lem:yoneda}
The Yoneda algebra of $G$ is $E$, and $H_E(t)=1/q(t)^2$. Let $U$ be a finite graded $G$-module generated in degree zero with a linear resolution, and put $P_U=\Ext^*_G(U,k)$, graded by the Ext index. Then $P_U$ is the sequence of dual coefficient spaces of the resolution of $U$, on which $g_l$ acts by the transposed coefficients of $x_l$ in the differentials. It has a graded free resolution over $E$
\begin{equation}\label{eq:Eres}
\cdots\to E(-j)\otimes_kU_j^*\xrightarrow{\ \partial_j\ }E(1-j)\otimes_kU_{j-1}^*\to\cdots\to E\otimes_kU_0^*\to P_U\to0,
\end{equation}
where $\partial_j(b\otimes\eta)=\sum_lbg_l\otimes(\eta x_l)$ and $(\eta x_l)(u)=\eta(x_lu)$.
\end{lemma}

\begin{proof}
Koszulity identifies the minimal resolution of $k$ with $\mathbf K_n=G(-n)\otimes_kE_n^*$, where $E_n^*\subseteq V^{\otimes n}$ is cut out by requiring each consecutive pair of tensor positions to lie in $I$; the differential multiplies the first letter into $G$. Contracting the last $d$ letters with $e\in E_d$ gives the unsigned comparison $\mathbf K_{n+d}\to\mathbf K_n$ lifting $e$. Precomposition with it multiplies a residue cochain on the right by $e$, which fixes the order of the Yoneda product. The Euler identity for $\mathbf K$ gives $H_E(t)=1/H_G(-t)$.

In the linear resolution of $U$, a class in $\Ext^n_G(U,k)$ is a functional on the generators in step $n$. Composing with $g_l$ reads the coefficient of $x_l$ in the next differential: lift the functional to a row with values in the degree-zero term of $\mathbf K$; on the next term the comparison expresses the resulting row of linear forms through the generators $x_l$ of the augmentation ideal, and their coefficients give the comparison to $\mathbf K_1$. This proves the action formula. The letters jointly span each next space, since a constant column killed by the differential of a minimal resolution in positive degree is zero. So $P_U$ is generated by $U_0^*$, and the relations in weight one are the image of $\partial_1$, by dualizing the degree-one presentation of $U$.

In weight $n$ the field dual of the free complex in~\eqref{eq:Eres} has terms $E_i^*\otimes_kU_{n-i}$ with $i=n-j$. Transposing right multiplication contracts the last letter, so reversing the tensor positions in $E_i^*$ identifies this complex with the part of internal degree $n$ of $\mathbf K\otimes_GU$. Its homology is confined to $i=n$ by linearity, where its dimension is $\dim_k\Ext^n_G(U,k)$. So the surjection onto $P_U$ induced by the linear relations is an isomorphism.
\end{proof}

\begin{lemma}\label{lem:Efinite}
A bounded-below graded $E$-module with finite-dimensional weight spaces has a minimal free resolution of length at most four, possibly with infinitely many generators. A finite-dimensional graded $E$-module $F$ is perfect, with $D^jF=0$ for $j\neq4$ and $D^4F$ finite-dimensional.
\end{lemma}

\begin{proof}
Apply~\eqref{eq:Eres} to $U=G$ to resolve $k$ over $E$; the resolution ends with $E(-4)\otimes G_4^*$. Its dual complex, after reversal by $\iota$, is the same complex read backwards with weights shifted by four: $G_j^*\cong G_{4-j}$ by multiplication and a fixed identification $G_4=k$, and multiplication by $x_l$ is self-adjoint for these pairings. So $D^4k\cong k(4)$ and the other duals vanish. A finite-dimensional graded module is an iterated extension of weight shifts of $k$, which gives the second assertion. For the first, choose minimal homogeneous generators of successive kernels, weight by weight; this gives a minimal resolution because weights are bounded below. Its generator spaces at step $j$ are $\Tor^E_j(k,-)$, and reversing sides in the resolution of $k$ gives a right resolution of length four, so they vanish for $j>4$.
\end{proof}

\subsection{From germs of linear complexes to germs of modules}\label{sec:germmodules}
A linear complex is given by the coefficient matrices of the $x_l$. Transposing them gives an action of the $g_l$ on the dual coefficient spaces, and the identities for two successive differentials are exactly the relations $I^\perp$. The construction is reversible with arrows reversed. It identifies the category of all germs of linear complexes with the opposite of the category of germs of bounded-below, locally finite graded $E$-modules; on the latter side a morphism is an $E$-linear map of weight zero on a sufficiently high truncation, and maps agreeing in high weights are identified. Write $\pi P$ for the germ of such a module $P$. The functor $\pi$ is exact, and $\pi P=0$ exactly when $P$ is finite-dimensional. For a germ $W$ of linear complexes write $\bP W$ for its transposed module germ, and for a category $\cX$ of germs write $\bP(\cX)$ for the image. Thus $\bP$ is a contravariant equivalence, and a subobject of module germs corresponds to a quotient of linear complexes.

If $\pi P=\bP W$ with $W\in\cC^\pm$, then for every sufficiently large $p$ there is an isomorphism of modules
\begin{equation}\label{eq:truncP}
P_{\ge p}(p)\cong P_{W(p)},
\end{equation}
because the coefficient spaces of the resolution of $W(p)$ are those of $W$ from index $p$ on, with the action of \cref{lem:yoneda}. This proves the translation rule in \cref{tab:conventions}. For $W\in\cC^\pm$ the right side has a finite free resolution of length at most three, by~\eqref{eq:Eres} and \cref{thm:C}.

A finite diagram of morphisms and exact sequences of germs can be realized by actual modules, by truncating all terms at a common high weight, and two representatives of the same germ have isomorphic high truncations. Put $P'=P_{\ge p}$ and $F=P/P'$. Since $F$ is finite-dimensional, \cref{lem:Efinite} shows that $P$ is perfect if and only if $P'$ is; in particular all representatives of objects of $\bP(\cC^\pm)$ are perfect. The long exact sequence for $F$ gives, in all weights,
\begin{equation}\label{eq:Dtrunc}
D^jP\xrightarrow{\ \cong\ }D^jP'\quad(0\le j\le2),\qquad0\to D^3P\to D^3P'\to D^4F\to D^4P\to D^4P'\to0 .
\end{equation}
In degrees three and four we get isomorphisms after applying $\pi$. So $D^j(\pi P)=\pi D^jP$ is well defined on perfect module germs and their maps; a map on a truncation acts contravariantly through restriction and these identifications.

\section{The first two duals and a Clifford obstruction}\label{sec:clifford}

Write $r=\lambda^{-1}$. For a bounded-below, locally finite graded space $P$ with $\dim_kP_n=O(\lambda^n)$,
\begin{equation}\label{eq:growth}
\lim_{t\uparrow r}\frac{H_P(t)}{H_E(t)}=0,
\end{equation}
because $q(t)=(1-\lambda t)(1-\lambda^{-1}t)$, so $H_E$ has a double pole at $r$, while $H_P(t)=O((1-\lambda t)^{-1})$. We use this to exclude nonzero submodules of this growth in a free module and in the cokernel of the first dual differential.

\begin{proposition}\label{prop:D0D1}
If $P$ is a bounded-below locally finite graded $E$-module with $\dim_kP_n=O(\lambda^n)$, then $D^0P=0$. Moreover, one can choose a single sign $\sigma\in\{+,-\}$ such that for each object of $\cA^\sigma$ and each sufficiently late normalized image $U$ of its linear complex,
\[
\dim_k(D^1P_U)_n=O(\lambda^n)\ \Longrightarrow\ D^1P_U=0 .
\]
The starting index for $U$ may depend on the object.
\end{proposition}

\subsection{Ordered monomials and two filtrations}
Inside $E$ take the graded Lie algebra $\lie$ generated by $E_1$ under the graded commutator $[b,c]=bc-(-1)^{|b||c|}cb$ and the squaring operation on odd homogeneous elements, kept as a separate operation also when $2=0$; here $|b|$ is the weight. Then $E$ is the enveloping algebra of $\lie$ with these operations, and by the graded Poincar\'e--Birkhoff--Witt theorem the ordered monomials in an ordered homogeneous basis of $\lie$, with exponents at most one on odd letters, form a basis of $E$ (\cref{lem:PBW}).

\emph{First filtration.} Give each Lie basis letter degree one. The associated graded algebra is polynomial in the even letters and exterior in the odd ones, with graded commutation signs. Let $w$ be a nonzero homogeneous element of a finite graded free $E$-module. Only finitely many letters occur in the leading symbol of $w$. Multiplying that symbol by the ordered monomials in the complementary letters gives independent elements, by separating variables in the polynomial and exterior bases, and their lifts are independent multiples of $w$. The Hilbert series of their span is $t^{|w|}H_E(t)$ divided by finitely many factors $(1-t^d)^{-1}$ or $1+t^d$, one for each omitted letter of weight $d$. Its ratio to $H_E(t)$ has a strictly positive limit at $r$. So the image of a nonzero homogeneous map $P\to E$ cannot satisfy~\eqref{eq:growth}, even after a fixed weight shift. This proves $D^0P=0$.

\emph{Second filtration.} Give odd Lie letters degree one and even Lie letters degree two; this defines a filtration independently of weight. In the associated graded algebra $\bar E$ the even letters are central, since bracketing with one of them lowers the filtration degree, while brackets and squares of odd letters keep their values, which are combinations of even letters. The ordered basis is still a basis of $\bar E$. Let $\mathcal S\subseteq\bar E$ be the subalgebra generated by the symbols of $E_1$ and of $\lie_2$. It is free on ordered square-free monomials in the $g_l$ over the central polynomial ring $\Pi=\Sym_k(\lie_2)$, and over $\Pi$ it is the Clifford algebra of the quadratic form $v\mapsto v^2\in\lie_2$ on $E_1$; the squares and brackets of the $g_l$ give its defining relations, by the ordered basis. Comparing degree-two parts,
\[
\dim_k\lie_2=\dim_kE_2-\binom{2a}{2}=a^2+a-2>0 .
\]
Let $\kappa$ be an algebraic closure of the fraction field of $\Pi$, put $\Cl=\kappa\otimes_\Pi\mathcal S$, and write $\bar g_l$ for the images of the generators. There is an algebra map $E\to\Cl$ with $g_l\mapsto\bar g_l$, since the symmetric relations of $E$ still hold. As brackets and squares span $\lie_2$, some homogeneous element of $E_2$ maps to a nonzero scalar of $\kappa$.

\subsection{The Clifford test}
For a module $U$ generated in internal degree zero define
\begin{equation}\label{eq:theta}
\theta_U\colon U_0\otimes_k\Cl\to U_1\otimes_k\Cl,\qquad u\otimes v\mapsto\sum_lx_lu\otimes\bar g_lv .
\end{equation}
The construction of $\Cl$ makes sense for any commutative standard graded Koszul algebra, with $\dim_kG_1$ generators. With $V=G_1$ and $I$ as above, the squares and the symmetric products $g_ig_j+g_jg_i$ span $\lie_2$ inside $E_2=I^*$, and their common annihilator in $I$ is spanned by the $x_i\otimes x_j-x_j\otimes x_i$. Hence $\lie_2^*\cong\ker(\Sym^2_kV\to G_2)$. For $v\in V^*$, evaluating a defining quadric at $v$ is pairing with $v^2\in\lie_2$. So $\Pi$ is the coordinate ring of the space of defining quadrics, and the specialization defining $\Cl$ is the generic quadric, in every characteristic. For complete intersections, support varieties give geometric criteria for the vanishing of higher Tor~\cite{AB}; here we need only a necessary condition at the generic point of $\Spec\Pi$.

\begin{lemma}[Clifford obstruction]\label{lem:clifford}
Let $G$ be a commutative standard graded Koszul $k$-algebra with $\ker(\Sym^2_kG_1\to G_2)\neq0$, and let $U,V'$ be finite graded $G$-modules generated in internal degree zero with linear resolutions. If $\Tor^G_{>0}(U,V')=0$, then at least one of $\theta_U$, $\theta_{V'}$ is injective.
\end{lemma}

The proof is in \cref{app:clifford}; here is the idea. The vanishing of $\Tor^G_{>0}(U,V')$ makes the tensor product of the two linear resolutions a linear resolution, and this confines the balanced tensor product $P_U\otimes_EP_{V'}$ to weight zero. Both tests can be made on any simple $\Cl$-module $\Sigma$ in place of $\Cl$. Extend scalars from $k$ to $\kappa$. If neither test is injective, kernel vectors give surjections $\kappa\otimes_kP_{V'}\to\Sigma$ and $\kappa\otimes_kP_U\to\Sigma^*$ of ungraded left and right $\kappa\otimes_kE$-modules, respectively; on $\Sigma$ and $\Sigma^*$ the action of $E$ factors through $E\to\Cl$. Evaluation $\Sigma^*\otimes_\kappa\Sigma\to\kappa$ then gives a functional on $\kappa\otimes_k(P_U\otimes_EP_{V'})$ that is nonzero in positive weight, since some element of $E_2$ acts on $\Sigma$ by a nonzero scalar.

The conclusion can hold on one side only. For $G=k[x,y]/(x^2)$, $U=G/(y)$ and $V'=G/(x)$, the resolution of $U$ by multiplication by $y$ stays exact in positive degrees after tensoring with $V'=k[y]$, while the resolution of $V'$ has differential $x$ at every positive step. Here $\bar g_x^2$ is a nonzero scalar and $\bar g_y^2=0$, so $\theta_U$ is injective and $\theta_{V'}$ is not.

\subsection{Choosing one sign for the whole category}\label{sec:onesign}
Return to $G=\gr R$. A germ \emph{fails eventual injectivity} if its cuts fail injectivity of~\eqref{eq:theta} at arbitrarily large indices. If no object of $\cA^+$ fails, take $\sigma=+$. Otherwise fix one object of $\cA^+$ that fails, and let $Z$ be any object of $\cA^-$. By \cref{thm:perp} there are $p_0,t_0$ such that every pair of cuts $p\ge p_0$, $t\ge t_0$ has vanishing positive Tor. Choose a failing cut $p\ge p_0$ of the fixed object. \Cref{lem:clifford} gives injectivity at every cut $t\ge t_0$ of $Z$, so $\sigma=-$ works for all objects of $\cA^-$. The starting index depends on the object.

\subsection{The first dual}
\begin{proof}[Completion of the proof of \cref{prop:D0D1}]
On the chosen side take a normalized image $U$ late enough that~\eqref{eq:theta} is injective. Before converting to left modules, the first differential in the dual of~\eqref{eq:Eres} is
\[
\delta\colon U_0\otimes_kE\to U_1\otimes_kE(1),\qquad\delta=\sum_lx_l\otimes g_l,
\]
with left multiplication on $E$. Its symbol in the second filtration is injective over $\mathcal S$, since $\mathcal S$ is free over $\Pi$ and the map is injective over $\kappa$. It stays injective over $\bar E$, which is free as a left $\mathcal S$-module on the ordered monomials in the remaining letters. So $\delta$ raises the filtration degree by exactly one on every nonzero element, and the associated graded of its cokernel is the cokernel of its symbol, with the corresponding shift.

For a nonzero homogeneous element of $\coker\delta$, choose a representative of its leading symbol. Collect the finitely many letters occurring in it and the letters generating $\mathcal S$ into a finite subset of the basis, and add even letters spanning all brackets and squares of the odd letters chosen. Since even letters are central in $\bar E$, these generate a subalgebra $\mathcal S'$ with the ordered basis in these letters, and $\bar E$ is free as a left $\mathcal S'$-module on the complementary ordered monomials. The symbol map has entries in $\mathcal S'$, so its cokernel splits as a graded vector space into copies of the cokernel over $\mathcal S'$ indexed by those monomials. Right multiplication of the chosen symbol by these monomials gives independent classes. Lifting back to $E$, every nonzero graded submodule of $\coker\delta$ has a Hilbert series with strictly positive lower ratio to $H_E$ at $r$, as for the first filtration. The right module underlying $D^1P_U$ is a submodule of this cokernel, and~\eqref{eq:growth} gives the assertion.
\end{proof}
\section{The local Yoneda module}\label{sec:local}

If the sign in \cref{prop:D0D1} is $-$, interchange $M$ and $DM$, and with them $X$ and $Y$ and the two signs of the categories; Hypothesis~(H) is symmetric under this interchange (\cref{sec:tools}). From now on $+$ is a sign for which the assertion about $D^1$ in \cref{prop:D0D1} applies. We make no such assumption on the $-$ side.

We compare the two sides through a filtration of $\Ext^*_R(DX_p,k)$. The Yoneda action must be tracked, since the germs being compared must be identified as modules.

\subsection{The residue algebra and its action}
Let $F$ be a minimal resolution of $k$ over $R$. By~(A1) its linear part resolves $k$ over $G$; choose bases identifying it with the Koszul resolution $\mathbf K$ of \cref{lem:yoneda}. There is an isomorphism of graded algebras
\begin{equation}\label{eq:ExtRkk}
\Ext^*_R(k,k)\cong E .
\end{equation}
For the relation between the subalgebra generated in degree one and the quadratic dual see~\cite{Lo,HI}; here all products can be identified directly, also in mixed characteristic. Both cochain spaces with values in $k$ have zero differential and the same basis in every step. A class of degree $d$ over $R$ lifts to comparison matrices $F_{n+d}\to F_n$. Reading the chain identities modulo $\mm^2$, and using that the differentials have entries in $\mm$, the reduced comparisons intertwine the linear differentials and lift the same class on $\mathbf K$. Products agree by composition.

For a minimal resolution of any finite $R$-module $N$, the action of $g_l$ on $\Ext^*_R(N,k)$ is the transpose of the coefficient of $x_l$ in the linear part of the differential. Indeed, push out $0\to\mm\to R\to k\to0$ along $\mm\to\mm/\mm^2\xrightarrow{g_l}k$. This gives an extension $0\to k\to J_l\to k\to0$ in which multiplication by $x\in\mm$ from the quotient to the submodule is $g_l(x\bmod\mm^2)$. Lift the values of a residue cochain to $J_l$ and precompose with the next differential. By minimality the result takes values in the submodule $k$, and it is exactly the indicated connecting cochain. No field of representatives in $R$ is needed.

\subsection{The induced filtration and the change of side}
For $p\gg0$ put $U=\gr X_p$ and $P=P_U$. By~(A3), $\gr DX_p\cong U^\flat$. Apply \cref{lem:rfss}(b) to $C=F$ and $Y=DX_p$, writing $n$ for the homological degree and $b$ for the layer. Since $\lin F=\mathbf K$ resolves $k$,
\begin{equation}\label{eq:E2local}
E^2_{n,b}=\Tor^G_n(k,U^\flat)_{n+b},
\end{equation}
and the later differentials go from $(n,b)$ to $(n-1,b+s)$, $s\ge2$. Here the superscript is the page; it should not be confused with the algebra $E$. For $t_n=\Tor^R_n(k,DX_p)$ put $F^bt_n=\im\bigl(H_n(F\otimes_R\mm^bDX_p)\to t_n\bigr)$. The finite filtration gives $E^\infty_{n,b}=F^bt_n/F^{b+1}t_n$.

\begin{lemma}\label{lem:rows}
Let $U$ be generated in degree zero, with a linear resolution and $U_j=0$ outside $0\le j\le3$. Then
\begin{equation}\label{eq:TorD}
\Tor^G_n(k,U^\flat)_{n+3-j}^{\ *}\cong(D^jP_U)_{n-j}\qquad(0\le j\le3),
\end{equation}
and, graded by $n$, the corresponding isomorphism of left $E$-modules is
\begin{equation}\label{eq:ExtD}
\bigoplus_{n\ge0}\Ext^n_G(U^\flat,k)_{j-n-3}\cong(D^jP_U)(-j).
\end{equation}
For $U=\gr X_p$, identify $Dt_n$ with $\Ext^n_R(DX_p,k)$. Then the increasing filtration
\begin{equation}\label{eq:Jfilt}
J_b=\bigoplus_{n\ge0}\{\varphi\in Dt_n:\varphi(F^{b+1}t_n)=0\}\qquad(-1\le b\le3)
\end{equation}
is by left $E$-submodules, and for $0\le b\le3$ the quotient $J_b/J_{b-1}$ is the dual of the limiting row $b$, with the action induced from $(D^{3-b}P)(b-3)$ on the dual of row $b$ in~\eqref{eq:E2local}.
\end{lemma}

\begin{proof}
\emph{The graded complexes.} Fix an integer $v$. In step $n$, the part of internal degree $v+3$ of $\mathbf K\otimes_GU^\flat$ is $E_n^*\otimes_k(U^\flat)_{v+3-n}=E_n^*\otimes_k(U_{n-v})^*$, whose field dual is $U_j\otimes_kE_n$ with $j=n-v$. Since the differential of $\mathbf K$ multiplies the first letter, the transposed differential is
\[
U_j\otimes_kE_n\to U_{j+1}\otimes_kE_{n+1},\qquad u\otimes a\mapsto\sum_lx_lu\otimes g_la .
\]
This is the differential of the right-module dual of~\eqref{eq:Eres} in weight $v$ and cohomological degree $j$: the $j$th dual term is $U_j\otimes_kE(j)$, whose weight-$v$ part uses $E_{v+j}=E_n$. Taking cohomology gives~\eqref{eq:TorD}.

\emph{The graded actions.} Before changing sides, the same complex is $\Hom_G(\mathbf K,U)$ in internal degree $-v$, with cohomology $\Ext^n_G(k,U)_{j-n}$ in step $n$. For $e\in E_d$, precomposition with the comparison contracting the last $d$ letters sends $u\otimes a$ to $u\otimes ae$. It fixes $j$, raises $n$ and $v$ by $d$, and commutes with left multiplication by the $g_l$ in the differential; this is the right action on the dual of~\eqref{eq:Eres}. Reversing graded extensions by $(-)^\vee$ gives
\[
\Ext^n_G(k,U)_{j-n}\cong\Ext^n_G(U^\vee,k)_{j-n}\cong\Ext^n_G(U^\flat,k)_{j-n-3},
\]
since an extension with target $U(j-n)$ dualizes to one with source $U^\vee(n-j)$, and $U^\flat=U^\vee(-3)$. Reversal interchanges pre- and postcomposition. On a residue extension representing $g_l$, the map from the quotient to the submodule given by each $x_i$ is transposed, so its scalar coefficient is unchanged. With the unsigned convention, reversal of a product reverses the order and fixes the individual letters, so it is $\iota$, and the resulting left action is the one in the definition of $D^j$. In the sum~\eqref{eq:ExtD} the Ext index $n$ is the weight; on the right this selects weight $n-j$ of $D^jP_U$, and no component is missing because the $j$th term of the dual resolution has no weights below $-j$. For example, $j=2$ corresponds to layer $b=1$: the Tor group has internal degree $n+1$, the Ext group with source $U^\flat$ has internal degree $-n-1$, and the component of $D^2P_U$ has weight $n-2$.

\emph{The local action and filtration.} Lift $e\in E_d$ to comparisons $F_{n+d}\to F_n$ by~\eqref{eq:ExtRkk}. Tensoring with $DX_p$ preserves its radical layers, so the induced maps $t_{n+d}\to t_n$ take $F^bt_{n+d}$ into $F^bt_n$. On the associated graded complex the comparisons are their constant reductions, which contract the last $d$ letters in $\mathbf K$: they lift the corresponding residue cochain, two homogeneous comparisons lifting it are homotopic, and the difference of their constant matrices vanishes by minimality. Homotopies on $F$ respect the filtration after tensoring. So the action on~\eqref{eq:E2local} induces the action on the limiting page; equivalently, one can apply the unsigned comparisons to representatives of cycles and boundaries on each page.

By adjunction and exactness of $D$, $Dt_n\cong\Ext^n_R(k,X_p)\cong\Ext^n_R(DX_p,Dk)$. The first identification takes the transpose of $t_{n+d}\to t_n$ to precomposition with $e$, the right Yoneda action; the second reverses extensions by $D$. We check its effect on residue extensions without a coefficient field. Choose a socle generator $s$ identifying $Dk$ with $k$. In an extension $0\to k\to J\to k\to0$, let $u$ be the image of $1$ in the submodule, lift $1$ from the quotient to $v$, and write $xv=c_xu$ for $x\in\mm$, $c_x\in k$. Extend $u\mapsto s$ to $\varphi\in DJ$ by injectivity of $R$. In the reversed extension $\varphi$ lifts the quotient generator, and the submodule generator $\psi$ satisfies $\psi(v)=s$. Since $x\varphi$ kills $u$ and $(x\varphi)(v)=c_xs$, we get $x\varphi=c_x\psi$. So reversal fixes $E_1$ and acts on $E$ by $\iota$.

A functional killing $F^{b+1}t_n$ still kills $F^{b+1}t_{n+d}$ after precomposition with $t_{n+d}\to t_n$, so the annihilators in~\eqref{eq:Jfilt} are submodules, also for the left action. Finally $J_{-1}=0$, $J_3=\bigoplus_nDt_n$, and restriction of functionals identifies the successive quotients with $\bigoplus_nDE^\infty_{n,b}$. On spaces killed by $\mm$, $D$ is field duality via $s$, so the computation on $\mathbf K$ gives exactly the claimed action on each quotient.
\end{proof}

\begin{lemma}\label{lem:euler}
If $U$ is a late normalized image with $H_U(z)=Q(z)(u+vz)$, then
\begin{equation}\label{eq:euler}
\sum_{j=0}^3(-1)^jH_{D^jP_U}(t)=\frac{u-vt^{-1}}{t^2q(t)} ,
\end{equation}
and the coefficients on the right are $O(\lambda^n)$ in weight $n$.
\end{lemma}

\begin{proof}
Apply the Euler identity to the dual of~\eqref{eq:Eres} in each weight. The resulting series is $H_U(-t^{-1})H_E(t)$. Use $q(t^{-1})=t^{-2}q(t)$ and the two distinct roots of $q$.
\end{proof}

\subsection{Two surviving rows and perfection}

\begin{proposition}\label{prop:tworows}
For $p$ sufficiently large, $P=P_{\gr X_p}$ has $D^0P=D^1P=0$. With $\Xi=D^2P$ and $\Psi=D^3P$ there is an exact sequence of graded left $E$-modules
\begin{equation}\label{eq:localseq}
0\to\Psi(-3)\to\Ext^*_R(DX_p,k)\to\Xi(-2)\to0 .
\end{equation}
Both $\Psi$ and $\Xi$ are perfect, their weight spaces have dimension $O(\lambda^n)$, and $\pi\Psi,\pi\Xi\in\bP(\cD^-)$.
\end{proposition}

The length bound of \cref{lem:Efinite} leaves open the number of generators in each step. We use the exact sequence and a triangle together to prove finiteness.

\begin{lemma}\label{lem:perfect}
Let $\Psi,\Xi$ be bounded-below graded $E$-modules with finite-dimensional weight spaces, and suppose there are an exact sequence and a triangle
\[
0\to\Psi(d)\to N\to\Xi(e)\to0,\qquad\Xi[-2]\to Z\to\Psi[-3]\to\Xi[-1],
\]
with $d,e$ integers and $N,Z$ perfect. Then $\Psi$ and $\Xi$ are perfect.
\end{lemma}

\begin{proof}
Write $\psi_i=\Tor^E_i(k,\Psi)$ and $\xi_i=\Tor^E_i(k,\Xi)$, over all weights; they vanish outside $0\le i\le4$. In the triangle obtained by applying $k\Lt_E-$, the connecting map in cohomological degree $3-i$ is $\psi_i\to\xi_{i-2}$, with finite-dimensional kernel and cokernel since the adjacent terms come from $Z$. The Tor sequence of the exact sequence gives a map $\xi_{i+1}(e)\to\psi_i(d)$ with finite-dimensional kernel and cokernel for the same reason. So for all $i$
\[
\dim_k\xi_{i-2}<\infty\iff\dim_k\psi_i<\infty\iff\dim_k\xi_{i+1}<\infty .
\]
Starting at any index of $\xi$ and increasing by three eventually reaches a zero space. So all $\xi_i$, and then all $\psi_i$, are finite-dimensional. They are the generator spaces of the minimal resolutions of \cref{lem:Efinite}, which proves perfection.
\end{proof}

\begin{proof}[Proof of \cref{prop:tworows}]
\emph{Rows.} By \cref{prop:D0D1}, $D^0P=0$, since the recurrence bounds the growth of $P$ by $O(\lambda^n)$; this kills row $b=3$ in~\eqref{eq:E2local}. No higher differential can enter row one, and the only possible one leaving it would land in row three. So row one survives, and its dual is $\Xi(-2)$ by \cref{lem:rows}. In particular $\dim_k\Xi_{n-2}\le\dim_kt_n=c_{n-p}$, since $DX_p=Y_{-p}$, and at the fixed cut $p$ these ranks are $O(\lambda^n)$. With $u=b_p$ and $v=b_{p-1}$,~\eqref{eq:euler} gives
\[
H_{D^1P}+H_\Psi=H_\Xi-\frac{u-vt^{-1}}{t^2q(t)} .
\]
Both terms on the left have nonnegative coefficients, so both have growth $O(\lambda^n)$. By the choice of sign in \cref{sec:onesign}, \cref{prop:D0D1} gives $D^1P=0$ in all weights, which kills row two. No higher differential connects the two remaining rows, so $E^2=E^\infty$, and~\eqref{eq:Jfilt} gives
\[
J_0\cong\Psi(-3),\qquad J_1/J_0\cong\Xi(-2),\qquad J_1=\Ext^*_R(DX_p,k),
\]
as left modules in all weights. This is~\eqref{eq:localseq}.

\emph{Perfection.} By~\eqref{eq:ExtRkk} and the cover sequences for $Y$,
\begin{equation}\label{eq:germsLocal}
\pi P=(\bP L^+)(p),\qquad\pi\Ext^*_R(DX_p,k)=(\bP L^-)(-p),
\end{equation}
because step $n$ of the resolution of $Y_{-p}$ uses index $n-p$ of the resolution of $DM$, and in high steps the action is given by transposing the linear differentials of that end. By \cref{sec:germmodules} the middle module of~\eqref{eq:localseq} is perfect. The only possible cohomology of $P^\dagger$ is $\Xi$ in degree two and $\Psi$ in degree three, so the canonical truncation triangle is
\begin{equation}\label{eq:dualtriangle}
\Xi[-2]\to P^\dagger\to\Psi[-3]\to\Xi[-1].
\end{equation}
Since $P$ is perfect, so is $P^\dagger$, and \cref{lem:perfect} applied to~\eqref{eq:localseq} and~\eqref{eq:dualtriangle} shows that $\Psi$ and $\Xi$ are perfect.

\emph{Recurrence.} For a perfect module $N$ with $\dim_kN_n=O(\lambda^n)$, a finite resolution gives $H_N(t)=f(t)/q(t)^2$ with $f\in\Z[t,t^{-1}]$, and $f(\lambda^{-1})=0$ by~\eqref{eq:growth}. Since $(a-1)^2<a^2-4<a^2$, the polynomial $q$ is irreducible over $\Q$, so
\begin{equation}\label{eq:recurrent}
q(t)H_N(t)\in\Q[t,t^{-1}],
\end{equation}
and the coefficients in high weights satisfy the recurrence. In~\eqref{eq:localseq} the middle germ lies in $\bP(\cA^-)$. The outer germs are recurrent, so by \cref{lem:recurrentsub} they lie in $\bP(\cD^-)$, and so do their translates $\pi\Psi$ and $\pi\Xi$; transposition exchanges subobjects and quotients.
\end{proof}

\section{Concentration and finite length}\label{sec:concentration}

We show that $D^3$ disappears in high weights. This turns the two-piece comparison~\eqref{eq:localseq} into a duality on germs that extends to kernels and cokernels.

\subsection{Eliminating the third dual}

\begin{lemma}\label{lem:noD3}
Let $P$ be a module with $\pi P\in\bP(\cD^+)$, with a finite graded free resolution of length at most three, and with $D^0P=D^1P=0$. Suppose $\Xi=D^2P$ and $\Psi=D^3P$ are perfect with weight spaces of dimension $O(\lambda^n)$. If $\pi\Psi\in\bP(\cD^-)$, then $\Psi$ is finite-dimensional.
\end{lemma}

\begin{proof}
The strategy is to show that every germ map $\pi\Psi\to(\pi D^3\Psi)(d)$ vanishes, for every $d\in\Z$, while self-Tor and graded stable duality produce a nonzero map of this kind if $\pi\Psi\neq0$.

\emph{Step 1: all such maps vanish.} First $D^0\Xi=0$, by the growth bound and \cref{prop:D0D1}. The hypotheses on $P$ give the truncation triangle~\eqref{eq:dualtriangle}. Dualizing it and using perfect biduality gives $\Psi^\dagger[3]\to P\to\Xi^\dagger[2]\to\Psi^\dagger[4]$. Reading its cohomology sequence through degree zero gives, in all weights,
\begin{equation}\label{eq:D3seq}
D^0\Psi=D^1\Psi=D^2\Psi=0,\qquad0\to D^1\Xi\to D^3\Psi\to P\to D^2\Xi,
\end{equation}
since the terms preceding $D^0\Psi,D^1\Psi,D^2\Psi$ are $D^{-2}\Xi,D^{-1}\Xi,D^0\Xi=0$, and the terms following them are negative cohomology groups of $P$. For a map $\pi\Psi\to(\pi D^3\Psi)(d)$, the composite to $(\pi P)(d)$ is zero by \cref{thm:separation}. After truncating the source far enough, a representative therefore factors through $(D^1\Xi)(d)$, by~\eqref{eq:D3seq}. Let $\mathcal F^0\to\mathcal F^1$ be the first differential of the dual of a finite free resolution of $\Xi$, after changing sides. It is injective since $D^0\Xi=0$, and $D^1\Xi$ embeds in its cokernel $N$. By~\eqref{eq:D3seq} and~\eqref{eq:Dtrunc}, $D^0(\Psi_{\ge m})=D^1(\Psi_{\ge m})=0$ in all weights. Applying $\Hom_E(\Psi_{\ge m},-)$, with maps of every weight, to $0\to\mathcal F^0\to\mathcal F^1\to N\to0$ gives
\[
0=\Hom_E(\Psi_{\ge m},\mathcal F^1)\to\Hom_E(\Psi_{\ge m},N)\to\Ext^1_E(\Psi_{\ge m},\mathcal F^0)=0 .
\]
This proves the vanishing for all shifts $d$.

\emph{Step 2: a nonzero map if $\pi\Psi\neq0$.} Suppose $\pi\Psi\neq0$. By~\eqref{eq:truncP} choose $m$ so large that $P_{V'}=\Psi_{\ge m}(m)$ for a nonzero normalized image $V'$ on the $-$ side, and that \cref{thm:selftor} applies at $V'$. The modules $D^jP_{V'}$, $j=0,1,2$, vanish in all weights by~\eqref{eq:D3seq} and~\eqref{eq:Dtrunc}. So in~\eqref{eq:TorD} only $j=3$ contributes, $\Tor^G_n(k,(V')^\flat)$ is concentrated in internal degree $n$ for every $n$, and $(V')^\flat$ has a linear resolution. By~\eqref{eq:ExtD} there is an isomorphism of modules
\[
P_{(V')^\flat}\cong(D^3P_{V'})(-3)\cong\bigl(D^3(\Psi_{\ge m})\bigr)(-m-3),
\]
where the shift changes sign under derived duality. Replacing $\Psi_{\ge m}$ by $\Psi$ in the last term, by~\eqref{eq:Dtrunc} in degree three,
\begin{equation}\label{eq:PVflat}
\pi P_{(V')^\flat}\cong(\pi D^3\Psi)(-m-3).
\end{equation}
Choose $n>0$ with $\Tor^G_n(V',V')_n\neq0$ by \cref{thm:selftor}. Graded field duality gives $\Ext^n_G(V',(V')^\flat)_{3-n}\neq0$, and~\eqref{eq:stableduality} with $c=3-n$ gives
\[
\hExt^{-n-1}_G((V')^\flat,V')_{n+1}\cong\Hom_\cH\bigl((V')^\flat,V''\bigr)\neq0,\qquad V''=(\Omega^{n+1}V')(n+1).
\]
Lift a representative of a nonzero stable class to a comparison of linear resolutions. Its matrices are constant, since both modules are generated in internal degree zero, and its germ is nonzero, because simultaneous syzygies preserve the nonzero stable class. Transposition gives a nonzero arrow $\pi P_{V''}\to\pi P_{(V')^\flat}$. The resolution of $V''$ starts $n+1$ steps later in that of $V'$, so $\pi P_{V''}\cong(\pi P_{V'})(n+1)\cong(\pi\Psi)(m+n+1)$. By~\eqref{eq:PVflat} the arrow is $(\pi\Psi)(m+n+1)\to(\pi D^3\Psi)(-m-3)$, and shifting by $-m-n-1$ gives a nonzero map
\[
\pi\Psi\to(\pi D^3\Psi)(-2m-n-4),
\]
contradicting Step~1. So $\pi\Psi=0$, and $\Psi$ is finite-dimensional.
\end{proof}

\subsection{Perfect complexes modulo finite-dimensional cohomology}
Let $\cP$ be the category of perfect complexes in the derived category of all graded left $E$-modules, with morphisms of weight zero, and let $\Pfd$ be its thick subcategory of complexes with finite-dimensional total cohomology. Every bounded complex with finite-dimensional cohomology is perfect, by \cref{lem:Efinite} and successive truncation triangles, and the same lemma applied to the cohomology modules shows that $(-)^\dagger$ preserves $\Pfd$. So it induces a contravariant equivalence with natural biduality on the Verdier quotient
\[
\cV=\cP/\Pfd .
\]
Each functor $Z\mapsto\pi H^j(Z)$ turns a morphism with cone in $\Pfd$ into an isomorphism, by the cohomology sequence and exactness of $\pi$, so it factors through $\cV$. Conversely, a morphism of perfect module germs represented by $f\colon P_{\ge m}\to P'_{\ge m}$ gives the diagram $P\leftarrow P_{\ge m}\xrightarrow{f}P'_{\ge m}\to P'$, in which both inclusions are invertible in $\cV$; further truncation gives the same arrow, the construction respects composition, and $\pi H^0$ recovers the original arrow. So natural isomorphisms in $\cV$ give natural isomorphisms of germs. Exactness in any specified weight will be deduced separately from sequences of actual modules.

\begin{definition}\label{def:concentrated}
A germ $\pi P\in\bP(\cA^\pm)$ is \emph{concentrated} if $\pi D^jP=0$ for $j\neq2$ and $\pi D^2P\in\bP(\cA^\mp)$.
\end{definition}

This is independent of the representative by~\eqref{eq:Dtrunc}. For concentrated $\pi P$ the module $D^2P$ is perfect by \cref{sec:germmodules}. The canonical truncation maps $P^\dagger\leftarrow\tau_{\le2}P^\dagger\to(D^2P)[-2]$ have cones with finite-dimensional cohomology, all three terms are perfect, and these arrows give a natural identification in $\cV$, compatible with inclusions of truncations and hence with the diagrams representing germ maps. Dualizing it gives
\begin{equation}\label{eq:biduality}
(D^2P)^\dagger[2]\cong P\qquad\text{in }\cV .
\end{equation}
Applying $\pi H^j$ for all $j$ shows that $\pi D^2P$ is concentrated and $\pi D^2D^2P\cong\pi P$, naturally on germ maps.

\subsection{Kernels and cokernels under duality}

\begin{theorem}\label{thm:duality}
On germs, $D^2$ gives mutually inverse contravariant exact equivalences between $\bP(\cA^+)$ and $\bP(\cA^-)$. Both categories have finite length.
\end{theorem}

We first prove closure under kernels and cokernels on the $+$ side, which uses the choice of sign in \cref{sec:onesign}; the $-$ side then follows by biduality.

\begin{lemma}\label{lem:kercoker}
Let $f$ be a morphism of concentrated germs in $\bP(\cA^+)$. Its kernel and cokernel are concentrated, and in the category of module germs
\[
D^2(\coker f)\cong\ker(D^2f),\qquad D^2(\ker f)\cong\coker(D^2f).
\]
\end{lemma}

\begin{proof}
The kernel and cokernel lie in $\bP(\cA^+)$ by definition. Use a common high truncation and shift all four modules to start in weight zero. Call the resulting sequence of graded modules, exact in every weight,
\[
0\to K_f\to P\xrightarrow{f}P'\to Q_f\to0 .
\]
By~\eqref{eq:truncP} we may choose the truncation so that each term has a resolution~\eqref{eq:Eres} of length at most three and $K_f,Q_f$ come from cuts to which \cref{prop:D0D1} applies. Dualizing reverses the common weight shift, so it suffices to prove the assertions with this normalization.

\emph{The cone on germs.} Put $H_f=\Cone(P\to P')$, with $P$ in degree $-1$ and $P'$ in degree zero, and use the triangle $H_f^\dagger\to(P')^\dagger\xrightarrow{f^\dagger}P^\dagger\to H_f^\dagger[1]$. Write $N^j=H^j(H_f^\dagger)$. Concentration of the two given germs and the cohomology sequence give
\begin{equation}\label{eq:coneseq}
0\to\pi N^2\to\pi D^2P'\xrightarrow{\pi D^2f}\pi D^2P\to\pi N^3\to0,\qquad\pi N^j=0\quad(j\neq2,3).
\end{equation}
So $\pi N^2,\pi N^3\in\bP(\cA^-)$ and $\dim_kN^j_n=O(\lambda^n)$ for $j=2,3$. The module $N^4$ is finite-dimensional, but may be nonzero in low weights.

\emph{The second triangle, in all weights.} The cohomology of $H_f$ is $K_f$ in degree $-1$ and $Q_f$ in degree zero, so its truncation triangle starts with $K_f[1]\to H_f\to Q_f$. Dualizing gives, before passing to $\cV$,
\begin{equation}\label{eq:dualcone}
Q_f^\dagger\to H_f^\dagger\to K_f^\dagger[-1]\to Q_f^\dagger[1],
\end{equation}
whose cohomology sequence, exact in all weights, contains
\[
D^0K_f\to D^2Q_f\to N^2\to D^1K_f\to D^3Q_f\to N^3\to D^2K_f\to D^4Q_f\to N^4\to D^3K_f\to D^5Q_f .
\]
The growth of $K_f,Q_f$ gives $D^0K_f=D^0Q_f=0$ by \cref{prop:D0D1}, and the chosen resolutions give $D^4Q_f=D^5Q_f=0$. So $D^2Q_f$ embeds in $N^2$ and $D^2K_f$ is a quotient of $N^3$; each has growth $O(\lambda^n)$, and $D^3K_f\cong N^4$ is finite-dimensional. For $A=K_f$ and $A=Q_f$,~\eqref{eq:euler} expresses $H_{D^1A}+H_{D^3A}$ as $H_{D^2A}$ minus a series with coefficients $O(\lambda^n)$; nonnegativity gives this bound for both summands. On the chosen side \cref{prop:D0D1} now gives $D^1K_f=D^1Q_f=0$ in every weight. Consequently~\eqref{eq:dualcone} gives an isomorphism and an exact sequence of modules
\begin{equation}\label{eq:QK}
D^2Q_f\cong N^2,\qquad0\to D^3Q_f\to N^3\to D^2K_f\to0 .
\end{equation}

\emph{Perfection and the remaining third dual.} Since $\pi N^2\in\bP(\cA^-)$, the isomorphism makes $D^2Q_f$ perfect, and~\eqref{eq:dualtriangle} for $Q_f$ makes $D^3Q_f$ perfect. For $K_f$ the same triangle gives perfection of $D^2K_f$, since $D^3K_f$ is finite-dimensional. Perfection and the growth bounds give~\eqref{eq:recurrent} for $D^3Q_f$ and $D^2K_f$. Their germs are a recurrent subobject and a recurrent quotient of $\pi N^3\in\bP(\cA^-)$, so both lie in $\bP(\cD^-)$ by \cref{lem:recurrentsub}. Now \cref{lem:noD3} applies to $P=Q_f$: it has a resolution of length at most three, its zeroth and first duals vanish in all weights, its second and third duals are perfect with the required growth, and $\pi D^3Q_f\in\bP(\cD^-)$. So $D^3Q_f$ is finite-dimensional. Applying $\pi$ to~\eqref{eq:QK} and using~\eqref{eq:coneseq},
\[
\pi D^2Q_f\cong\pi N^2=\ker(\pi D^2f),\qquad\pi D^2K_f\cong\pi N^3=\coker(\pi D^2f),
\]
and both germs lie in $\bP(\cA^-)$. This proves concentration and the two identifications.
\end{proof}

\begin{proof}[Proof of \cref{thm:duality}]
\emph{The two ends are concentrated.} Apply \cref{lem:noD3} to $P=P_{\gr X_p}$, using \cref{prop:tworows}: the third dual is finite-dimensional. By~\eqref{eq:localseq} and~\eqref{eq:germsLocal}, $(\pi D^2P)(-2)\cong(\bP L^-)(-p)$ and $\pi P\cong(\bP L^+)(p)$. So $\bP L^+$ is concentrated. Since $D^2$ reverses weight shifts, this gives the first identification of germs below, and~\eqref{eq:biduality} gives the second together with the concentration of $\bP L^-$:
\begin{equation}\label{eq:DL}
D^2\bP L^+\cong(\bP L^-)(2),\qquad D^2\bP L^-\cong(\bP L^+)(2).
\end{equation}

\emph{Closure.} Concentration is preserved by translations, finite sums and direct summands. It is preserved by extensions, by the long exact sequence of dual cohomology on germs: the second duals form a short exact sequence with the ends reversed. \Cref{lem:kercoker} gives closure under kernels and cokernels on the $+$ side. For a morphism $g$ of concentrated germs on the $-$ side, $f=D^2g$ is a morphism of concentrated germs on the $+$ side by~\eqref{eq:biduality}. By naturality of~\eqref{eq:biduality}, $D^2f$ identifies with $g$, so \cref{lem:kercoker} identifies $\ker g$ with $D^2(\coker f)$ and $\coker g$ with $D^2(\ker f)$, which are concentrated. This uses the choice of sign only on the $+$ side. By the definition of $\cA^\pm$, all their objects are now concentrated. The extension argument gives exactness, and~\eqref{eq:biduality} gives the mutually inverse equivalences.

\emph{Finite length.} Let $W\neq0$ and let $U=W(p)$ be a late normalized image, with $u=w_p$ and $v=w_{p-1}$. In~\eqref{eq:euler}, only $H_{D^2P_U}$ can have a pole at $r=\lambda^{-1}$; the other terms are Laurent polynomials. Multiplying by $t^2q(t)$ and letting $t\uparrow r$ gives $u-\lambda v\ge0$, since the coefficients of $H_{D^2P_U}$ are nonnegative and $q(t)>0$ for $0<t<r$. Irrationality of $\lambda$ and positivity of the ranks make the inequality strict. In the rank formula of \cref{thm:C}, $w_p-\lambda w_{p-1}=(1-\lambda^2)\beta_W\lambda^{-p}$. Hence $\alpha_W>0$ and $-\beta_W>0$ for every nonzero object. The pair $(\alpha_W,-\beta_W)$ is additive in short exact sequences and lies in a fixed lattice, by extending the integral recurrence to the indices zero and one. For subobjects of a given $W$ the pair lies in the closed rectangle with opposite corners $(0,0)$ and $(\alpha_W,-\beta_W)$, which contains only finitely many lattice points, and a strict inclusion increases both coordinates, by positivity for its nonzero quotient. So both chain conditions hold.
\end{proof}

\subsection{Proof of Theorem C}
Translate \cref{thm:duality} back through the contravariant equivalence $\bP$ of \cref{sec:germmodules}. The functor $\bP^{-1}\circ D^2\circ\bP$ is an exact contravariant equivalence $\cA^+\to\cA^-$, both categories have finite length, and the finite-length argument gave $\alpha_W>0>\beta_W$ for every nonzero object. If the signs were interchanged at the start of \cref{sec:local}, interchange them back; the statement is symmetric.\qed

\begin{remark}\label{rem:ratios}
For the original two ends, strict positivity of $w_p-\lambda w_{p-1}$ gives
\[
\frac{b_p}{b_{p-1}}>\lambda,\qquad\frac{c_p}{c_{p-1}}=\frac{b_{-p-1}}{b_{-p}}>\lambda\qquad(p\gg0).
\]
So on both ends the outward ratios approach their common limit from above. In the running example (\cref{rem:exB}) the same sign $\beta<0$ occurs.
\end{remark}
\partheading{IV}{The local obstruction}

Part~IV proves Theorem~D in a quantitative form, \cref{thm:localbound}: under~(H), late syzygies give an explicit lower bound for the length of $\Ext^1_R(M,M)$. Rigidity is not assumed. The proof uses Theorems~B and~C as follows. The category $\cA^+$ contains $L^+$ and embeds fully faithfully in the graded stable category $\cH$, compatibly with $\Theta$ and with short exact sequences~(B1), (B3). It has finite length (Theorem~C). Every nonzero $W\in\cA^+$ has $\alpha_W>0$, and its late normalized images $W(p)$ have linear resolutions, are supported in internal degrees $0$ to $3$, and have Hilbert series $Q(z)(w_p+w_{p-1}z)$~(B2). We return to the original, untransposed categories of linear complexes; reversing arrows preserves finite length. Theorem~C applies to both $\cA^+$ and $\cA^-$, so the interchange of $M$ and $DM$ possibly made at the start of \cref{sec:local} plays no role here.

\section{An inequality in the graded stable category}\label{sec:inequality}

Identify $\cA^+$ with its fully faithful image in $\cH$ (\cref{prop:Hom}). Recall that $\Theta=\Omega(1)$ in $\cH$ and that a late normalized image $W(p)$ represents $\Theta^pW$. For $X,Y\in\cA^+$ put
\[
h_j(X,Y)=\dim_k\Hom_\cH(X,Y[j]),\qquad d(X,Y)=h_1(X,Y)-h_0(X,Y).
\]
The first term of $d$ uses extensions in the ambient stable category. Subobjects, quotients and simple constituents below are taken in $\cA^+$.

\begin{lemma}\label{lem:hj}
The dimensions $h_j(X,Y)$ vanish for $j<0$ and for $j>3$, and their alternating sum is zero. With $J=\Theta^4$,
\begin{equation}\label{eq:dsym}
d(X,Y)=d(Y,JX).
\end{equation}
No nonzero object of $\cA^+$ is periodic under $J$.
\end{lemma}

\begin{proof}
Translate both objects by the same large $p$. By~(B2), the representatives $X(p),Y(p)$ are generated in degree zero, have linear resolutions, and vanish outside degrees $0$ to $3$. For $j<0$ the target $\Omega^{-j}Y(p)$ starts strictly above degree zero, so there are no maps of degree zero. For $j>0$ we compute ordinary Ext in internal degree zero, and only the terms through step three of the Hom complex contribute. In degree zero, ordinary and stable Hom agree, by the full faithfulness argument in \cref{prop:Hom}.

With the Hilbert series $H_{X(p)}(z)=Q(z)(u+vz)$ and $H_{Y(p)}(z)=Q(z)(u'+v'z)$ given by~(B2), the alternating sum of the four dimensions is the constant coefficient of
\begin{equation}\label{eq:eulerHom}
\frac{H_{X(p)}(z^{-1})H_{Y(p)}(z)}{H_G(z^{-1})}=z^2(u+vz^{-1})(u'+v'z) .
\end{equation}
Indeed, the first Hilbert series divided by the denominator, expanded at $z^{-1}=0$, records the signed free ranks of the linear resolution in negative internal degrees, and multiplication by $H_{Y(p)}$ gives the Euler series of the Hom complex. The right side has lowest power one, so the coefficient in internal degree zero vanishes.

By \cref{lem:stableduality} the Serre functor $(4)[-1]$ equals $J[3]$, so $h_j(X,Y)=h_{3-j}(Y,JX)$. The vanishing Euler sum gives $d(X,Y)=h_2(X,Y)-h_3(X,Y)=d(Y,JX)$. Finally, $J$ multiplies the expanding coefficient $\alpha_W$ by $\lambda^4$. This coefficient is a positive isomorphism invariant of every nonzero object, so no such object is periodic.
\end{proof}

The finite-length argument needs only the symmetry~\eqref{eq:dsym}, so we state it abstractly.

\begin{proposition}\label{prop:abstract}
Let $\cB$ be a full abelian subcategory of finite length of a Hom-finite $k$-linear triangulated category $\cK$, such that every short exact sequence of $\cB$ gives a distinguished triangle in $\cK$. Let $J$ be an exact autoequivalence of $\cB$ with no periodic simple object. For $X,Y\in\cB$ put
\[
d(X,Y)=\dim_k\Hom_\cK(X,Y[1])-\dim_k\Hom_\cK(X,Y).
\]
If $d(X,Y)=d(Y,JX)$ for all $X,Y$, then $d(X,Y)\ge0$ for all $X,Y$.
\end{proposition}

The symmetry holds, in particular, if the Serre functor of $\cK$ takes $X\in\cB$ to $(JX)[3]$, the groups $\Hom_\cK(X,Y[j])$ vanish for $j\notin[0,3]$, and their Euler characteristic is zero: then $d(X,Y)$ is the difference of the dimensions in degrees two and three, which Serre duality identifies with those in degrees one and zero for $(Y,JX)$.

\begin{proof}
Let $\Sigma(X)$ be the finite set of isomorphism classes of simple constituents of $X$. Suppose $d(X,Y)<0$ for some pair, and choose such a pair minimizing $|F|$, where $F=\Sigma(X)\cap\Sigma(Y)$. There is a nonzero map $X\to Y$ in $\cK$, hence in $\cB$ by fullness. Its image has a simple constituent, so $F\neq\emptyset$.

\emph{Shrinking $Y$.} Take a subobject $Y'\subseteq Y$ of greatest length with $\Sigma(Y')\subseteq\Sigma(X)$. A nonzero map $X\to Y/Y'$ would have an image with constituents in $\Sigma(X)$, whose inverse image in $Y$ would contradict maximality. So $\Hom_\cK(X,Y/Y')=0$, and left exactness of $\Hom_\cB(X,-)$ and fullness identify $\Hom_\cK(X,Y')$ with $\Hom_\cK(X,Y)$. Applying $\Hom_\cK(X,-)$ to the triangle gives an injection $\Hom_\cK(X,Y'[1])\to\Hom_\cK(X,Y[1])$. Thus $d(X,Y')\le d(X,Y)$.

\emph{Shrinking $X$.} Take a quotient $X\twoheadrightarrow X'$ of greatest length with $\Sigma(X')\subseteq\Sigma(Y')$, with kernel $K$. If $f\colon K\to Y'$ were nonzero, then $X/\ker f$ would be an extension of $X'$ by $\im f$, a longer quotient with constituents still in $\Sigma(Y')$. So $\Hom_\cK(K,Y')=0$. Applying $\Hom_\cB(-,Y')$ to the short exact sequence gives equality of the dimensions in degree zero, and applying $\Hom_\cK(-,Y')$ to the triangle gives an injection in degree one for $X'$ in place of $X$. Hence $d(X',Y')\le d(X,Y')<0$.

\emph{The contradiction.} Both new sets of constituents lie in $F$. By the symmetry, $d(Y',JX')<0$, and the common constituents of this pair lie in $F\cap JF$. Since $J$ is an exact autoequivalence of $\cB$, it permutes simple classes. As $F$ is finite and nonempty, $F\subseteq JF$ would give $F=JF$ and a periodic simple class. So the new intersection is strictly smaller than $F$, contrary to the choice of the original pair.
\end{proof}

\begin{corollary}\label{cor:h1h0}
For all $X,Y\in\cA^+$,
\begin{equation}\label{eq:h1h0}
h_1(X,Y)\ge h_0(X,Y).
\end{equation}
\end{corollary}

\begin{proof}
Apply \cref{prop:abstract} with $\cK=\cH$, $\cB=\cA^+$ and $J=\Theta^4$. The embedding of \cref{prop:Hom} has the required properties on morphisms and short exact sequences, finite length is Theorem~C, and \cref{lem:hj} gives the symmetry and excludes periodic simple objects.
\end{proof}

\section{The local first self-extension}\label{sec:contradiction}

\begin{theorem}\label{thm:localbound}
Assume~\textup{(H)}. For every sufficiently large $p$, with $U=\gr X_p$,
\[
\len_R\Ext^1_R(M,M)\ \ge\ 1+d(U,U)+d(U,\Theta^3U),
\]
and both values of $d$ are nonnegative by \cref{cor:h1h0}. In particular $\Ext^1_R(M,M)\neq0$.
\end{theorem}

\Cref{thm:localbound} is Theorem~D. Rigidity enters the proof of \cref{thm:main} only through \cref{lem:divergence} and through this conclusion.

\begin{proof}
\emph{The numbers $h_j(b)$.} Fix a late syzygy $X_p$ and put $U=\gr X_p$. By the strict covers of~(A2), $U$ is the normalized image $L^+(p)$. By~(B1) and~(B3) it represents $\Theta^pL^+$ in $\cH$, so $U$ and all $\Theta^bU$, $b\in\Z$, come from $\cA^+$. Put
\begin{equation}\label{eq:hjb}
h_j(b)=h_j(U,\Theta^bU)=\dim_k\hExt^{\,j-b}_G(U,U)_b ,
\end{equation}
where the index $j$ will be the filtration layer; since $\Theta=\Omega(1)$, the internal shift $b$ comes with the cohomological shift $-b$. \Cref{cor:h1h0} and \cref{lem:stableduality} give, respectively,
\begin{equation}\label{eq:hsym}
h_1(b)\ge h_0(b),\qquad h_j(b)=h_{3-j}(4-b).
\end{equation}

\emph{The spectral sequence.} Let $F(X_p)$ be the ordinary minimal resolution of $X_p$, starting in degree zero, and apply \cref{lem:rfss}(a) with $C=F(X_p)$ and $Y=X_p$. The filtration has only the layers $j=0,1,2,3$. By~(A2) the linear part of $F(X_p)$ resolves $U$, so
\[
E_2(n,j)=\Ext^n_G(U,U)_{j-n},
\]
and $d_s$ goes from $(n,j)$ to $(n+1,j+s)$. All pages consist of $k$-spaces and $k$-linear maps, since the filtration is $R$-linear and $\mm$ kills its layers. For $n>0$ the dimension of $E_2(n,j)$ is $h_j(j-n)$ by~\eqref{eq:hjb}. At the origin $E_2(0,0)=\Hom_G(U,U)_0$: a homogeneous factorization through a graded free module lands in $G_{>0}U$, since $G_4U=0$, so in degree zero it vanishes on $U_0$, which generates $U$. Hence $\dim E_2(0,0)=h_0(0)$. Write the two $d_2$ arrows shown in \cref{fig:E2} as
\begin{equation}\label{eq:twoarrows}
\begin{aligned}
f\colon E_2(0,0)&\longrightarrow E_2(1,2)&&\text{of dimensions }h_0(0),\ h_2(1),\\
g\colon E_2(1,1)&\longrightarrow E_2(2,3)&&\text{of dimensions }h_1(0),\ h_3(1).
\end{aligned}
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.1cm,y=1.05cm,
  cell/.style={font=\small,inner sep=2pt},
  hot/.style={font=\small,inner sep=2pt,draw,rounded corners},
  arr/.style={-{Stealth[length=2.2mm]},thick}]
\foreach \n in {0,1,2} \node[font=\small] at (\n,4.1) {$n=\n$};
\foreach \j in {0,1,2,3} \node[font=\small] at (-0.62,\j) {$j=\j$};
\foreach \n in {0,1,2} \foreach \j in {0,1,2,3} \node[cell,gray] at (\n,\j) {$E_2(\n,\j)$};
\node[hot,fill=white] (a) at (0,0) {$E_2(0,0)$};
\node[hot,fill=white] (b) at (1,2) {$E_2(1,2)$};
\node[hot,fill=white] (c) at (1,1) {$E_2(1,1)$};
\node[hot,fill=white] (d) at (2,3) {$E_2(2,3)$};
\draw[arr] (a) -- node[midway,sloped,above,font=\small]{$f$} (b);
\draw[arr] (c) -- node[midway,sloped,below,font=\small]{$g$} (d);
\draw[gray!50] (0.5,-0.5)--(0.5,3.5) (1.5,-0.5)--(1.5,3.5);
\end{tikzpicture}
\caption{Part of the $E_2$ page in cohomological degrees $0$ to $2$. From $E_2$ on, $f$ is the only differential touching the cell $(1,2)$ and $g$ the only one touching $(1,1)$. The identity of $U$ lies in $\ker f$.}\label{fig:E2}
\end{figure}

\emph{The two cells of degree one.} There are only four layers. From $E_2$ on, a differential leaving $(1,2)$ or $(1,1)$ other than $g$, or entering $(1,1)$, would involve a layer outside $0,\dots,3$, and the only differential entering $(1,2)$ is $f$. Hence
\[
E_\infty(1,2)=\coker f,\qquad E_\infty(1,1)=\ker g .
\]
The augmentation $F_0(X_p)\to X_p$ represents the identity of $X_p$, a cocycle whose leading term is the nonzero identity of $U$. Its class is a nonzero element of $\ker f$, so $\rank f\le h_0(0)-1$. Trivially $\rank g\le h_3(1)$.

\emph{Counting.} By syzygy invariance, $\Ext^1_R(M,M)\cong\Ext^1_R(X_p,X_p)=H^1$ of the filtered complex, and its length is the sum of the dimensions of the cells $E_\infty(1,j)$, since $\mm$ kills them. Using only the two cells above,
\[
\len_R\Ext^1_R(M,M)\ \ge\ \dim_k\coker f+\dim_k\ker g\ \ge\ \bigl(1+h_2(1)-h_0(0)\bigr)+\bigl(h_1(0)-h_3(1)\bigr).
\]
By~\eqref{eq:hsym}, $h_2(1)=h_1(3)$ and $h_3(1)=h_0(3)$, so the right side equals
\[
1+\bigl(h_1(0)-h_0(0)\bigr)+\bigl(h_1(3)-h_0(3)\bigr)=1+d(U,U)+d(U,\Theta^3U),
\]
and both differences are nonnegative by~\eqref{eq:hsym}.
\end{proof}

The bound does not depend on the late index $p$: replacing $U$ by $\Theta U$ applies the same autoequivalence to both arguments of $d$. The $1$ comes from the identity. Read as an argument by contradiction, the proof says: if $\Ext^1_R(M,M)=0$, then $f$ is onto and $g$ is injective, which together with~\eqref{eq:hsym} gives the impossible chain
\[
h_0(0)-1\ \ge\ h_2(1)\ =\ h_1(3)\ \ge\ h_0(3)\ =\ h_3(1)\ \ge\ h_1(0)\ \ge\ h_0(0).
\]

This completes the proof of Theorem~D, and with it of \cref{thm:main}.

\emph{Limits of the method.} The index regimes of \cref{tab:regimes} also identify two obstacles to extending the proof to $\mm^6=0$. The fourth radical power need no longer be killed by $\mm$, so the first estimate of Part~I need not reduce the fourfold product to its head in the limit. In the last filtration, a layer of index four would give additional targets from layers one and two, and vanishing in cohomological degree one would no longer force the same two rank conditions.
\appendix
\section{Finiteness of rigid modules of bounded length}\label{app:finiteness}

We prove \cref{thm:finiteness}. The proof has four steps: a parameter space of module structures, semicontinuity of kernel dimensions near a rigid point, density of the isomorphism class, and descent from an algebraically closed residue field. In equal characteristic all spaces can be built from ordinary matrix coordinates. In mixed characteristic we use Witt coordinates.

\begin{proof}[Proof of \cref{thm:finiteness}]
First suppose that $k$ is algebraically closed. By the Cohen structure theorem~\cite[Tag~032A]{Stacks} there is a coefficient map $O\to R$ inducing the identity on $k$. In equal characteristic take $O=k$. In unequal characteristic, with $\operatorname{char}k=p$, take the Witt ring $O=W(k)$, which is possible since $k$ is perfect. The argument allows a kernel in $O\to R$ and allows $p\in\mm^2$. An $R$-composition series has factors of $O$-length one, so $\len_RU=\len_OU$ for every finite $R$-module $U$. In particular $R$ is finite over $O$. By the structure theorem for modules over a principal ideal domain, there are only finitely many possibilities for the underlying $O$-module of length at most $B$.

\emph{Step 1: the space of actions.} Fix one such $O$-module $V$. We describe an affine $k$-scheme $\mathcal X$ of finite type parametrizing actions of $R$ on $V$ compatible with its $O$-action. We need this description on geometric points only. For an algebraically closed extension $K/k$ put $O_K=K$ or $W(K)$ respectively, and set $V_K=O_K\otimes_OV$, $R_K=O_K\otimes_OR$. The extension $O\to O_K$ is flat, by torsion-freeness in the Witt case. We identify $\mathcal X(K)$ with the set of $O_K$-algebra homomorphisms $R_K\to\End_{O_K}(V_K)$ for every such $K$, compatibly with extension to any larger algebraically closed field. This includes the geometric points over nonclosed points of $\mathcal X$.

In equal characteristic use vector and matrix coordinates. In mixed characteristic use the truncated Witt coordinates of Greenberg's construction~\cite{Gr}. Write $V=\bigoplus_{a=1}^rO/(p^{e_a})$. Since $K$ is perfect, $O_K/(p^{e_a})$ is the ring of Witt vectors of length $e_a$ over $K$. Thus $V_K$ is parametrized by the $K$-points of $\mathbb A^{\len_OV}_K$. An $O_K$-endomorphism is determined by the images $v_a$ of the cyclic generators, subject to $p^{e_a}v_a=0$. These are polynomial equations, since the Witt addition and multiplication laws are polynomial, and evaluation on a vector is polynomial as well. To multiply $v_a$ by a scalar specified modulo $p^{e_a}$, extend its Witt coordinates by zeros to the required length; the annihilator equation makes the result independent of the lift. The same description gives polynomial evaluation for homomorphisms between any two such sums of cyclic modules.

Choose a finite presentation of $R$ as a commutative $O$-algebra. Introduce one endomorphism for each algebra generator, and impose commutation and the defining relations on the cyclic generators of $V$. These polynomial equations over $k$ define $\mathcal X$. The equations and evaluations use the same polynomials over every $K$, which gives the required compatibility. Only points and dimensions matter, so we take reduced structures on all parameter spaces.

\emph{Step 2: kernel dimensions near a rigid point.} Let $x\in\mathcal X(k)$ represent a rigid module $M$. Fix the first three terms of a free resolution of $M$, with ranks $f_0,f_1,f_2$. For $y\in\mathcal X(K)$ write $V_y$ for $V_K$ with the action given by $y$. Extending the resolution to $R_K$ gives a free resolution of $O_K\otimes_OM$ by flatness. The initial Hom differentials with coefficients in $V_y$ are
\[
V_K^{f_0}\xrightarrow{\ \delta^0_y\ }V_K^{f_1}\xrightarrow{\ \delta^1_y\ }V_K^{f_2}.
\]
Their coordinate functions are polynomial in $y$ and in the input vector, so each kernel defines a closed family over $\mathcal X$ with a zero section.

Every geometric fibre of either kernel family is irreducible, of dimension equal to the $O_K$-length of the corresponding kernel. Indeed, if that length is $h$, decompose the kernel over $O_K$ into cyclic summands. Its inclusion into the ambient module gives a polynomial map from $\mathbb A^h_K$ to the fibre that is bijective on $K$-points: polynomial evaluation applies to the inclusion as to any $O_K$-linear map, and the equations of the fibre vanish identically on $\mathbb A^h_K$ since they vanish at all its closed points. The image is dense, since it contains all closed points of the fibre, so the fibre is irreducible. Each fibre of this map over a closed point has just one closed point, hence dimension zero. The dimension theorem for a dominant map of varieties gives dimension $h$ for the target. This reasoning allows inseparable maps in Witt coordinates.

For a morphism of finite type, the dimension of the fibre at a point of the source is upper semicontinuous on the source~\cite[Tag~02FZ]{Stacks}. Pull this function back along each zero section. Its value at a base point does not change when the residue field is extended to an algebraic closure. There the origin is a closed point of an irreducible fibre, so the value equals the dimension of that fibre. Thus both kernel lengths are upper semicontinuous in $y$, and both image lengths are lower semicontinuous. Their sum is at most $f_1\len_OV$, since $\delta^1_y\delta^0_y=0$. At $x$ the sum equals this bound, by rigidity. On an open neighbourhood of $x$ neither image length can drop, so both are constant there.

\emph{Step 3: isomorphisms on a dense open subset.} Intersect an irreducible component of $\mathcal X$ containing $x$ with this neighbourhood, and call the intersection $\mathcal Z$. The family $\mathcal V$ of kernels of $\delta^0_y$ over $\mathcal Z$ has geometrically irreducible fibres of constant dimension $h$. Its geometric points over $y$ are the $R_K$-homomorphisms $O_K\otimes_OM\to V_y$.

Let $\xi$ be the generic point of $\mathcal Z$ and $\mathcal V_0$ the closure of $\mathcal V_\xi$ in $\mathcal V$; it is irreducible. If $s$ is the zero section, then $s^{-1}(\mathcal V_0)$ is closed in $\mathcal Z$ and contains $\xi$, so $s$ factors through $\mathcal V_0$ with the reduced structures. For the morphism $\mathcal V_0\to\mathcal Z$ the locus
\[
\{y\in\mathcal Z:\dim_{s(y)}(\mathcal V_0)_y\ge h\}
\]
is closed, by upper semicontinuity on the source and continuity of $s$. It contains $\xi$, since the generic fibre is unchanged, and therefore contains $x$. The closed subset $(\mathcal V_0)_x$ of the irreducible $h$-dimensional fibre $\mathcal V_x$ has dimension at least $h$, so it is all of $\mathcal V_x$. In particular it contains the identity of $M$.

The isomorphisms form an open subset of $\mathcal V$. Indeed, express the chosen $O$-generators of $M$ in terms of the generators of its free cover. For a point of $\mathcal V$, evaluating these expressions gives the images of the $O$-generators as polynomial functions. Reducing modulo the maximal ideal of $O_K$ gives the matrix of the induced map on $V_K/\mm_{O_K}V_K$, in the basis given by the cyclic summands. Its determinant is nonzero exactly when the map is surjective, by Nakayama's lemma, and then the map is bijective by equality of lengths.

The open subset of isomorphisms in $\mathcal V_0$ is therefore nonempty and dense. Its image in $\mathcal Z$ is dense and constructible by Chevalley's theorem~\cite[Tag~054K]{Stacks}, so it contains a dense open subset of $\mathcal Z$. Every closed point there represents a module isomorphic to $M$, since $k$ is algebraically closed. Thus two rigid points on the same irreducible component of $\mathcal X$ represent isomorphic modules. There are only finitely many components and finitely many choices of $V$.

\emph{Step 4: descent.} If $k$ is finite, then $R$ is a finite ring and a module of length at most $B$ has at most $|k|^B$ elements, so finiteness is immediate.

Now let $k$ be infinite. The construction of a gonflement~\cite[Ch.~IX, Appendice]{BourbakiAC} gives a faithfully flat local extension $R\to R'$ with maximal ideal $\mm R'$ and residue field $\bar k$, an algebraic closure of $k$. Explicitly, well-order a set of generators of $\bar k$ over $k$ and adjoin them successively. At each successor step, lift the monic minimal polynomial over the current residue field to a monic polynomial over the current ring and adjoin a root by passing to the monic quotient. This extension is finite free. The extended maximal ideal is nilpotent with a field as quotient, so it is the maximal ideal of the new local ring. At limit stages take the union. The resulting map is flat and local, hence faithfully flat. Tensoring a composition series of $R$ with $R'$ gives factors $\bar k$, so $R'$ is Artinian. The same argument shows that base change preserves length. Computing with finite free terms shows that it commutes with Hom and Ext, so it preserves rigidity.

Suppose $M$ and $N$ become isomorphic over $R'$. Then they have equal lengths and their heads have equal dimension. Choose $R$-generators $g_1,\dots,g_d$ of $\Hom_R(M,N)$ and bases of the heads, and write $\bar g_j$ for the induced matrices. By base change for Hom, the polynomial $\det(\sum_jt_j\bar g_j)$ is nonzero at some point of $\bar k^d$. Since $k$ is infinite, it is nonzero at some point of $k^d$. Lift these coefficients to $R$. The resulting linear combination of the $g_j$ is surjective by Nakayama's lemma and is an isomorphism by equality of lengths. Thus the map on isomorphism classes is injective, and finiteness over $R'$ gives finiteness over $R$.
\end{proof}
\section{Means and rates}\label{app:means}

We prove the two routine lemmas on means, \cref{lem:meanrules,lem:windows}. Throughout, $R$ is Artinian Gorenstein and $M$ is reduced and nonzero.

\begin{proof}[Proof of \cref{lem:meanrules}]
(1) Consider a single shift $i_j\mapsto i_j+1$. Changing the summation index in that variable,
\[
\Bigl|M^J_mf(\mathbf i+e_j)-r_jM^J_mf\Bigr|\le\sum_{\mathbf i}|f(\mathbf i)|\,\bigl|w^{(j)}_{i_j-1}-r_jw^{(j)}_{i_j}\bigr|\prod_{l\neq j}w^{(l)}_{i_l}\le C\sum_{i_j}\bigl|w^{(j)}_{i_j-1}-r_jw^{(j)}_{i_j}\bigr|\,\mu Z_j,
\]
because the generator numbers have mean one in the other variables. The right side is $C$ times the error in~\eqref{eq:rate}. By~\eqref{eq:rankbounds}, every fixed translate of $f$ satisfies a bound of the same form. Applying the single shift to the translate by $-1$ in that variable and dividing by $r_j$ gives the inverse shift. Iterating gives all translations.

(2) The sum defining $M^{J\cup J'}_m(fg)$ is the product of the two finite sums.

(3) Use the count of terms in~\eqref{eq:Hbound}. An additional fixed factor contributes only the finitely many free ranks of its resolution in degrees up to $n$.
\end{proof}

\begin{proof}[Proof of \cref{lem:windows}]
By \cref{lem:uniform}, for each $\eta>0$ there is $C_\eta$ with
\[
v_{i+j}\,r^{-j}\le C_\eta\,v_i\exp(\eta|j|/2)
\]
whenever both indices lie on the chosen half-line. For negative $j$ this uses the lower growth bound, and for bounded $|j|$ it follows by enlarging $C_\eta$. At the indices $i+j$ with $|j|\le K$, give the weights the proportions $r^{-j}\exp(-\eta|j|)$. The normalizing denominator is at least $v_i$. The interior contribution to~\eqref{eq:rate} is at most $r(e^\eta-1)$, and the two boundary terms contribute at most $(r+\len(R))C_\eta\exp(-\eta K/2)$. These bounds do not depend on the center. Choose $\eta$ with $r(e^\eta-1)<\varepsilon/2$ and then $K$ so large that the boundary term is below $\varepsilon/2$.
\end{proof}
\section{Enveloping algebras and the Clifford obstruction}\label{app:clifford}

\begin{lemma}\label{lem:PBW}
Let $\lie\subseteq E$ be the graded Lie algebra generated by $E_1$ under the graded commutator and the squaring of odd elements. Then $E$ is the enveloping algebra of $\lie$ with these operations, and for every ordered homogeneous basis of $\lie$ the ordered monomials, with exponents at most one on odd letters, form a basis of $E$. The same rewriting gives the ordered basis for the associated graded algebras of the two filtrations of \cref{sec:clifford}.
\end{lemma}

\begin{proof}
The natural map from the enveloping algebra to $E$ has an inverse on the algebra generators. Every defining relation of $E$ is a linear combination of the $g_ig_j+g_jg_i$, $i<j$, and the $g_i^2$. Such a combination is already a bracket and square identity in $\lie$, so the proposed inverse respects all relations; and the generators generate the enveloping algebra because they generate $\lie$ under these operations.

For the basis we use the graded Poincar\'e--Birkhoff--Witt theorem; for the formulation with odd squares see~\cite[Remark~10.1.3(3)--(4) and footnote~42]{Av98}. We explain why the rewriting argument works in small characteristic. An out-of-order pair $b,c$ is replaced by $(-1)^{|b||c|}cb+[b,c]$, and $bb$ for odd $b$ by the basis expansion of its square in $\lie$. These rules terminate, since they decrease the number of letters or, at fixed length, the number of inversions. Disjoint reductions commute. For three distinct letters in descending order, the difference of the two reductions reduces to the graded Jacobi identity. If an adjacent pair consists of the same odd letter $b$, the relevant identity is $[b^2,c]=[b,[b,c]]$ or its reversal, and for three copies of $b$ it is $[b^2,b]=0$. These identities follow by expansion in the associative algebra, as do $[b,b]=2b^2$ for odd $b$ and $[b,b]=0$ for even $b$. So the reductions give unique normal forms without dividing by two or three.
\end{proof}

\begin{proof}[Proof of \cref{lem:clifford}]
The construction of $\Cl$ and the description of $P_U$ and its relations in \cref{lem:yoneda} use only Koszulity and commutativity.

\emph{Step 1: simple modules.} We first show that replacing the left regular $\Cl$-module in~\eqref{eq:theta} by any simple left module gives the same injectivity criterion, for every choice of simple module. See~\cite{Kn} for background on Clifford algebras; we include the argument for possibly singular forms in arbitrary characteristic.

In characteristic different from two, the radical of the form generates a nilpotent ideal, by the ordered basis and anticommutation, and this ideal annihilates every simple module. Over $\kappa$ the remaining form splits into hyperbolic planes and at most one nondegenerate line. Exterior multiplication and contraction on the exterior algebra of a maximal isotropic half of the planes generate its full matrix algebra: products of the projections onto occupied and unoccupied basis positions give the diagonal matrix units, and the generators connect all basis vectors. Parity on this exterior algebra implements the simultaneous change of sign of the plane generators. Multiplying a generator on the extra line by the parity operator makes it commute with the matrix algebra, and its square is a nonzero scalar. This gives two possible simple modules, interchanged by changing all signs.

In characteristic two, a vector in the radical of the polar form is central, and on a simple module it acts by the unique square root of its scalar square. On complementary symplectic pairs, subtract scalar square roots so that both generators square to zero, and scale the pairs so that their anticommutators are one. Each pair generates a two-by-two matrix algebra, and distinct pairs commute. This gives a unique simple module.

In both cases reversal of words preserves the Clifford relations. So the transposes of the generator matrices on a simple module again define a simple left module, since the annihilator of an invariant subspace of the dual would be invariant on the original module. Conjugation and changing all generator signs preserve injectivity in~\eqref{eq:theta}. Finally, if~\eqref{eq:theta} has a kernel, take the first term of a composition series of the left regular module that contains all components of a nonzero kernel vector; that vector has nonzero image in the simple quotient, so the map fails to be injective on every simple module. Conversely, the regular module contains a simple submodule, so failure on every simple module implies failure on the regular module.

\emph{Step 2: the tensor product as an $E$-module.} The total tensor product of the linear resolutions of $U$ and $V'$ resolves $U\otimes_GV'$ linearly, by the Tor hypothesis. Its transposed coefficient spaces give $P_U\otimes_kP_{V'}$, with the action
\[
g_l(p\otimes v)=g_lp\otimes v+(-1)^{|p|}p\otimes g_lv .
\]
By \cref{lem:yoneda} this module is generated in weight zero, so modulo the sum of the images of the letters it is supported in weight zero only. This quotient is the balanced tensor product over $E$, where $P_U$ is made a right module by $p\cdot g_l=(-1)^{|p|+1}g_lp$. This right module is isomorphic to the one obtained by word reversal, via multiplication by $(-1)^{n(n+1)/2}$ in weight $n$, since the ratio of successive signs is $(-1)^{n+1}$.

\emph{Step 3: a contradiction.} Suppose both maps~\eqref{eq:theta} fail to be injective. Extend scalars to $\kappa$ and fix a simple left $\Cl$-module $\Sigma$, with $\Sigma^*=\Hom_\kappa(\Sigma,\kappa)$. A kernel vector in $V'_0\otimes_k\Sigma$ gives a nonzero assignment of the generators $(V'_0)^*$ of $P_{V'}$ to $\Sigma$. The kernel equation says exactly that this assignment kills the relations from $(V'_1)^*$ in~\eqref{eq:Eres}. So it extends to a surjection $\kappa\otimes_kP_{V'}\to\Sigma$ of ungraded modules over $\kappa\otimes_kE$, since the images of the letters generate $\Cl$ over $\kappa$. By the transpose assertion of Step~1, the same construction for $U$ gives a surjection $\kappa\otimes_kP_U\to\Sigma^*$ of right modules for word reversal; precompose with the weight rescaling of Step~2 to obtain a surjection for the signed right action. Evaluation $\Sigma^*\otimes_\kappa\Sigma\to\kappa$ then induces a nonzero functional on the scalar extension to $\kappa$ of the balanced product. It is nonzero on positive weights: pick homogeneous inputs with nonzero pairing and multiply the second by an element of degree two acting as a nonzero scalar. This contradicts the support of the balanced product in weight zero.
\end{proof}



\end{document}